\documentclass[11pt,twoside]{article}
\usepackage[letterpaper,textwidth=6.18in,textheight=8.95in,centering,
  headheight=14pt,headsep=18pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,enumitem,needspace}
\usepackage{xcolor}
\definecolor{ink}{RGB}{23,65,97}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true,
  bookmarksdepth=2,linktoc=all]{hyperref}
\hypersetup{
  pdftitle={Critical mass and collapse in directed Riesz systems without spatial moment assumptions},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Critical mass, directed attraction and finite-time collapse},
  pdfkeywords={Riesz potentials, aggregation-diffusion, critical mass, detailed balance}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}[theorem]
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\setlist[enumerate]{leftmargin=2em,topsep=4pt,itemsep=3pt,parsep=0pt}
\setlist[itemize]{leftmargin=1.6em,topsep=4pt,itemsep=3pt,parsep=0pt}
\allowdisplaybreaks[1]
\title{Critical mass and collapse in directed Riesz systems\\
without spatial moment assumptions}

\author{Peiwei Wu\and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 26, 2026}

\begin{document}
\maketitle
\begin{abstract}
Consider aggregation by $|x|^{-a}$ on $\mathbb R^d$ with diffusion power
$1+a/d$, $d\ge2$, $0<a<d$. Under detailed balance, let $S$ be the
supremum of the interaction-to-diffusion energy ratio at prescribed
masses. Every maximal solution from nonnegative $L^1$ data is global
if $S\le1$ and collapses in finite time if $S>1$, without spatial moment or
energy-sign assumptions. For arbitrary directed interactions with
$a\le d-2$, global existence for all data holds exactly when
each strongly connected component has a stationary multiplier at least one.

Normalize a component's internal attraction to an irreducible stochastic
matrix $P$, with rescaled masses $L_i$ and unit scalar critical mass $M_c$.
For $0<a<d$, the isolated component is global throughout $L_i\le M_c$
near any irreducible reversible matrix, with peak bound $C(\Delta t)^{-d/(a+2)}$
when $\Delta=\sum_i(M_c-L_i)>0$.

For every irreducible $P$ and arbitrary positive speeds, if $L_i\ge M_c$ in
every row with at least one strict inequality, some bounded, compactly supported data force
every maximal solution to collapse, even in larger networks. For
$d-2<a<d$, fix a direction $h$ of positive mean under the invariant
probability of $P$. Then $L_i\ge(1+e h_i)M_c$ in every row suffices
for sufficiently small $e>0$, allowing rows below $M_c$.
Among common diffusion powers $1+q$, $q>0$, only $q=a/d$ permits a finite
positive threshold along a mass ray.

\end{abstract}

\clearpage
\pdfbookmark[1]{Contents}{contents}
{\small\tableofcontents}
\clearpage

\Needspace{7\baselineskip}
\section{Results and scope}\label{sec:1}

Consider three populations, each attracted to the next and with no
reverse arrows. Can spreading the same masses over a larger region
change a finite-time collapse into a global solution? Below the
critical diffusion power it can, even on a single cycle. At the
critical power dilation only changes the clock. The question then
becomes whether a different \emph{shape} can change the lifespan,
and how much information about the arrows is needed to decide this.

Let $d\ge2$, $0<a<d$, $\theta=a/d$, $m=1+\theta$, $\alpha=\theta+1/2$,
$\delta=d-a$, $\gamma=(a+2)/d$, $K(x)=|x|^{-a}$. Consider a finite system on
$\mathbb R^d$
\begin{equation}\label{eq:1}
 \begin{gathered}
 \partial_t u_i=\operatorname{div}J_i,\qquad
 J_i=D_i\nabla u_i^m-u_i\nabla V_i,\\
 V_i=\sum_j\chi_{ij}K*u_j,\qquad D_i>0,\qquad\chi_{ij}\ge0.
 \end{gathered}
\end{equation}
The fields are instantaneous. The spatial kernel is even. It is the
matrix of sensitivities that may be nonsymmetric. Delete zero masses, the all-zero case being
trivial. Put $M_i=\int u_i^0>0$, $B(t)=\max_i\|u_i(t)\|_\infty$. An arrow $j\to
i$ means $\chi_{ij}>0$.

We take arbitrary nonnegative $L^1$ densities as data. Solutions are
nonnegative, mass preserving, continuous into $L^1$ including at zero, and solve
\eqref{eq:1} in distributions. On compact positive-time intervals they are
bounded in space-time with $u_i,u_i^m,u_i^\alpha\in L^2_tH^1_x$. For bounded
data use these same requirements on intervals including zero. The singular
gradient is the distributional derivative, equivalently the locally
square-integrable field in \S\ref{sec:2}. A maximal solution is inextendible in
this class. No spatial moment occurs in the definition. For the unforced scalar
problem the alternative bounded weak free-energy formulation in
Appendix~\ref{sec:A} gives the same conclusions.

We call a finite maximal lifespan with $B(t)\to\infty$ at
its endpoint \emph{collapse}. Write $\mathcal G(M)$ if every
maximal solution from every datum of
masses $M$ is global, with the system understood. One finite-lifespan
solution refutes $\mathcal G(M)$. A stronger conclusion gives a
\emph{single datum} from which every maximal solution collapses.
Under detailed balance, Theorem~\ref{thm:2} gives collapse
from every datum above threshold. We study the critical power first.
For the other common powers $1+q$, Theorem~\ref{thm:16}
in \S\ref{sec:22} shows that a change of amplitude preserves
the equation while rescaling the masses. When $a/d<q<1$ the drift
weakens at high densities in the rescaled equation. When
$0<q<a/d$ it weakens at low densities. This accounts for the
different global existence statements there.

\Needspace{9\baselineskip}
\begin{theorem}[Local theory for arbitrary arrays]\label{thm:1}
Maximal solutions exist. Every such solution satisfies
\begin{equation}\label{eq:2}
  \lim_{t\downarrow0}t^{1/\gamma} B(t)=0,\qquad
  T_*<\infty\ \Longrightarrow
  B(t)\ge c(T_*-t)^{-1/\gamma}\quad(0<t<T_*).
\end{equation}
The second estimate also holds at zero for bounded data. Radial solutions exist
for data radial about a common point. The constant here and shape-independent
constants below may depend on $d,a$, the coefficients and the masses.
Appendix~\ref{sec:B} proves uniqueness for bounded initial data when $a\le d-2$
and for arbitrary integrable initial data when $a<d-2$.
\end{theorem}

\Needspace{18\baselineskip}
\begin{theorem}[Detailed balance, full Riesz range]\label{thm:2}
Suppose $a_{ij}=w_i\chi_{ij}=w_j\chi_{ji}$ with $w_i>0$. Put $k_i=w_iD_i$ and
\begin{equation}\label{eq:3}
 \begin{gathered}
 U(f)=\sum_i\frac{k_i}{\theta}\int f_i^m,\qquad
 W(f)=\frac12\sum_{ij}a_{ij}\int f_i(K*f_j),\\
 F=U-W,\qquad S(M)=\sup_{\int f_i=M_i}\frac WU .
 \end{gathered}
\end{equation}
Competitors are nonnegative in $L^1\cap L^m$. For \emph{every} maximal solution
the following assertions hold.

\begin{itemize}
\item For $S(M)<1$ the lifespan is infinite and $B(t)\le C t^{-d/(a+2)}$ for $t>0$.
\item For $S(M)\le1$ the lifespan is infinite and $B(t)\le C B(s)$ for every $t\ge
s>0$, including $s=0$ for bounded data.
\item For $S(M)>1$ the lifespan is finite, with \eqref{eq:2}, even if the initial
energy is positive or undefined.
\end{itemize}
\end{theorem}

The bound starting at zero cannot hold for unbounded $L^1$ data, even with zero
attraction. A uniformly bounded family converging strongly in $L^1$ has a
bounded limit. The positive waiting time in the second assertion is necessary.
Dilation of stationary states shows why the subcritical decay assertion stops at
strict inequality.

\Needspace{14\baselineskip}
\begin{theorem}[Directed stationary profiles, full Riesz range]\label{thm:3}
For each strongly connected component $C$ with an internal edge, restrict the
system to that component. There is precisely one multiplier $\lambda_C>0$ on the
internal sensitivities for which a centered, continuous, compactly supported
radial nonincreasing stationary profile of the prescribed masses exists. The
profile is unique up to a common mass-preserving dilation. It is strictly
decreasing on each positive radial interior. The multiplier is continuous,
strictly decreasing in each mass, and
\[
 \lambda_C(bM_C)=b^{\theta-1}\lambda_C(M_C).
\]
Use $\lambda_C=\infty$ for a singleton without a loop. Set $S_{\mathrm{dir}}=\max_C
1/\lambda_C$. Under detailed balance $S_{\mathrm{dir}}=S(M)$.
\end{theorem}

\Needspace{14\baselineskip}
\begin{theorem}[Directed dynamics for $0<a\le d-2$]\label{thm:4}
For arbitrary nonnegative arrays in this range, $S_{\mathrm{dir}}\le1$ is equivalent
to global existence of every maximal solution for all data of those masses. If
$S_{\mathrm{dir}}>1$, every maximal solution radial about a common center breaks down
in finite time. In particular every bounded datum radial about a common center
yields finite-time breakdown of every maximal solution, by Appendix~\ref{sec:B}.
There is no global radial solution with those masses. If $S_{\mathrm{dir}}<1$ the
shape-independent decay of Theorem~\ref{thm:2} holds. At equality, all bounded
data have uniformly bounded solutions exactly when every critical component has
no incoming edge from another component. In that case $B(t)\le C B(0)$. In the
other case some bounded compact radial data have a global radial solution with
$B(t)\ge c(1+t)^b$ for some $b>0$. Every prescribed positive power occurs with
matching bounds for suitable input strength.
\end{theorem}

\Needspace{3\baselineskip}
\textbf{Directed results beyond the Newtonian power.}
For an interacting strongly connected component, set $u_i=b_i v_i$.
Choose $b_i>0$ so its internal coefficients become
$D_i=c_i b_i^{-\theta}$ and $\chi_{ij}=c_iP_{ij}/b_j$, with $P$
row-stochastic and $c_i>0$ (\S\ref{sec:16.1}). Write $L_i=M_i/b_i$
and let $M_c$ be the critical mass of the scalar equation with unit
coefficients. On the common ray $L_i=rM_c$ the multiplier is
$r^{\theta-1}$. A general positive ray need not have this form.

\begin{itemize}
\item \textbf{Arbitrary arrays near the Newtonian power (\S\ref{sec:14.1}).} For
$d\ge3$ every fixed strictly subcritical Newtonian array retains all-data decay
on a right neighborhood of $d-2$. In $d=2$ every fixed array with bounded mass
ceilings has decay for sufficiently small positive $a$ in the normalization
\eqref{eq:1}.
\item \textbf{The closed mass box (Theorem~\ref{thm:9}).} For $0<a<d$,
near every irreducible reversible stochastic matrix, $0\le L_i\le M_c$
in every row implies globality and a uniform peak bound after restart.
The shapes are arbitrary. For $\Delta=\sum_i(M_c-L_i)>0$,
$B_v(t)\le C(\Delta t)^{-1/\gamma}$. The neighborhood also works
for the finite-time estimate with bounded incoming velocities under
the one-sided condition \eqref{eq:incoming}.
\item \textbf{Supercritical components (Theorem~\ref{thm:14} and Corollary~\ref{cor:unequal}).}
For any irreducible $P$ and any positive speeds, if one component
admits a normalization with $L_i\ge M_c$ in every row and at least one strict inequality, there are bounded
compact data forcing every maximal solution of the full system to
collapse. Thus near reversibility the common ray has the exact
all-data threshold $r=1$, with no equality constraint on the speeds.
\item \textbf{Dynamics near a common optimizer (Theorem~\ref{thm:15}).}
For an isolated irreducible group with $d-2<a<d$ the same argument
gives rates on both sides and exponential convergence at $r=1$,
under the support, height, centering, second moment and energy
conditions in \S\ref{sec:21.9}.

\item \textbf{Fixed shapes (\S\ref{sec:17}, Theorem~\ref{thm:10}).} On an isolated
strongly connected group with an internal edge, the stationary threshold
classifies all global solutions retaining a fixed shape under common
translations and dilations for $0<a<d$. Only the stationary family at equality
and a unique expanding profile up to scale below threshold occur. No spatial
symmetry is assumed in this classification.
\item \textbf{Stationary inputs (\S\ref{sec:18}, Theorem~\ref{thm:11}).} For
independent internally balanced critical sources initialized at translates and
dilates of Theorem~\ref{thm:3} profiles, the internal mass threshold of a
connected, internally balanced receiving group is sharp for globality for all
receiver data. This holds for every $0<a<d$ and includes distinct forces on
different rows. The critical conclusion permits growth as $t\to\infty$.
\item \textbf{Coexistence (\S\ref{sec:19}, Theorem~\ref{thm:12}).} Fix $N\ge2$
independent scalar critical sources, an arbitrary common strength $\kappa>0$ and
$1<r<N$. For sufficiently separated sources a unit scalar receiver, or a
synchronized irreducible stochastic receiver with unit speeds and identical
inputs, admits both a stationary state and a finite-time collapsing trajectory
at mass $rM_c$ per row. The source profiles, including their positions, stay
fixed. Two sources and a one-way three-cycle suffice. This rules out universal
supercritical collapse for general directed networks.
\item \textbf{A limitation of the moment argument (\S\ref{sec:20},
Theorem~\ref{thm:13}).} At $a>d-1$, for any weights failing detailed balance,
smooth radial data at fixed masses can have arbitrarily large initial weighted
moment derivatives of either sign at uniformly bounded height.
\end{itemize}

Theorem~\ref{thm:5} in \S\ref{sec:11} treats strictly subcritical and unforced
critical groups with arbitrary arrows between internally balanced components and
gives a one-input example of infinite-time concentration. Theorem~\ref{thm:6}
constructs expanding profiles at every subcritical factor and collapsing
profiles just above the threshold on every directed mass ray.
Theorem~\ref{thm:7} relates uniform decay on mass boxes to bounded ancient
solutions. Theorem~\ref{thm:8} gives data forcing every maximal solution to break down
in any graph containing a balanced supercritical component.

\Needspace{3\baselineskip}
\textbf{Unequal masses on a cycle.}
Take $P_{12}=P_{23}=P_{31}=1$ with $D_i=c_i$ and
$\chi_{i,i+1}=c_i$ cyclically, for instance $c=(1,2,5)$. The
normalizing equations are $b_{i+1}=b_i^\theta$. Cycling gives
$b_i=1$. At masses $(1,2,2)M_c$, strict monotonicity in
Theorem~\ref{thm:3} gives $\lambda_C<1$, yet no normalization puts
all three masses strictly above $M_c$. For $a\le d-2$,
Theorem~\ref{thm:4} applies. For $d-2<a<d$, Corollary~\ref{cor:unequal}
below gives data forcing collapse even at $(1-e,2,2)M_c$ for small
$e>0$. The core has masses $(1-e,1+e,1+e)M_c$. Its mean excess is
positive for the uniform invariant law. The argument gives no test
for a general mass vector with $\lambda_C<1$.

\Needspace{4\baselineskip}
\textbf{Remaining questions.} For $d-2<a<d$, we do not determine globality for all data
for arbitrary internally nonreversible groups, or a general criterion for
critical growth with time-dependent inputs. Section~\ref{sec:12} explains the
failure of cumulative comparison. The counterexample in \S\ref{sec:19} is
reducible. It leaves open universal supercritical collapse for a general
isolated irreducible group.

\Needspace{7\baselineskip}
\subsection{Context and route of the proof}\label{sec:1.1}

The scaling of the quotient and its variational role are classical. See Calvez,
Carrillo and Hoffmann~\cite[Theorems~2.8--2.9 and 3.1]{Fair}. The difficulty in
the dynamical question is visible by separating many subcritical bumps. Even at
a large total mass their cross-interactions can be made arbitrarily small and
their combined energy strictly positive. Blanchet, Carrillo and Lauren\c{c}ot~\cite{BCL} raised
the question of supercritical blow-up at positive energy for the
Newtonian equation. Bedrossian and Kim~\cite[Theorem~9]{BK} prove
blow-up for continuous radial data positive at the origin.
Yao~\cite[Lemma~3.1]{Yao} gives a uniform bound at critical mass
for bounded continuous data. Both results assume a finite second moment.
With fractional signal exponent $s=(d-a)/2>1$, Bian and
Zou~\cite[Theorems~8--9]{BZ} obtain blow-up for a choice of negative-energy data
above the threshold and global existence strictly below it. The choice of data
matters here.

For scalar admissible kernels, Bedrossian, Rodr\'iguez and
Bertozzi~\cite[Theorems~5 and 7]{BRB} give, under the respective assumptions
there, existence of supercritical blow-up data and subcritical global bounds.
For Newtonian two-species cross-attraction, Carrillo and Lin~\cite[Theorem~1.4
and Fig.~2]{CL} prove globality of free-energy solutions strictly below
the mass curve and finite-time blow-up for selected data above it. They explicitly leave the curve and the
all-data question above it open. Related multispecies results include Lin and
Zeng~\cite{LZ} for Poisson signals and He and Tadmor~\cite{HT} and Karmakar and
Wolansky~\cite{KW} for planar logarithmic models. The latter use linear
diffusion. Our exponent $m=1+a/d$ also differs from the energy-critical exponent
$2/(2-a/d)$.

At $a=d-2$ we have $K=(d-2)|\mathbb S^{d-1}|N$ for $-\Delta N=\delta_0$. Absorb
this constant into the sensitivities. Wu and Peng~\cite{WP} prove a unified
elliptic and parabolic--parabolic sharp mass dichotomy for multispecies
Keller--Segel systems. Their Newtonian results include the directed
classification and input criterion. The interval tests, truncated confinement,
graph comparison and Newtonian input perturbation follow that work. The scalar
arguments for ball concavity and flux recovery are included in \S\ref{sec:7.1}
and Appendix~\ref{sec:A}. The height representation is related to Delgadino, Yan
and Yao~\cite[\S 2]{DYY}.

In particular, Wu and Peng~\cite[Theorem~C and \S 10, \emph{Separated equilibria
and rigidity}]{WP} already exclude supercritical global motions of fixed shape
on an isolated Newtonian component. They adjoin critical sources to construct a
separated stationary state and prove collapse for bounded common-center radial
data on the enlarged graph at the same masses. Their construction includes a
five-population example. Here the rigidity and coexistence results extend to the
non-Newtonian range $d-2<a<d$, including forces that are not locally integrable.
In Theorem~\ref{thm:12} the separated sources stay in exactly the same positions
for both trajectories. For any $\kappa>0$ and $1<r<N$, changing only the data of
the synchronized receiver changes the lifespan. The separation may depend on
$\kappa$ and $r$.

The scalar scaling used in Theorem~\ref{thm:16} also appears in
Bian and Zou~\cite{BZ}. Its application to a synchronized cycle
uses one scalar trajectory. For the critical upper bound on the
lifespan in Theorem~\ref{thm:14}, different speeds can immediately
separate identical profiles. Moreover a distant packet of excess mass
acts on the core at once. We therefore need quantitative control
of the departures from the common profile.

Two estimates address this issue. In \S\ref{sec:16} we use the
Lane--Emden stability theorem of Carlen, Lewin, Lieb and
Seiringer~\cite[Theorem~1]{CLLS} for the distance in the $m/2$ power.
A primitive in the two pressures gives the square-root estimate
needed at the free boundary. In \S\ref{sec:21} an inverse norm for
the linearized equation controls the time integral of the second
variation independently of the observation time. An exterior
transport equation accounts for mass invisible in the linearized
density. Together they allow repeated rescaling without assuming
that directed solutions decrease a free energy.

For the balanced problem there are three further obstacles. A cross force cannot be
estimated by treating its two densities as equal near vacuum. We first control a
derivative of the density itself, and use a local parabolic estimate at positive
heights. For almost stationary profiles, a different argument estimates the
\emph{sum} of the pressures by testing a divergence equation. The individual
pressure laws are recovered on occupied line segments. Finally at equality we
rule out shrinking to a point by adding a small amount of missing mass on a
fixed annulus and applying the sharp inequality. This avoids any use of Newton's
formula at that endpoint.

Write $\omega=|B_1|$, $\sigma=d\omega$. By Hardy--Littlewood--Sobolev (HLS) and
interpolation, for $p_{\mathrm{H}}=2/(2-\theta)\in(1,m)$,
\begin{equation}\label{eq:4}
 \int f(K*g)\le C\|f\|_{p_{\mathrm{H}}}\|g\|_{p_{\mathrm{H}}},\qquad
 \|f\|_{p_{\mathrm{H}}}^2\le\|f\|_1^{1-\theta}\int f^m .
\end{equation}
In particular $S$ is finite, nondecreasing componentwise and homogeneous of
degree $1-\theta$ in the masses. To increase masses one may first truncate a
competitor, then add the missing densities on disjoint large sets with
arbitrarily small diffusion cost. The same convention covers a partially zero
vector. For disconnected balanced systems $S$ is the largest component quotient
by additivity and dispersion. The mass-preserving change
\[
 v_i(x,t)=r^d u_i(y+rx,s+r^{a+2}t)
\]
preserves \eqref{eq:1}, multiplies each energy by $r^a$ and the squared action
in \S\ref{sec:3} by $r^{2a+2}$.

\Needspace{7\baselineskip}
\section{Positive heights and integrable traces}\label{sec:2}

\Needspace{7\baselineskip}
\subsection{Derivatives of all densities}\label{sec:2.1}

We include approximations $K_\epsilon=(|x|^2+\epsilon^2)^{-a/2}$,
$\Phi_\epsilon(z)=(z+\epsilon)^m-\epsilon^m$, with $\epsilon=0$ for the equation
itself. The estimates first concern bounded solution intervals. The following
splitting is uniform in $\epsilon$. Fix a smooth even radial cutoff $\zeta$ with
$0\le\zeta\le1$, equal to one on $B_{1/2}$ and zero off $B_1$. For $l>0$ split
the \emph{vector kernel} into $\zeta(\cdot/l)\nabla K_\epsilon$ and
$(1-\zeta(\cdot/l))\nabla K_\epsilon$. Their convolutions satisfy
\begin{equation}\label{eq:5}
 \nabla K_\epsilon*f=N_l+P_l,\qquad
 \|N_l\|_{L^2(B_r)}\le C l^\delta\|\nabla f\|_{L^2(B_{r+l})},
 \qquad \|P_l\|_\infty\le C l^{-a-1}\|f\|_1 .
\end{equation}
In the inner convolution subtract $f(x)$ by oddness, then integrate the
line-segment translation estimate. The same argument works on the whole space.
For $0<l\le1$ and $0\le f\le1$, also $\|P_l\|_\infty\le C l^{-1+\kappa}$ for any
fixed $0<\kappa<\min(\delta,1)$, by direct integration to radius one and then
mass. These statements include the limit field, since the inner contribution
goes to zero in $L^2$ and the outer gradients converge uniformly for fixed $l$.
This limit is the distributional gradient by local integrability of $K$.
Constants in local estimates can depend on an upper bound for total mass.

The separated kernel also gives
\begin{equation*}\tag{5a}\label{eq:5a}
 \|\operatorname{div}P_l\|_\infty\le C l^{-a-2}\|f\|_1 .
\end{equation*}
Here $|\nabla K_\epsilon(x)|\le C|x|^{-a-1}$ and $|\nabla^2 K_\epsilon(x)|\le
C|x|^{-a-2}$. A derivative on the cutoff costs $C/l$ only where $|x|\ge l/2$. No
divergence estimate on the full field is used.

On a bounded interval with $0\le u_i\le B$, the entropy with second derivative
$(z+\ell)^{-\theta}$, normalized to vanish with its first derivative at zero,
gives after $\ell\downarrow0$
\begin{equation}\label{eq:6}
 \sup_t\sum_i\int u_i^{2-\theta}
       +c\sum_i\iint|\nabla u_i|^2
 \le C\sum_i\int u_i(0)^{2-\theta}+ C_{B,M}T .
\end{equation}
Here and below time can be restarted. We give the localized calculation because
the linear dependence on mass in \S\ref{sec:15} is essential. In row $i$ write
$z=u_i$, $A'(z)=mD_i(z+\epsilon)^\theta$ and let $N,P_f$ denote the sums of the
near and far fields in \eqref{eq:5} with the row coefficients. For
$E_\ell''(z)=(z+\ell)^{-\theta}$, $\ell>0$, put $H_\ell=zE_\ell'-E_\ell$. Then
\[
 H_\ell'=zE_\ell'',\qquad
 E_\ell'(z)\le C_\theta z(z+\ell)^{-\theta},\qquad
 0\le E_\ell(z),H_\ell(z)\le C_\theta z^{2-\theta}\le C_B z .
\]
The derivative bound follows by integrating on $[0,z]$, using
$s+\ell\ge(s/z)(z+\ell)$. Test by $\xi^2 E_\ell'(z)$, with a smooth cutoff
$0\le\xi\le1$, as justified by \eqref{eq:7} below. In addition to the entropy
time derivative there is the term $\int E_\ell(z)\partial_t(\xi^2)$ on the
right. For the separated part keep both drift terms together. At almost every
time they give
\begin{equation*}\tag{6a}\label{eq:6a}
 \begin{aligned}
 &\int \xi^2 \nabla H_\ell(z)\cdot P_f+
       \int z E_\ell'(z)P_f\cdot\nabla(\xi^2)\\
 &\qquad=-\int \xi^2 H_\ell(z)\operatorname{div}P_f+
                 \int E_\ell(z)P_f\cdot\nabla(\xi^2).
 \end{aligned}
\end{equation*}
Only the separated kernel has been differentiated. For the near part spend a
quarter of $\int\xi^2 A'E_\ell''|\nabla z|^2$ on the main mixed term. The
remaining weight on $|N|^2$ is bounded, since on $z>0$
\[
                  z^2 E_\ell''/A'\le (mD_i)^{-1}z^{2-2\theta}.
\]
At zero the mixed term vanishes. This power need not be integrable over all
space from a mass bound alone. The near flux against $\nabla(\xi^2)$ costs
$C_B\int_{\operatorname{supp}\xi}|N|^2+C_B\int|\nabla\xi|^2 z$ by
$(zE_\ell')^2\le C z^{4-2\theta}$. The diffusion cutoff costs another quarter of
the diffusion and $C_B\int|\nabla\xi|^2 z$, since for $0\le\epsilon\le1$
\[
 A'(E_\ell')^2/E_\ell''\le C_B z^2(z+\ell)^{-\theta}\le C_B z .
\]

Work first with the individual Sobolev curves, including the fixed
regularizations on the whole space. Expand spatial cutoffs to infinity for the
global estimate, using \eqref{eq:5}, \eqref{eq:5a} and the integrable majorants
in \eqref{eq:6a}. Before absorbing \emph{unweighted} gradients, take
$\ell\downarrow0$. Fatou and vanishing of $\nabla z$ almost everywhere on
$\{z=0\}$ give at least $mD_i|\nabla z|^2$ from the diffusion before the
fractions spent. The limiting entropy is $z^{2-\theta}/((1-\theta)(2-\theta))$.
Summing rows, the near cost is bounded by $C_B l^{2\delta}\sum_j\iint|\nabla
u_j|^2$ and the separated cost by $C_{B,M,l}T$. Fix $l$ sufficiently small to
absorb the former. This proves \eqref{eq:6} uniformly for every $0<\theta<1$.

Now \eqref{eq:5} gives $\iint u_i|\nabla V_i|^2\le C_{B,M}(1+T)$. For the
pressure test take the second derivative $m z^\theta/(z+\ell)$, use diffusion at
least $mD_i z^\theta$, absorb half the diffusion with cost $C u_i|\nabla
V_i|^2$, then let $\ell\downarrow0$. The controlled primitive has derivative $m
z^\theta/\sqrt{z+\ell}$ and converges to $(m/\alpha)z^\alpha$ in $L^2$ since
$2\alpha>1$. This yields $\iint|\nabla u_i^\alpha|^2\le C_{B,M}(1+T)$. The total
flux belongs to $L^2$ as well.

Here is the trace and testing convention. With a uniform mass and height bound,
$u_t\in L^2H^{-1}$ gives a continuous $H^{-1}$ representative weakly continuous
into each $L^p$, $1<p<\infty$, by density. Uniform tightness passes by cutoff.
For a convex differentiable $E$ vanishing with its derivative at zero with
$E'(u)\in L^2H^1$ and finite entropy, the identity
\begin{equation}\label{eq:7}
 \int E(u(t))-\int E(u(s))=\int_s^t\langle u_t,E'(u)\rangle
\end{equation}
follows by bounding time differences of the entropy between the two tangent
pairings. After integration against smooth time tests use $L^2H^{-1}$
convergence of difference quotients and $L^2H^1$ translation continuity. The
actual integral is at most its absolutely continuous representative by lower
semicontinuity. The reverse estimate follows by averaging the other tangent
inequality between a fixed endpoint and good times on an adjacent interval $I$,
with error at most $\|u_t\|_{L^2(I;H^{-1})}\|E'(u)\|_{L^2(I;H^1)}$. This tends
to zero, also at a terminal trace. Taking $E(z)=z^2/2$ gives strong $L^2$
continuity when $u\in L^2H^1$, and tightness gives strong $L^1$. The same proof
works for spatial cutoffs and by time integration for smooth space-time weights.

\Needspace{7\baselineskip}
\subsection{Detecting a high value}\label{sec:2.2}

Here is a local estimate that uses only \eqref{eq:5}--\eqref{eq:7}. Work on a
time interval of length at most one, with $B\le1$, $0\le\epsilon\le1$. Denote
backward cylinders by $Q_r=B_r(x_0)\times(t_0-r^2,t_0)$, intersecting with the
solution interval when necessary, with $t_0$ in it. Then, for $r\le1/4$,
\begin{equation}\label{eq:8}
 \sum_i\iint_{Q_r}|\nabla u_i|^2\le C r^d,\qquad
 \sum_i\iint_{Q_r}|\nabla V_i|^2\le C r^{d+2\kappa}.
\end{equation}
For the first bound use the entropy of \eqref{eq:6} with a squared cutoff equal
to one on $Q_r$, supported in $Q_{2r}$, with spatial and time derivative costs
$C/r,C/r^2$. The initial contribution if present is $O(r^d)$. The derivative of
the entropy is bounded by $C u^{1-\theta}$. Thus the diffusion cutoff term is
absorbed with cost $O(r^d)$, and the drift cutoff term costs
$O(r^d)+C\iint_{Q_{2r}}|\nabla V_i|^2$. On this finite cylinder one can estimate
the entire mixed term directly by a fraction of the diffusion and the squared
field, since $u^{2-2\theta}\le1$. Calling the left gradient integral $G(r)$,
\eqref{eq:5} with $l=r$ gives
\[
 G(r)\le Cr^d+Cr^{2\delta}G(4r).
\]
For larger radii \eqref{eq:6} bounds $G$ by a constant. Divide by $r^d$ and
iterate from radii at which $C4^dr^{2\delta}<1/2$. A second application of
\eqref{eq:5} gives the field bound.

Fix $r_0\le1/4$ sufficiently small. If the initial time intersects $Q_{r_0}$
assume the initial bound is $\le1/2$. At a space-time Lebesgue point with
$u_i(x_0,t_0)>3/4$ one must have
\begin{equation}\label{eq:9}
                         \iint_{Q_{r_0}} u_i\ge c_0>0 .
\end{equation}
Indeed let $r_n=2^{-n}r_0$, $k_n=3/4-2^{-n}/4$, $v_n=(u_i-k_n)_+$ and
$A_n=r_n^{-d-2}\iint_{Q_{r_n}}v_n^2$. The squared cutoff test by $v_n$ in
$Q_{r_n}$ uses a uniformly positive lower bound for $\Phi_\epsilon'$ on
$\{v_n>0\}$. By \eqref{eq:8},
\[
 \sup_t\int (\zeta v_n)^2+\iint|\nabla(\zeta v_n)|^2
 \le C r_n^d (A_n+r_n^{2\kappa}),
\]
where $\zeta=1$ on $Q_{r_{n+1}}$. The initial positive part vanishes if needed.
The parabolic Sobolev inequality with exponent $2+4/d$ follows from spatial
Sobolev and H\"older, in $d=2$ by applying $W^{1,1}\hookrightarrow L^2$ to the
square. The measure where $v_{n+1}>0$ is at most $C4^n r_n^{d+2}A_n$. Hence,
with $\beta_0=2/(d+2)$,
\[
 A_{n+1}\le C(A_n+r_n^{2\kappa})(4^n A_n)^{\beta_0}.
\]
To cover every $\kappa$ replace the levels here by
$k_n=3/4-2^{-n\kappa/2}/4$. The same estimate then holds with $C_\kappa
2^{n\kappa\beta_0}$ in place of $C4^{n\beta_0}$. With these levels $A_n\le \eta
2^{-2\kappa n}$ propagates if $A_0\le\eta$, $r_0^{2\kappa}\le\eta$ and
$2C_\kappa\eta^{\beta_0}\le2^{-2\kappa}$. This is impossible at the indicated
point. Since $v_0^2\le u_i$, \eqref{eq:9} follows. Here the point is a Lebesgue
point for differentiation in backward parabolic cylinders. We use \eqref{eq:9}
on cylinders having positive time length and take the intersection with the
available interval whenever the initial time lies inside the cylinder. It
implies that at some time in that cylinder the mass on the spatial ball exceeds
a fixed $c_1>0$.

In particular, on \emph{any} bounded interval starting at a trace of height
$B_0>0$, for the exact equation,
\begin{equation}\label{eq:10}
               B(t)\le C_0 B_0\quad (0\le t\le c B_0^{-\gamma}) .
\end{equation}
We give the short-time argument to avoid any assumption of continuity in the
supremum norm. For $B_0\le1$ and length at most one, suppose the running
supremum $H$ on a closed interval is at least $4$. Normalize by $r=H^{-1/d}$, so
the running bound becomes one, time is multiplied by $H^\gamma$, and the initial
bound becomes $\le1/4$. To use this normalization at the first crossing we
justify continuity of the running supremum.

On every bounded interval the function $B$ is right upper semicontinuous. More
precisely at a trace of height $b$ no fixed greater height $b+\eta$ can occur at
arbitrarily close later times. Normalize by the finite bound of the entire
interval (or one if larger), and repeat \eqref{eq:8}--\eqref{eq:9} with levels
increasing from the normalized $b+\eta/3$ to $b+2\eta/3$ in original units. All
constants may now depend on this gap and the interval bound. The cylinders
extending before the trace still have zero initial positive part. On an interval
of length tending to zero the left hand side of \eqref{eq:9} tends uniformly to
zero by the mass bound, a contradiction. Endpoints follow by $L^1$ continuity,
which also gives lower semicontinuity of $B$. Consequently the running maximum
in the sense of supremum is continuous, from the right by this argument and from
the left by lower semicontinuity. This proof works also for fixed
regularizations.

Now take the first running level $4$ for unit initial bound. In the
normalization by $4$, the regularization changes to $\epsilon/4$ in the
diffusion and to $\epsilon\,4^{1/d}$ in the kernel. Estimate \eqref{eq:5} is
independent of kernel smoothing. On a sufficiently short interval \eqref{eq:9}
is impossible, since $\iint u_i\le M_i$ times the normalized length. This proves
\eqref{eq:10} by scaling, with $C_0=4$, up to the end of the interval being
considered. It proves the same unit-bound assertion for the approximations, with
the two regularizations allowed to differ. For original data with bound larger
than one normalize by that bound first.

\Needspace{7\baselineskip}
\subsection{Construction and continuation for bounded data}\label{sec:2.3}

Here are details of the approximation. For fixed $\epsilon>0$ on a ball of
radius $L$, prescribe zero normal \emph{total} flux, restrict the datum, extend
the sources by zero and clip every mobility and source to $Q(z)=\min(N,z_+)$.
Use diffusivity $D_i m(Q(z)+\epsilon)^\theta$. Neumann spectral projection
including constants gives locally Lipschitz ordinary differential equations.
Testing by the projected solution gives $L^\infty_t L^2_x$ and $L^2_tH^1_x$
bounds at fixed $N,L,\epsilon$ on each finite horizon, since the clipped drift
is bounded and diffusion is uniformly positive. This prevents finite escape. The
projection contracts $H^1$, giving derivatives bounded in $L^2_t(H^1(B_L))^*$.
Aubin--Lions gives strong space-time $L^2$ convergence. Lipschitz primitives and
clips converge strongly, identifying the weak diffusion gradients and drift. The
integrated equations and the Hilbert triple give the initial trace and $C_tL^2$.

After the mode limit the negative-part test gives positivity and the constant
test conserves mass. The regularized potential has nonpositive outward
derivative on the sphere by the sign of $(x-y)\cdot\nu(x)$, and $|\Delta V_i|\le
C_\epsilon$ by mass. For $Y=\max(1,B(0))e^{C_\epsilon t}$ test by $(u_i-Y)_+$.
The drift primitive $\int_Y^{\max(Y,u_i)}Q(z)\,dz$ is at most
$Y(u_i-Y)_++(u_i-Y)_+^2/2$, with nonpositive boundary term. The linear term
cancels with $Y'$ and Gronwall gives $u_i\le Y$. Time averaging justifies both
tests. Choose $N>Y(T)$ so the clips are inactive.

At fixed $\epsilon,T$, testing by $u_i$ now gives volume-independent integral
bounds for gradients and flux, since the regularized field is bounded by mass
times the kernel gradient bound. For tightness test by a smooth function zero on
$B_R$, one off $B_{2R}$, with derivatives bounded by $C/R,C/R^2$, taking $L>2R$.
Its normal derivative vanishes. The change costs at most
$C_{\epsilon,T}(R^{-1}+R^{-2})$ by mass. On fixed interior balls use compact
cutoffs and the flux estimate against $H^1_0$ tests on a larger ball. Local
Aubin--Lions and tightness pass the regularized equation to the whole space as
$L\to\infty$. Equation \eqref{eq:7} gives strong traces.

Apply \eqref{eq:10} on the resulting common short interval and then
\eqref{eq:6}. Tightness is now uniform in $\epsilon$ by the same exterior tests,
using $\int\|u_i\nabla V_i\|_1\,dt\le (TM_i)^{1/2}(\iint u_i|\nabla
V_i|^2)^{1/2}$. Local strong $L^2$ compactness follows as above. For the field
use \eqref{eq:5} for small distances, uniform kernel convergence and strong
local convergence at intermediate distances, and $CM R^{-a-1}$ for distant
sources. This passes the drift in distributions as $\epsilon\to0$. Weak
compactness gives all the required gradients. Equations
\eqref{eq:6}--\eqref{eq:7} and the initial distributional trace yield the stated
class down to zero. For radial data center the balls there and use whole Neumann
eigenspaces, so rotation invariance of the finite-dimensional equations passes
to the limits.

If the solution is bounded up to a finite endpoint, \eqref{eq:5}--\eqref{eq:7},
exterior tightness and the terminal form of \eqref{eq:7} yield a strong $L^1$
terminal trace, bounded with its prescribed masses. The construction restarts
there. Unions of ordered extensions satisfy the same local conditions, so
maximal extensions exist. The same argument works within radial solutions, and a
finite radial maximal endpoint cannot be extended even without radiality.
Estimate \eqref{eq:10} holds on the given trajectory and therefore implies the
second assertion of \eqref{eq:2} without uniqueness.

\Needspace{7\baselineskip}
\subsection{\texorpdfstring{Estimates uniform under $L^1$ approximation}{Estimates uniform under integrable approximation}}\label{sec:2.4}

Let bounded initial densities vary in a relatively compact subset of $(L^1)^n$
with bounded masses. For each fixed $A>0$,
\begin{equation}\label{eq:11}
                     t^{1/\gamma}B(t)< A\qquad(0<t\le T_A)
\end{equation}
on a common interval. To prove this, suppose there is a first running level $A$
of $t^{1/\gamma}B(t)$ at time $t_*$ arbitrarily small. The continuity argument
of \S\ref{sec:2.2} applies to this running level too. On a dyadic block
$[h,2h]\subset(0,t_*]$, scale lengths by $r=h^{1/(a+2)}$, obtaining a unit
interval with bound $A$. By \eqref{eq:5}--\eqref{eq:6}, on this block in
original variables
\[
 \int_h^{2h}\int u_i^m\le C_A r^2,\qquad
 \int_h^{2h}\int u_i|\nabla V_i|\le C_A r .
\]
Thus at \emph{any} $s\le t_*$,
\begin{equation}\label{eq:12}
 \left|\int\phi(u_i(s)-u_i^0)\right|
 \le C_A\big(t_*^{2/(a+2)}\|\Delta\phi\|_\infty+
                 t_*^{1/(a+2)}\|\nabla\phi\|_\infty\big) .
\end{equation}
This follows by summing the blocks ending at $s$, using the trace at zero.

Rescale now by $t_*^{1/(a+2)}$ on $[t_*/2,t_*]$. The bound is $2^{1/\gamma}A$,
and at times approaching its right endpoint there are heights above $A/2$ in the
rescaled units. Indeed the running level first reaches $A$ there, and $L^1$
continuity allows times strictly before the endpoint. Use the interior proof of
\eqref{eq:9} with levels from $A/4$ to $A/2$ and a sufficiently small cylinder
lying in this block. The proof only needs a fixed positive lower level and a
finite upper bound. It gives a ball of radius $C_A t_*^{1/(a+2)}$ with mass $\ge
c_A>0$ at some time. Test \eqref{eq:12} by a cutoff on the concentric ball of
radius $L t_*^{1/(a+2)}$, equal to one through half this radius. First take $L$
so large that the error is $<c_A/2$. Uniform absolute continuity of the initial
integrals now contradicts $t_*\downarrow0$. This proves \eqref{eq:11}, including
existence to the common time by \eqref{eq:2} for bounded data.

Approximate the desired datum by bounded truncations. Fix one interval from
\eqref{eq:11} with $A=1$. On compact positive-time subintervals
\eqref{eq:5}--\eqref{eq:7} give local compactness and the required bounds.
Equation \eqref{eq:12} provides the distributional trace and uniform tightness
down to zero, the latter by exterior cutoffs. The integrated drift and diffusion
bounds also give \eqref{eq:1} through zero. Convergence against smooth compact
tests holds at each positive time after extraction by equicontinuity there. The
limit is strongly continuous in $L^1$ at positive times.

For strong continuity at zero one more estimate is needed. Split the field at
physical radius one. The far part is uniformly bounded by mass. For the part
$N_1$ of \eqref{eq:5}, on each dyadic block as above,
\begin{equation}\label{eq:13}
                   \int_h^{2h}\|N_1\|_2^2\le C(r^\delta+r^{a+2})(1+|\log r|)^2 .
\end{equation}
In fact $N_r$ gives $C r^{d-2a-2+a+2}=C r^\delta$ by \eqref{eq:5}--\eqref{eq:6}
after scaling. For the difference of smooth cutoffs supported on $r/2<|z|<1$ use
Young's inequality with the mass and the squared kernel integral $C\int_{r/2}^1
s^{d-2a-3}ds$, multiplied by $r^{a+2}$. Thus the sum up to time $t$ tends
uniformly to zero. For any convex $E$ with bounded derivative, zero initial
value and slope at zero and $0\le E''(z)\le C_E(1+z)^{-3}$, drop half the
diffusion after \eqref{eq:7} and bound the drift by
\[
 C\iint E''(u_i)u_i^{2-\theta}|\nabla V_i|^2.
\]
The weight is bounded and at most $C_E u_i$. By \eqref{eq:13} this gives
$\int E(u_i(t))\le\int E(u_i^0)+C_E o(1)$, passing first to the limit at fixed
$t$ by convex lower semicontinuity. This argument also works with a smooth
convex approximation from below to $(z-H)_+$ whose derivative becomes one above
$H+1$. For fixed $H$ it has finite $C_E$. Consequently
$\limsup_{t\downarrow0}\int_{u_i(t)>2(H+1)}u_i(t)\le2\int (u_i^0-H)_+$. This
gives uniform integrability along sequences tending to zero. Tightness and
\eqref{eq:12} give weak $L^1$ convergence. Use $E''=(1+z)^{-3}$ and subtract the
tangent at $u_i^0$, whose slope is bounded. The integrated nonnegative remainder
tends to zero. On bounded ranges it controls the squared difference, so
truncation gives local convergence in measure and then strong $L^1$ convergence.

Finally apply \eqref{eq:11} from bounded starts $s\downarrow0$ on any solution
with this trace. These starting values form a relatively compact family by
continuity. Let $s\downarrow0$ at fixed positive time and then use arbitrary
$A$. This proves \eqref{eq:2} and Theorem~\ref{thm:1}.

\Needspace{7\baselineskip}
\section{Energy and a barrier at critical mass}\label{sec:3}

Assume detailed balance and work within a connected component. Write $D$ for the
squared action and keep $D_i$ for the individual diffusivities. On bounded
intervals put
\[
 \begin{gathered}
 g_i=\frac{k_i m}{\alpha}\nabla f_i^\alpha-\sqrt{f_i}\nabla V_i^w,\qquad
 V_i^w=w_iV_i,\qquad D=\sum_i w_i^{-1}\int |g_i|^2,\\
 H_i^X=g_i+w_i\sqrt{f_i}X,\qquad D_X=\sum_i w_i^{-1}\int |H_i^X|^2 .
 \end{gathered}
\]
Here $f$ denotes a time slice or an individual profile with the same regularity.
Then $\sqrt{f_i}g_i=w_iJ_i$ and on solutions
\begin{equation}\label{eq:14}
                                  F'=-D .
\end{equation}
Indeed use \eqref{eq:7} with pressure $p_i^w(z)=k_i m z^\theta/\theta$ clipped
to $(p_i^w(z)-p_i^w(\ell))_+$. The weighted gradients converge strongly by the
bound on $\nabla u_i^\alpha$. For the interaction first smooth and cut off the
even kernel. Its convolution maps $H^{-1}$ to $H^1$ and symmetry cancels the
factor $1/2$ when differentiating. Remove the far cutoff by mass and the
$O(R^{-a-1})$ derivative error. Then \eqref{eq:5} and \eqref{eq:6} give strong
convergence of the near gradients in weighted space-time $L^2$. Energies
converge at both endpoints by domination. This proves \eqref{eq:14}. Similarly
for smooth compactly supported vector fields $Z$,
\begin{equation}\label{eq:15}
 \begin{aligned}
 \sum_i\int Z\cdot\sqrt{f_i}g_i
 &=-\int P\,\operatorname{div}Z\\
 &\quad+\frac a2\sum_{ij}a_{ij}\iint f_i(x)f_j(y)
       \frac{(Z(x)-Z(y))\cdot(x-y)}{|x-y|^{a+2}},\\
 P&=\sum_i k_i f_i^m.
 \end{aligned}
\end{equation}
Regularize before pairing the two orders. The right integrand is dominated by
$C\|\nabla Z\|_\infty K(x-y)$ times the densities.

\Needspace{7\baselineskip}
\subsection{A cost for missing mass}\label{sec:3.1}

Suppose $S\le1$ and the component has an edge. Every vertex then has a neighbor,
possibly itself. Let $f$ have masses at most $M$ and suppose every component of
$f$ has at least $c>0$ mass in $B_H$. If the masses in the shell $L<|x|<2L$,
$L>2H$, are small enough depending only on $c$ and the fixed parameters, then
\begin{equation}\label{eq:16}
                        F(f)\ge c_L\sum_i(M_i-\textstyle\int f_i).
\end{equation}
To see this, add $b_i=\rho(M_i-\int f_i)$ uniformly on the shell to species $i$,
with $\rho>0$ fixed small. The gain of $W$ is at least $c' L^{-a}\sum b_i$ by
interaction with the inner masses. The cost of $U$ is at most
\[
 C L^{-a}\sum_i b_i\big[(\textstyle\int_{\mathrm{shell}} f_i)^\theta+b_i^\theta\big]
\]
by the power difference inequality and Jensen. Choose shell smallness and $\rho$
to make the cost at most half the gain. The augmented energy is nonnegative by
\eqref{eq:4} and monotonicity of $S$, proving \eqref{eq:16}. With just one
occupied neighbor the same proof applies to adding mass to its target
\emph{alone}.

A consequence used below is that a nonzero $0\le f_i\le1$ of masses at most $M$
and $F(f)=0$ must have all the prescribed masses and bounded support. Indeed if
one vertex is occupied its neighbors cannot lack mass by the single-addition
argument on a sufficiently remote shell. Propagate along paths, including back
to the first vertex. Fix an inner ball and a shell as in \eqref{eq:16}. For
$R>2L$ truncate all species on $B_R$. The truncated vector has energy at least
$c_L\mu(R)$, where $\mu(R)=\sum_i\int_{|x|>R} f_i$. The interaction lost is at
most $C\mu(R)\max_j\sup_{|x|>R}(K*f_j)(x)$, which is $o(\mu(R))$ in coefficient.
This follows by separating $B_{R/2}$ and using
\begin{equation}\label{eq:17}
             \|K*v\|_\infty\le C\|v\|_1^{1-\theta}\|v\|_\infty^\theta
\end{equation}
on the remaining sources, by splitting at $(\|v\|_1/\|v\|_\infty)^{1/d}$. Since
the lost diffusion is nonnegative, $\mu(R)=0$ for large $R$.

\Needspace{7\baselineskip}
\subsection{No arbitrarily high records}\label{sec:3.2}

For $S\le1$ we prove the bound $B(t)\le C B(0)$ on all bounded intervals.
Suppose ratios of running suprema to initial heights diverge for solutions of
fixed masses. Normalize each entire interval by its running supremum to get
$B\le1$ and $B(0)\to0$. Then $0\le F\le F(0)\to0$ by \eqref{eq:14}. Take points
of height above $3/4$ and apply \eqref{eq:9} in the preceding unit interval,
using the actual initial time if shorter. There are slices $f^{(n)}$ and
translations with fixed positive mass on a fixed ball. Use these translations
for the whole trajectories.

A subsequence converges weakly locally as measures to densities $0\le f_i\le1$
of masses at most $M$. We claim $F(f)=0$. On a fixed ball diffusion is lower
semicontinuous and interaction converges by the uniform density bound, which
costs $O(l^\delta)$ near the diagonal. The exterior vector by itself has
nonnegative energy. The cross term between inside and outside $B_R$ costs at
most $C R^{-a}$ for separation $\ge R/2$, and at most $C\sum_i\int_{R/2<|x|<2R}
f_i^{(n)}$ otherwise by \eqref{eq:17}. Ball boundaries have zero limiting mass.
Send $n$ and then $R$ to infinity to get $F(f)\le0$. Thus the claim follows. If
$S<1$ this is already impossible. At equality \S\ref{sec:3.1} gives full masses
and compact support, hence tightness on the selected slices.

Choose $J_*>1+\sum_i w_i\int |x|^2 f_i$. We construct a \emph{fixed} bounded
radial function $\Phi$ with gradient $X=x\psi(|x|)$, $\Phi(0)=0$, $0\le\psi\le1$
nonincreasing, equal to one through a large $R$ and zero outside a finite
radius, satisfying
\[
        \nabla X\le {\mathrm{Id}},\qquad \operatorname{div} X\ge-\eta .
\]
For any $\eta>0$ use a smooth cutoff as a function of $\log(r/R)$ with
derivative in $[-\eta,0]$. Let $J(t)=\sum_i w_i\int\Phi u_i$. Whenever
$J\le2J_*$,
\[
        \sum_i\int_{|x|>h}u_i\le C J_*/h^2\qquad(0<h\le R).
\]
First choose $H$ to retain half of each mass, then $L>2H$ sufficiently large for
\eqref{eq:16}, and then $R>4L$. These choices are independent of $\eta$. For the
inside vector $u\mathbf 1_{B_R}$ use \eqref{eq:16}, and for interaction involving
the outside use \eqref{eq:17} as in \S\ref{sec:3.1}. The latter costs at most
$C\mu(R)[R^{-a}+(J_*/R^2)^{1-\theta}]$ since $B\le1$. By \eqref{eq:15} and the
one-sided derivative bound on $X$,
\begin{equation}\label{eq:18}
 \begin{aligned}
 J'&\ge d\int_{B_R}P-\eta\int_{B_R^c}P-aW(u)\\
   &\ge\big[a c_L-C(R^{-a}+(J_*/R^2)^{1-\theta})-C\eta\big]\mu(R)\ge0
 \end{aligned}
\end{equation}
after increasing $R$ and decreasing $\eta$. Testing with $\Phi$ minus its
exterior constant is legitimate. Take $R$ also beyond the limiting support and
large enough that the exterior constant times total weighted mass exceeds
$3J_*$. At time zero $J>2J_*$ eventually by the vanishing initial heights,
whereas at the selected slices $J<J_*$ by tightness and convergence to $f$.
Absolute continuity and \eqref{eq:18} preclude this crossing. This proves the
asserted uniform estimate. For a singleton without an edge it follows directly
by the positive-part test for pure diffusion. Restarting at any positive time
and \eqref{eq:2} give globality and the full equality assertion, with no moment
bound.

\Needspace{7\baselineskip}
\section{Local pressure estimates and sharp decay}\label{sec:4}

\Needspace{7\baselineskip}
\subsection{A pressure estimate from the summed flux}\label{sec:4.1}

We require a bound valid on individual profiles without a common height or
gradient estimate. Fix $1<p<d/(d-1)$ and write
\begin{equation}\label{eq:19}
 \begin{gathered}
 \kappa_1=\frac{p(m-1)}{mp-1},\qquad
 \beta=\kappa_1/2\in(0,1/2),\\
 \eta=m(1-\kappa_1)+\beta,\qquad
 \zeta=\eta+\beta-1=(m-1)(1-\kappa_1)>0 .
 \end{gathered}
\end{equation}
The weight on $\|f\|_{mp}$ in the interpolation of $\|f\|_m$ with $\|f\|_1$ is
$\kappa_1$.

On a unit ball let $\mu=\int_{B_1} f_\Sigma$ where $f_\Sigma=\sum_i f_i$. Let
$E=D_X(B_1)$ denote the restricted action and $|X|\le L$ there. For
$\mu\le\mu_0$,
\begin{equation}\label{eq:20}
 \|P\|_{L^p(B_{1/2})}\le C_L(\mu+\sqrt{\mu E}),\qquad
 \int_{B_{1/2}}P\le C_L(\mu^{1+\zeta}+\mu^\eta E^\beta).
\end{equation}
The threshold is independent of $L$. The field $X$ here may be any locally
bounded vector field. Only pointwise addition to the residual is used.

Here are details. Take $1/2\le s<t\le1$ and a test $Z\in W^{1,p'}_0(B_s;\mathbb
R^d)$ with gradient norm at most one, extended by zero. As $p'>d$,
$\|Z\|_\infty\le C$. In \eqref{eq:15}, the residual and added field cost
$C(\sqrt{\mu E}+L\mu)$, and sources outside $B_t$ cost
$CM_\Sigma(t-s)^{-a-1}\mu$, where $M_\Sigma=\sum M_i$. For both sources in
$B_t$, the pointwise Sobolev inequality
\[
 |Z(x)-Z(y)|\le C|x-y|(\mathcal M|\nabla Z|(x)+\mathcal M|\nabla Z|(y))
\]
follows by comparing averages on concentric dyadic balls up to the separation
and comparing the final balls by Poincar\'e. Here $\mathcal M$ is the
Hardy--Littlewood maximal operator. With $v=f_\Sigma\mathbf 1_{B_t}$ the cost is
at most
\[
 C\|v(K*v)\|_p
 \le C\|v\|_{mp}\|v\|_q
 \le C\mu^{1-\theta}\|v\|_{mp}^m,\qquad
             1/q=1-\theta+\theta/(mp).
\]
Indeed HLS sends $L^q$ to $L^{mp/\theta}$ and the maximal operator is bounded in
$L^{p'}$. This proves the bound first for smooth tests, then by density.

By the standard right inverse of divergence on balls (Bogovski\u{\i}'s theorem,
$1<p'<\infty$, zero-mean data and zero boundary trace), duality gives the
corresponding $L^p$ bound for $P-(P)_{B_s}$. Explicitly subtract the mean of a
dual test, solve for its divergence preimage with gradient norm $\le C$ and use
\eqref{eq:15}. Interpolation as above gives the following bound for the mean.
\[
 \int_{B_s}P\le C\mu^{m(1-\kappa_1)}\|P\|_{L^p(B_s)}^{\kappa_1}
 \le \varepsilon\|P\|_{L^p(B_s)}+C_\varepsilon\mu^m .
\]
Absorb this term. Thus $A(s)=\|P\|_{L^p(B_s)}$ obeys
\[
 A(s)\le C\mu^{1-\theta} A(t)+C_L(1+(t-s)^{-a-1})(\mu+\sqrt{\mu E}).
\]
Take $\mu_0\le1$ so the coefficient is $<2^{-a-2}$, and iterate on $1-2^{-j-1}$,
$j\ge0$. For each individual profile $A(1)<\infty$. This proves the first part
of \eqref{eq:20}, and interpolation proves the second. The strict inequality
$p'>d$ is useful here. The estimate need not be scale sharp on a unit ball.

\Needspace{7\baselineskip}
\subsection{Strict subcriticality}\label{sec:4.2}

We claim that for $S<1$,
\begin{equation}\label{eq:21}
                              D\ge c U^{(2a+2)/a}.
\end{equation}
By scaling it suffices to exclude a sequence $U=1$, $D\to0$. Every ball of
sufficiently small fixed radius has mass below $\mu_0$ by H\"older. If the
supremum of these ball masses tends to zero, cover by half-balls of that radius
with bounded overlap, use \eqref{eq:20} after scaling with $X=0$ and sum.
Specifically the rescaled action is $r^{2a+2}D(B)$ and the rescaled pressure
integral is $r^a\int_{B/2}P$. At fixed radius the sum of the first terms tends
to zero by $\zeta>0$, and so does the second by factoring out
$(\max\mu_B)^\zeta$ and applying H\"older with weights $1-\beta,\beta$. This
contradicts $U=1$.

Otherwise translate and pass to a nonzero weak $L^m$ limit $f$ with masses at
most $M$. Pass also to a vague measure limit $\pi$ of $P\,dx$, with $\pi\ge\sum
k_i f_i^m dx$ by lower semicontinuity. In \eqref{eq:15} the left side tends to
zero. The paired interaction passes by weak convergence of product measures away
from the diagonal. At distances below $l$ the error is uniformly $o(1)$ by
Young's inequality with $K\mathbf 1_{B_l}$ in $L^{m/(2m-2)}$ and both densities
in $L^m$, since $a m/(2m-2)=dm/2<d$. Distant sources are harmless by mass and
compact support of the test. In this limiting identity use $Z=x$ cut off on
increasing balls, with uniformly bounded derivative. By \eqref{eq:4} and
dominated convergence $d\pi(\mathbb R^d)=aW(f)$. Hence $U(f)\le W(f)$,
impossible for a nonzero limit. This proves \eqref{eq:21}.

Since $(1-S)U\le F\le U$, integration of \eqref{eq:14} and \eqref{eq:21} from an
arbitrary positive time yields $U(t)\le C t^{-a/(a+2)}$ on sending that time to
zero. To prevent an early peak on $[t/2,t]$ from dominating the estimate, weight
each height by elapsed time. Choose a point of large weighted height
$(s-t/2)^{1/\gamma}B(s)$ within a factor $1+1/16$ of its supremum on that
interval. In the preceding interval of length $c(s-t/2)$, with $c>0$
sufficiently small depending on $\gamma$, the bound is then at most $(5/4)B(s)$.
If $(s-t/2)B(s)^\gamma$ is large, normalize by $(5/4)B(s)$ and use an interior
cylinder of \eqref{eq:9} ending at a nearby Lebesgue point above $3/4$ in
normalized units. Such points exist by the strong traces. The detected mass
gives $U\ge c' B(s)^\theta$ at some time after $t/2$ by H\"older. Therefore
$B(s)\le C t^{-1/\gamma}$. In both cases the weighted supremum is bounded,
proving $B(t)\le C' t^{-1/\gamma}$.

\Needspace{7\baselineskip}
\section{Removing moments from the collapse argument}\label{sec:5}

Fix a connected balanced component with $S>1$. Let $\psi$ now be a fixed smooth
nonincreasing cutoff equal to one through 2, zero from 3 on, $0\le\psi\le1$. For
$R\ge1$ put
\[
 \begin{gathered}
 X_R=x\psi(|x|/R)=\nabla\Phi_R,\qquad \Phi_R(0)=0,\qquad
 J_R=\sum_i w_i\int\Phi_R f_i,\\
 \mathcal P(l)=\int_{|x|>l}P,\qquad \mu(l)=\int_{|x|>l} f_\Sigma .
 \end{gathered}
\]
The symbol $D(>l)$ means the action restricted to this exterior. Constants below
are independent of $R$.

\Needspace{7\baselineskip}
\subsection{Exterior estimates}\label{sec:5.1}

For $b\ge1$ and $h>0$ use balls of radius $r=\min(1,h/2)$ centered outside
$B_{b+h}$, with half-balls covering the exterior and full balls of bounded
overlap. If all the full balls have mass at most $\mu_0$, \eqref{eq:20} with
zero field and the scaling in \S\ref{sec:4.2} give
\begin{equation}\label{eq:22}
 \mathcal P(b+h)
 \le C r^{-a}\left[\mu(b)^{1+\zeta}+\mu(b)^\eta D(>b)^\beta\right].
\end{equation}
We discarded $r^{(2a+2)\beta}\le1$. The summation is the one in \S\ref{sec:4.2}.
Also,
\begin{equation}\label{eq:23}
 D(>b+h)+\sum_i w_i\int_{|x|>b+h}|X_R|^2 f_i
 \le D_{X_R}+C(1+(b+h)/h)(\mathcal P(b)+h^{-a}).
\end{equation}
Expand the confined square against a cutoff $\xi$ zero through $b+h/2$, one from
$b+h$ on, $|\nabla\xi|\le C/h$. In \eqref{eq:15} take $Z=\xi X_R$ with Lipschitz
constant $C(1+(b+h)/h)$. Contributing pairs closer than $h/2$ are both outside
$b$, and \eqref{eq:4} controls them by the exterior pressure times that
constant. Other pairs cost at most the constant times $C h^{-a}$ by mass. This
proves \eqref{eq:23}.

Two consequences are
\begin{equation}\label{eq:24}
 \begin{aligned}
 &\mu(R)\le\mu_0 \quad\Longrightarrow\quad
       \mathcal P(2R)\le C\mu(R)^\eta(1+D_{X_R}^{\beta}),\\
 &\sup_{|y|>A}\int_{B_1(y)} f_\Sigma\le\mu_0,\quad A\ge1\\
 &\qquad\Longrightarrow\quad
       \mathcal P(A+1)+\sum_i w_i\int_{|x|>A+2}|X_R|^2 f_i
                          \le C_A(1+D_{X_R}).
 \end{aligned}
\end{equation}
For the first inequality use $s_j=R+R2^{-j}$ and for the second $s_j=A+2^{-j}$.
Use \eqref{eq:22} from $s_j$ to the midpoint with $s_{j+1}$, and \eqref{eq:23}
from there to $s_{j+1}$. The inverse radius is $\le C2^j$ and the Lipschitz
factor is $\le C2^j$ or $\le C_A 2^j$. Writing $m_0=\mu(R)$ or $M_\Sigma$ gives
\[
 \mathcal P(s_j)\le C_*m_0^\eta 2^{ja}
  \{1+D_{X_R}^\beta+2^{j\beta}\mathcal P(s_{j+1})^\beta+2^{j(a+1)\beta}\}.
\]
For a fixed $N>2(a+2)$ Young's inequality bounds this by $\varepsilon\mathcal
P(s_{j+1})+C_{*,\varepsilon}m_0^\eta 2^{Nj}(1+D_{X_R}^\beta)$ since $\beta<1/2$
and $m_0$ is bounded. Iterate with $\varepsilon<2^{-N}$. The remainder vanishes
for each profile. In the second case apply \eqref{eq:23} once more. This proves
\eqref{eq:24}.

\Needspace{7\baselineskip}
\subsection{Physical energy cannot turn negative on a global orbit}\label{sec:5.2}

Set $L_R=aF+\sum_i\int X_R\cdot\sqrt{f_i}g_i$. In the expansion by \eqref{eq:15}
the diffusion factor in $L_R$ is $d-\operatorname{div}X_R$ and the interaction
uses the difference of the two values of $X_R-x$. The latter field is used only
in the paired formula. Its symmetric derivative is nonpositive and it vanishes
through $2R$. Thus
\begin{equation}\label{eq:25}
           -C(\mathcal P(3R/2)+R^{-a})\le L_R\le C\mathcal P(2R).
\end{equation}
For the lower bound split pairs at $R/2$ as in \eqref{eq:23}.

Restart at any bounded trace with $y_0=-F(0)>0$ if one exists. Then $y=-F$
satisfies $y'=D$ and $y\ge y_0$. In \eqref{eq:22} take $b=R$, $h=R/2$ with
$R\ge4$. The ball radius is one. In particular the first pressure term has no
small factor from $R$. While $\mu(R)\le\rho\le\mu_0$, \eqref{eq:22} and
\eqref{eq:25} give
\[
 J_R'=aF-L_R\le -ay+C\big(R^{-a}+\rho^{1+\zeta}+\rho^\eta D^\beta\big).
\]
First fix $0<\rho\le\mu_0$ with $C\rho^{1+\zeta}\le ay_0/8$, then choose $R$ so
large that $CR^{-a}\le ay_0/8$. With $p_*=(1-\beta)/\beta>1$ use
\[
 D^\beta=(D/y^{p_*})^\beta y^{1-\beta},\qquad
 J_R'\le -ay/2+C' D/y^{p_*}
\]
by Young's inequality, spending at most $ay/4$ on the mixed term. Since $y'=D$,
\[
 J_R(t)\le J_R(0)+\frac{C' y_0^{1-p_*}}{p_*-1}-\frac{ay_0}2 t .
\]
Put $w_*=\min_i w_i$. Increase the same $R$ until the first two terms together
are strictly below $w_*\rho R^2/4$. This is possible since $\Phi_R/R^2$ is
bounded uniformly and tends pointwise to zero against the initial densities. Now
$J_R\ge w_*R^2\mu(R)/2$ puts the initial tail below $\rho/2$ and keeps it there
by $L^1$ continuity. Nonnegativity of $J_R$ gives a finite upper bound on the
remaining lifespan. Thus $F$ stays nonnegative at all positive times on any
global trajectory.

\Needspace{7\baselineskip}
\section{Profiles with small truncated action}\label{sec:6}

We prove the gap
\begin{equation}\label{eq:26}
 \exists c,\rho>0,\ R_0<\infty:\qquad
         R\ge R_0,\quad\mu(R)\le\rho\quad\Longrightarrow\quad D_{X_R}\ge c .
\end{equation}
Assume otherwise. There are individually bounded profiles $f^{(n)}$ of the
prescribed masses with the spatial Sobolev properties in \S\ref{sec:1},
$R_n\to\infty$, $\mu_n(R_n)\to0$ and $\varepsilon_n^2=D_{X_{R_n}}\to0$. No
common pressure bound is assumed.

\Needspace{7\baselineskip}
\subsection{Bounded interval tests and tightness}\label{sec:6.1}

Fix a unit vector $e$ and parametrize the lines by $x=b+se$, $b\in e^\perp$. On
almost every line take the locally absolutely continuous representative of
$f_i$. For level $h>0$ write the components of $\{f_i>h\}$ on the line as
intervals $(c-l,c+l)$. They are bounded by finite line mass. Count all
components with measure $d\Lambda_i=2l\,db\,dh$ on their parameters. This is
measurable by marking each component with its first rational in a fixed
enumeration, checking connectivity by a positive minimum above the level on the
segment between two rational points, and recovering endpoints from rational
members. Writing averages on the interval in brackets, layer cake gives
\begin{equation}\label{eq:27}
        \int \phi f_i=\int\langle\phi(b+se)\rangle\,d\Lambda_i,\qquad
        \int d\Lambda_i=M_i .
\end{equation}
For clarity the subscript on $T_B$ here is a bound on centers, unrelated to the
initial heights. Use $T_B(c)=\max(-B,\min(B,c))$, $B>0$. Pair $e\cdot
H_i^{X_R}/\sqrt{f_i}$ against $T_B(c)$ on this lifted measure, evaluating at the
uniform point, and sum. Cauchy--Schwarz bounds the absolute value by $C
B\varepsilon_n$. The pressure derivative has zero average by equal endpoint
values and absolute continuity on the closed interval, whose density is at least
$h$. The confinement contributes
\[
 \sum_i w_i\int T_B(c)\langle s\psi(\sqrt{|b|^2+s^2}/R)\rangle\,d\Lambda_i .
\]
It is nonnegative on each interval by oddness and sign on the positive axis. On
intervals contained in $B_{2R}$ the integrand reduces to $T_B(c)c$.

The attraction is nonnegative and bounded below by
\begin{equation}\label{eq:28}
 \frac a2\sum_{ij}a_{ij}\iint
 \frac{(T_B(c)-T_B(c'))(c-c')}{(|b-b'|^2+(|c-c'|+l+l')^2)^{(a+2)/2}}
                                            d\Lambda_i\,d\Lambda_j'.
\end{equation}
Indeed replace $K$ by $K_\xi$ first. Equation \eqref{eq:5} justifies convergence
at fixed profile in this bounded lifted test. For the smooth kernel pair the two
orders by Fubini. For $v=c-c'\ge0$ the difference of two uniform axial points
has density $p_0(z-v)$ with $p_0$ even and decreasing on the positive half-axis
by interval overlap. Pairing $z,-z$ gives numerator $z[p_0(z-v)-p_0(z+v)]\ge0$
for $z>0$, of integral $v$ and supported through $v+l+l'$. Bound the denominator
by its maximum and send $\xi\downarrow0$ by monotone convergence of the lower
bound. This argument only pairs the unregularized forces after their individual
weighted limits exist.

At $B=1$, intervals inside $B_{2R}$ with $|c|>1$ have total weight
$O(\varepsilon_n)$. Those not contained there have weight at most $3\mu_n(R)$
since any such interval meeting $B_R$ has length at least $R$ outside and at
most $2R$ inside $B_R$. A unit ball centered at $y$ with $|y|>A>3$ has mass at
most
\[
             C\varepsilon_n+3\mu_n(R_n)+M_\Sigma/(A-2).
\]
Take $e=y/|y|$ in \eqref{eq:27}. An interval with $|c|\le1$ meeting this ball
has half-length at least $A-2$. The bound is independent of the chosen
direction. Fix $A$ large and then $n$ large. The second estimate of
\eqref{eq:24} bounds the exterior integral of $|X_{R_n}|^2 f_\Sigma$. Hence for
$L>A+2$,
$\mu_n(L)\le C_A/L^2+\mu_n(R_n)$, splitting at $2R_n$. The sequence is tight.

\Needspace{7\baselineskip}
\subsection{Moving scales}\label{sec:6.2}

For bounded $y_n\to y$ and $0<r_n\le C$, $r_n\to r$, set
\[
 v_{in}(x)=r_n^d f_i^{(n)}(y_n+r_n x),\qquad v_{in}\,dx\ \longrightarrow\ \nu_i
 \quad\hbox{vaguely}.
\]
Consider a limit retaining strictly positive mass of \emph{each} species. The
scaled residual has squared action $r_n^{2a+2}\varepsilon_n^2$, with field
$b_n(x)=r_n^{a+1} X_{R_n}(y_n+r_n x)$, locally uniformly bounded. The interval
weights are unchanged since length, transverse measure and level differential
scale by $r_n^{-1},r_n^{1-d},r_n^d$. For each direction pass to a vague limit of
the interval measures on $(b,c,l)$, including $l=0$. This still represents
$\nu_i$ by \eqref{eq:27}. Intervals of half-length above $K_0$ put at most
$L/K_0$ probability in $B_L$, and for bounded lengths only bounded $b,c$
contribute to a fixed compact support. The averages are continuous down to point
intervals.

On any two fixed bounded parameter boxes choose $B$ so large that $T_B$ is the
identity on all corresponding \emph{original} centers. By \eqref{eq:28} the
paired integral on these boxes with scaled numerator $(c-c')^2$ is $O(B
r_n^a\varepsilon_n)$ on each edge. Hence any two support points across an edge
have the same axial center, since separated neighborhoods of positive limiting
weight would cost a fixed positive amount. By connectivity and positive
retention this is a common coordinate $c_e$ for every interval in the limiting
supports. If $r>0$, the confinement term on bounded boxes forces $e\cdot
y+rc_e=0$.

Thus the spatial limits are reflection symmetric about the plane $e\cdot x=c_e$
for every direction. The auxiliary extraction can depend on $e$ since the
spatial limits are fixed. Coordinate reflections compose to inversion about a
common point $z$. A plane missing $z$ would by conjugation give another
inversion and hence a nonzero translation preserving a finite nonzero measure.
This is impossible. Center at $z$. The measures are radial and have no
off-center atoms. Moreover Gaussian convolution of \eqref{eq:27} is even and
decreasing away from the central plane on every parallel line, by integration of
the axial Gaussian over centered intervals, including point intervals. Thus off
the center any limiting densities are radially nonincreasing. The field in
translated variables tends locally to
\[
           r^{a+1}(y+r z)+r^{a+2}x=r^{a+2}x
\]
because $z=-y/r$ when $r>0$ and both coefficients vanish when $r=0$.

\Needspace{7\baselineskip}
\subsection{Compactness of individual densities and recovery of each pressure}\label{sec:6.3}

On compact sets away from the center a finite cover by half-balls with
sufficiently small full-ball mass is available by absence of atoms and the
compact-set upper bound for vague convergence. Apply \eqref{eq:20} after scaling
each ball to unit size. We get a uniform local $L^{mp}$ bound for each density,
with $mp>m$. This gives local absolute continuity of the limits. It does not
give an individual gradient bound. We give the additional argument, important
when $|\nabla K|$ is not locally integrable.

In coordinates centered at $z$, for \emph{each fixed direction} and each compact
interval-parameter box the weight of intervals with $|c|>\eta_0$ tends to zero
for every $\eta_0>0$. Otherwise pass again to a vague interval limit, whose
center must be zero by the uniqueness of the reflection plane for the fixed
spatial limits. On a physical compact set the mass contributed by these bad
intervals also tends to zero, by first excluding lengths $>K_0$ at cost
$O(1/K_0)$ and then letting $K_0\to\infty$. This holds on any fixed enlargement.

Near any $x_0\ne0$ choose $d$ linearly independent unit directions with $x\cdot
e>3h_0>0$ in a common neighborhood. For one such direction, intervals with
$|c|\le h_0$ meeting this neighborhood have half-length $\ge2h_0$. A translation
by $\tau e$, $|\tau|<h_0/2$, changes their indicators in line integral by at
most $2|\tau|$ each, hence their mixed densities locally in $L^1$ by at most $C
M_i|\tau|/h_0$. The bad part has vanishing local $L^1$ norm including on the
enlarged neighborhood. Telescoping translations in the basis gives the local
translation criterion for compactness (use smaller neighborhoods and smooth
cutoffs). Therefore after extraction $v_{in}\to v_i$ strongly locally off zero
in $L^1$, almost everywhere and in $L^m$ by interpolation. We have
\[
                     \nu_i=A_i\delta_0+v_i\,dx .
\]
Also $K*v_{jn}\to K*\nu_j$ locally in $L^1$ by truncating at small distances
with cost $C M_j l^\delta$, at large distances by mass, and using vague
convergence in between. These statements use the translated coordinates.

We now show, on the positive region of the nonincreasing radial density $v_i$,
that
\begin{equation}\label{eq:29}
       p_i^w(v_i(x))-\sum_j a_{ij}(K*\nu_j)(x)+w_i r^{a+2}|x|^2/2=C_i .
\end{equation}
Take the coordinate directions. On a compact rectangular box in the punctured
positive ball, with $x\cdot e>3h_0$, consider almost every parallel line, and a
pair of points in its axial segment, the outer point farther along $e$. Pass to
a subsequence so that at almost every outer point the density contributed by bad
intervals $|c|>h_0$ tends to zero, the densities and potentials converge
pointwise almost everywhere, and the squared residual integrated along the
segment tends to zero on almost every line. This follows by the $L^1$ bounds
above, the action convergence and Fubini.

If the outer limiting density is positive, for all large $n$ a good interval
through that point occurs at a height bounded below by a positive constant
depending on the point. Indeed the total length in \emph{height} of its good
levels tends to the limiting density. This interval contains the entire segment
from the inner to the outer point.

On that segment divide the residual by $\sqrt{v_{in}}$ and integrate axially.
The pressure is absolutely continuous there, as are the approximating potentials
on almost every such line by \eqref{eq:5}. The integral of the error tends to
zero by line Cauchy--Schwarz and the lower height bound. The field term
converges by local uniform convergence. Taking endpoint limits proves equality
of the expressions in \eqref{eq:29} for almost every such pair.

The same reasoning works for the opposite half-line. To avoid coordinate
hyperplanes altogether, cover the open punctured positive ball by countably many
smaller boxes or balls with $d$ independent directions having positive
projection bounded away from zero, as in the translation argument, doing the
preceding segment test in those directions. Vanishing directional distributional
derivatives imply local constancy. Connectedness for $d\ge2$ gives a single
constant. The potential limit is continuous at positive radii since the
densities are locally bounded there by radial decrease and the other sources are
separated. Hence \eqref{eq:29} gives a continuous representative on the positive
interior. A possible jump at the outer boundary will cause no difficulty.

If $A_j>0$ and $a_{ij}>0$, a nonzero diffuse $v_i$ would by \eqref{eq:29}
satisfy $v_i(x)\ge c|x|^{-a/\theta}=c|x|^{-d}$ near zero. Thus this neighbor is
purely atomic. Since every vertex retains mass, propagation along paths,
including back to $j$, gives a common pure atom. In the alternative all masses
are diffuse.

\Needspace{7\baselineskip}
\section{Two-ball comparison and exclusion of concentration}\label{sec:7}

\Needspace{7\baselineskip}
\subsection{Concavity of the two-ball interaction}\label{sec:7.1}

The scalar comparison for singular powers has important precedents. See Calvez,
Carrillo and Hoffmann~\cite[Theorems~2--3]{CCH} on sharp radial inequalities and
Carlen, Lewin, Lieb and Seiringer~\cite[Theorem~1]{CLLS} on quantitative
Lane--Emden stability. We need a comparison with unequal row masses and with a
limiting profile whose energy may be infinite. The two-ball derivative below
will also be used without a symmetric energy in \S\ref{sec:8}.

Let $\omega=|B_1|$, $w_R=1/(\omega R^d)$, and $\beta_R=w_R\mathbf 1_{B_R}$.
Define
\[
 \mathcal B(q_R,q_S)=\iint K(x-y)\beta_R(x)\beta_S(y)\,dx\,dy,
 \qquad q_R=w_R^\theta=\omega^{-\theta}R^{-a}.
\]
This symmetric function on the positive quadrant is $C^1$, nondecreasing in each
variable, homogeneous of degree one, and concave.

Continuity of the potential of a ball follows by local integrability and
translation in $L^1_{\mathrm{loc}}$. The potential is radial nonincreasing by layer
cake, since the overlap of two balls decreases with their separation (slice
along the line of centers). Differentiating a ball average in its radius
therefore gives monotonicity in $q_R$, and
\begin{equation}\label{eq:30}
 \partial_1\mathcal B(q_R,q_S)
   =\frac{\mathcal B(q_R,q_S)-(K*\beta_S)(R)}{\theta q_R}.
\end{equation}
These derivatives are continuous also at $R=S$, by scaling and continuity of the
potential. Homogeneity follows by dilation.

For concavity put $\Psi(t)=(K*\beta_1)(te_1)$, $A_0=a/2$, and $b_0=(d-a)/2$. For
$0<t<1$,
\begin{equation}\label{eq:31}
 -\Psi'(t)=a t\,\frac{\displaystyle\int_0^1
 z^{A_0}(1-z)^{b_0-1}(1-t^2z)^{b_0-1}\,dz}
 {\displaystyle\int_0^1 z^{A_0}(1-z)^{b_0-1}\,dz}.
\end{equation}
Here is a derivation. Move the derivative to the unit ball boundary. With $Z$
the first coordinate on the uniform unit sphere in $\mathbb R^d$,
$-\Psi'(t)=d\,\mathbb E[Z(1+t^2-2tZ)^{-a/2}]$.
The boundary formula follows also by differentiating the translated domain,
whose boundary stays away from the singularity. Integration by parts in the
density proportional to $(1-Z^2)^{(d-3)/2}$ gives $a t$ times the spherical mean
of $|e_1-t\omega'|^{-a-2}$ in dimension $d+2$. Indeed $\mathbb
E[Z\phi(Z)]=\mathbb E[(1-Z^2)\phi'(Z)]/(d-1)$ and $\mathbb E[1-Z^2]=(d-1)/d$.

For completeness the spherical mean of $|e_1-t\omega'|^{-p}$ in dimension $D$
has coefficients of $t^{2j}$
\[
 \frac{(p/2)_j((p+2-D)/2)_j}{j!(D/2)_j},
\]
where $(c)_j$ is the rising factorial and odd coefficients vanish by symmetry.
Indeed the spherical Taylor coefficient of a smooth function at $e_1$ is
$\Delta^j/[4^j j!(D/2)_j]$ applied there, by the even moments $\mathbb E
Z_D^{2j}=(1/2)_j/(D/2)_j$ and rotation. Use $\Delta |x|^{-p}=p(p+2-D)|x|^{-p-2}$
repeatedly. The series converges for $|t|<1$, since the zeros of $1-2tZ_D+t^2$
lie on the unit circle and the analytic integrands are uniformly bounded on
smaller disks. With $p=a+2,D=d+2$, the binomial series in \eqref{eq:31} and the
beta moments give these same coefficients, proving \eqref{eq:31}.

It follows that $t^{a+1}(-\Psi'(t))$ is nondecreasing on $(0,1)$. For $b_0\le1$
both the prefactor $t^{a+2}$ and the integral are nondecreasing. For $b_0>1$ set
$z'=t^2z$. Up to a positive constant the expression is
\[
 \int_0^{t^2}(z')^{A_0}(1-z'/t^2)^{b_0-1}(1-z')^{b_0-1}\,dz',
\]
again nondecreasing. Thus $\Psi(t)$ as a function of $t^{-a}$ is concave, since
its derivative in that coordinate is $t^{a+1}(-\Psi'(t))/a$.

For $R<S$, $\mathcal B=d S^{-a}\int_0^1 z^{d-1}\Psi(zR/S)\,dz$. At fixed $S$
this is concave in $q_R$ by the preceding calculation. By degree-one homogeneity
this is joint concavity on $q_R>q_S$, using the perspective $y\,\mathcal
B(x/y,1)$ or Jensen with weights proportional to $y$. Symmetry gives the other
half, and $C^1$ across the diagonal joins the two restrictions on every segment.
This proves the assertion.

We will also need strictness. In \eqref{eq:31} the increase just proved is
strict, also for $b_0>1$ by the positive new integration interval. Thus
$\mathcal B(x,1)$ is strictly concave for $x>1$, and for $x<1$ by the strict
perspective inequality and symmetry. Its derivative is strictly decreasing
across the entire interval. Homogeneity therefore makes $\partial_1\mathcal
B(x,y)$ strictly increasing in $y$ for fixed $x$, and positive, since it is
nonnegative at every smaller positive $y$.

\Needspace{7\baselineskip}
\subsection{A comparison without assuming finite energy of the limit}\label{sec:7.2}

Use a radial decreasing density $v_i$ of mass $L_i$. Write
$s_i(h)=\int\min(v_i,h)$ and $h_i(s)$ for its inverse below the peak, $0<s<L_i$.
Let $R_i(s)$ be the radius of $\{v_i>h_i(s)\}$ and put
\[
 b_i(s)=(\omega R_i(s)^d)^{-1}=h_i'(s),\qquad q_i(s)=b_i(s)^\theta.
\]
The derivative is an almost-everywhere identity since $s_i'(h)=|\{v_i>h\}|$ and
the inverse is locally bi-Lipschitz in the open range. Passing down to zero
gives $h_i(t)=\int_0^t b_i(s)ds$. Layer cake gives
\begin{equation}\label{eq:32}
 \begin{gathered}
 v_i=\int_0^{L_i}\beta_{R_i(s)}ds,\qquad
 U(v)=\sum_i\frac{m k_i}{\theta}\int_0^{L_i} h_i(t)^\theta dt,\\
 W(v)=\tfrac12\sum_{ij}a_{ij}\int_0^{L_i}\int_0^{L_j}
                  \mathcal B(q_i(s),q_j(t))\,dt\,ds .
 \end{gathered}
\end{equation}
All are nonnegative identities, including possible infinite values.

Suppose now the diffuse alternative of \S\ref{sec:6} holds. For any competitor
of these same retained masses first rearrange each entry radially decreasing by
the Riesz inequality. Use tildes for its coordinates. The tangent inequality of
\S\ref{sec:7.1}, Euler homogeneity and symmetry yield
\[
 \begin{aligned}
 W(\tilde v)&\le\sum_i\int_0^{L_i}\tilde q_i(s) C_i(s)\,ds,\\
 C_i(s)&=\sum_j a_{ij}\int_0^{L_j}\partial_1\mathcal B(q_i(s),q_j(t))\,dt\\
 &=\frac{b_i(s)^{1-\theta}}{\theta}
         \int_{B_{R_i(s)}}(V_i^w(x)-V_i^w(R_i(s)))\,dx .
 \end{aligned}
\]
The last formula is \eqref{eq:30} mixed over balls. The potential is locally
integrable and finite at positive radii. At radius $R_i(s)$ the \emph{inner}
trace of $v_i$ is at least $h_i(s)$, even if the density jumps to zero there.
Equation \eqref{eq:29} and nonnegative confinement imply for $0<|x|<R_i(s)$
\[
  V_i^w(x)-V_i^w(R_i(s))
          \le k_i m\int_{h_i(s)}^{v_i(x)} z^{\theta-1}dz.
\]
Integration by layers gives
$C_i(s)\le(k_i m/\theta)b_i(s)^{1-\theta}\int_s^{L_i}h_i(t)^{\theta-1}dt$.
Tonelli and the bound
\[
 \int_0^t\tilde b_i(s)^\theta b_i(s)^{1-\theta}ds
                      \le\tilde h_i(t)^\theta h_i(t)^{1-\theta}
\]
by H\"older give $W(\tilde v)\le U(\tilde v)$. Thus $S(L)\le1$. No difference of
infinite energies has been taken.

\Needspace{7\baselineskip}
\subsection{The intervening scales}\label{sec:7.3}

Choose $0<\xi<\min_i M_i$ so that $(1-\xi/\min_i M_i)^{1-\theta}S(M)>1$. By
\S\ref{sec:1} and \S\ref{sec:7.2} any moving-scale limit retaining total mass at
least $M_\Sigma-\xi$ is a single common atom. Choose
\[
             M_\Sigma-\xi<q_0<q_1<q_2<M_\Sigma .
\]
Take the least radius $a_n$ of a ball containing $q_0$ total mass and an
attaining center $y_n$. The mass maximum over centers is continuous in radius by
absolute continuity of integration on sets of small volume, is attained at
positive values by decay at infinity, and runs from zero to $M_\Sigma$ in the
limit. With this center take radii $b_n,c_n$ containing $q_1,q_2$ respectively.
Here $b_n$ denotes a radius only. Tightness supplies a fixed ball $B_L$ of mass
above $\max(q_2,M_\Sigma-q_0)$. Hence $a_n\le L$, the core meets $B_L$,
$|y_n|\le2L$ and $c_n$ can be taken $\le3L$.

At scale $b_n$ a limit retains at least $q_1$ in the closed unit ball by the
compact-set upper bound. Thus $a_n/b_n\to0$, since otherwise a smaller fixed
open ball about the atom would have prelimit masses $\le q_0$ and lower limit
$\ge q_1$. At every scale $\rho_n\in[b_n,c_n]$ the limiting atom is at zero by
the core in closed balls of vanishing relative radius. With $R_x=|x-y_n|$ this
implies
\begin{equation}\label{eq:33}
 \sup_{b_n\le\rho\le c_n}\int_{l\rho\le R_x\le L'\rho} f_\Sigma^{(n)}\to0
                    \qquad(0<l<L'<\infty) .
\end{equation}
Otherwise take a violating sequence and use the compact annulus bound. In
particular $b_n/c_n\to0$ by the positive intervening mass. Also $c_n\to0$ since
a subsequence bounded below preserves tightness at that scale, forcing all mass
into the limiting open unit ball, contrary to its prelimit mass $q_2$.

For $\rho=2^j b_n\le c_n$, $j\ge0$, and additionally $\rho=c_n$, put
\[
 Z_\rho=\int_{\rho/2\le R_x\le4\rho} f_\Sigma^{(n)}
                                  +\rho^{2a+2}\varepsilon_n^2 .
\]
The maximum tends to zero by \eqref{eq:33}, and the sum is bounded by overlap
and geometric summation. Rescale to each such unit annulus. On a fixed finite
half-ball cover with full balls inside the enlarged annulus the added fields are
bounded and \eqref{eq:20} applies, with fixed ball scaling constants. It gives
\[
 \int_{\rho\le R_x\le2\rho} R_x^a P^{(n)}\le C Z_\rho^{1+\zeta}.
\]
Indeed $d(m-1)=a$ removes the scale, and $\eta+\beta=1+\zeta$. Summing gives
$\int_{b_n\le R_x\le2c_n}R_x^a P^{(n)}=o(1)$ regardless of the number of shells.

Take smooth nondecreasing $\chi$ zero through one and one from two on. Use
\eqref{eq:15} with
\[
 Z=(x-y_n)R_x^a\chi(R_x/b_n)(1-\chi(R_x/c_n)).
\]
Its derivative is $O(R_x^a)$ on the specified shells and zero elsewhere, and
$|Z|\le C c_n^{a+1}$. Both the pressure term and the left side tend to zero, the
latter by $D_{X_{R_n}}\to0$ and boundedness of $X_{R_n}$ on the support. But the
paired kernel of \eqref{eq:15} is nonnegative when both radii are $\le c_n$, by
monotonicity of the radial field magnitude. For $2b_n\le R_x\le c_n$ and $R_y\le
a_n$ it is at least $\frac12(2/3)^{a+2}$ by $R_y/R_x\le1/2$. The selected outer
mass is $q_2-q_1-o(1)$ and \emph{each} core species has mass at least
$M_j-(M_\Sigma-q_0)>0$. Each row has an edge, giving a strictly positive lower
bound.

For the possible losses outside $c_n$, scale at $c_n$ and divide the field by
$c_n^{a+1}$, leaving the paired kernel invariant. The new fields are uniformly
bounded and Lipschitz, supported through radius two. A contributing pair at
separation below $1/2$ with one radius above one has both radii in $[1/2,3]$.
The scaled mass on $[1/4,4]$ vanishes by \eqref{eq:33}. Estimate \eqref{eq:20}
on a finite cover implies vanishing pressure on $[1/2,3]$, so \eqref{eq:4} makes
these pairs negligible. For separated pairs within any fixed ball one factor is
in a vanishing annulus. Beyond radius $L'>4$ the absolute cost is
$O((L'-2)^{-a-1})$ by mass. Let $n$ and then $L'$ tend to infinity. This
contradicts \eqref{eq:15} and proves \eqref{eq:26}.

\Needspace{7\baselineskip}
\subsection{End of the balanced proof}\label{sec:7.4}

On a putative global solution restart at a positive time, now denoted zero.
Physical energy is nonnegative by \S\ref{sec:5}. Put $l=(1+(a+2)t)^{1/(a+2)}$,
$\tau=\log l$, $f_i(x,\tau)=l^d u_i(lx,t)$. In this time
\[
 \begin{aligned}
 F(f)'&=aF(f)-D(f),\\
 J_R(f)'&=-\sum_i\int X_R\cdot\sqrt{f_i}g_i-\sum_iw_i\int x\cdot X_R f_i,\\
 (F(f)+J_R(f))'&=-D_{X_R}+L_R+\sum_i w_i\int (|X_R|^2-x\cdot X_R) f_i\\
 &\le-D_{X_R}+C\mathcal P(2R).
 \end{aligned}
\]
Use $dt/d\tau=l^{a+2}$, \eqref{eq:14}, the compact test $\Phi_R$ minus its
exterior constant and \eqref{eq:25}. Choose $\rho$ in \eqref{eq:26} still
smaller so $C\rho^\eta(1+s^\beta)\le s/2$ for $s\ge c$, with the constant of
\eqref{eq:24} included. While $\mu(R)\le\rho$ and $R\ge R_0$, the derivative is
$\le-c/2$. But $F(f)+J_R(f)\ge (\min_i w_i)R^2\mu(R)/2$. Divide the initial
value by $R^2$ and use dominated convergence to fix one large $R$ forcing
$\mu(R)\le\rho/2$ throughout by continuity. The resulting strictly negative
eventual energy sum is impossible. This completes Theorem~\ref{thm:2}.

\Needspace{7\baselineskip}
\section{A directed multiplier for every Riesz power}\label{sec:8}

For $d-2<a<d$ the scalar pressure law is related to the fractional plasma
problem. With $s=(d-a)/2$, the power of the positive part is
$1/\theta=d/a<(d+2s)/(d-2s)$. See Chan, Gonz\'alez, Huang, Mainini and
Volzone~\cite[Theorem~1.1]{CGHMV} for scalar ground-state uniqueness at fixed
positive cutoff. We compare directed rows at prescribed masses by the layer
labels in \eqref{eq:35}.

Fix one interacting strongly connected group and use only internal arrows. Write
$p_i(f)=D_i m f^\theta/\theta$. For a stationary radial nonincreasing profile in
Theorem~\ref{thm:3},
\begin{equation}\label{eq:34}
 p_i(f_i(r))=\lambda(V_i(r)-V_i(R_i))\quad(0\le r\le R_i),
\end{equation}
where $R_i$ is its support radius and $V_i$ uses the original coefficients.
Indeed a distributionally divergence-free radial flux has zero radial constant
by testing through the origin. Divide by the density on compact positive
subintervals and use continuity up to the edge. Conversely the profiles
constructed below with \eqref{eq:34} have zero flux. Ball potentials are
strictly decreasing for $r>0$, as follows by the boundary integral in
\S\ref{sec:7.1} pairing opposite hemispheres for $r\ne R$, and continuity at
$R$. Thus each $V_i$ strictly decreases.

\Needspace{7\baselineskip}
\subsection{Existence and retention}\label{sec:8.1}

For small $\epsilon>0$ add quadratic confinement. Given radial nonincreasing
inputs of masses $M_i$ bounded by one, take
\[
 H_i(r)=\epsilon r^2/2+\lambda(V_i(0)-V_i(r)),\qquad
 g_i(r)=\left[\frac{\theta}{D_i m}(c_i-H_i(r))_+\right]^{1/\theta}.
\]
Choose the unique $c_i$ giving mass $M_i$, by continuous strict increase. If the
output edge is $R_i$, the inside difference $c_i-H_i(r)$ dominates
$\epsilon(R_i^2-r^2)/2$. Thus all output radii are bounded by some $R_\epsilon$
depending only on masses, diffusivities and confinement. At $\lambda=0$ the
peaks tend to zero as $\epsilon\downarrow0$ by scaling the truncated parabolas.
Increasing $\lambda$ strictly increases each mass root, unboundedly since at
fixed root the mass tends to zero by strict potential decrease and dominated
convergence. Choose $\lambda$ uniquely so the largest output peak equals one. On
the convex compact set of the indicated inputs supported through $R_\epsilon$
this defines a continuous self-map in product $L^1$. Compactness follows by
monotone selection, nonemptiness by the zero-coupling outputs, continuity by
\eqref{eq:17} on absolute differences and bracketing first the mass roots and
then the peak root. Schauder gives a fixed point.

At a fixed point take the smallest half-mass radius $R$, realized by $j$, and
choose an outgoing neighbor $i$. Every support extends through $R$. In the ball
mixture \eqref{eq:32} at least $(1/2-2^{-d})M_j$ weight has radii $\le2R$
because larger balls put at most $2^{-d}$ of their mass inside $R$. For such
unit-mass balls the potential drop between $R/2$ and $R$ is at least $c R^{-a}$.
Scale to $R=1$ and minimize over radii in $[0,2]$, using the point limit at zero
and strict decrease. Hence
\[
          p_i(f_i(R/2))\ge c\lambda M_j R^{-a},\qquad
          M_i\ge c'(\lambda M_j)^{1/\theta}
\]
by $a/\theta=d$. This bounds $\lambda$ independently of $\epsilon$.

The potentials are locally equicontinuous by bounded densities, local kernel
integrability and bounded mass, by translating the kernel on a fixed ball and
controlling the far gradient. Thus the pressures extended by zero are locally
equicontinuous. Pass to local uniform limits as $\epsilon\downarrow0$, with a
peak one retained, masses at most the prescribed ones and potentials converging
locally uniformly by splitting near and far. The limiting multiplier is positive
since otherwise every limit is constant. If vertex $j$ has nonzero limit, a
neighbor $i$ cannot have support radii tending to infinity on a subsequence. For
every fixed sufficiently large $r$ compare $r$ with $2r$. A fixed positive mass
of $j$ in a fixed ball gives fixed positive mixture weight on balls of bounded
radii, by the preceding mixture argument with a sufficiently large enlargement.
Other ball contributions have nonnegative drop. Thus $p_i(f_i(r))\ge c r^{-a}$
in the limit for every large $r$. This contradicts integrability. Strong
connectivity propagates bounded supports and mass retention, including back to
the first vertex. Equation \eqref{eq:34} follows by convergence, using the
strictly decreasing limiting potentials to identify the edges.

For clarity, the profiles have bounded continuous first derivatives and are
smooth near their centers. Here is the local potential regularity used in this
assertion. A bounded input on a larger ball gives a gain of every H\"older order
$<\min(1,\delta)$ for its potential on a smaller ball. If the input is
$C^\beta$, $0<\beta<1$, the gain is to any noninteger order
$s<\min(2,\beta+\delta)$ above $\beta$. Indeed localize the kernel smoothly near
zero and decompose in smooth annuli of radius $l=2^{-j}$. Its order-$k$
derivative has $L^1$ norm $O(l^{\delta-k})$ and for $k\ge1$ has integral zero.
Subtract the value of the input there to get $O(l^{\delta+\beta-k})$. Sum
derivatives at radii larger than the increment using the next derivative. At
smaller radii sum the derivative bound directly for $s>1$, and for $s<1$ use
$O(l^\delta |\text{increment}|^\beta)$ on increments. The same argument with
$\beta=0$ starts the iteration. Separated contributions are smooth, and on
interior subballs one can repeat with localized derivatives of the input. The
positive-part power $1/\theta>1$ is locally Lipschitz and $C^1$, so
\eqref{eq:34} bootstraps through $C^1$ for the densities and to every order
where all inputs are positive near zero. At the support edge $f_i^\alpha$ is a
power $\alpha/\theta>1$ of the positive pressure, giving the claimed Sobolev
properties. The inward pressure slope is strictly positive in magnitude at every
positive radius up to the inner edge trace. For the field use \eqref{eq:32}, the
nonnegative difference quotients and Fatou on any positive mixture of balls with
radii away from the evaluation radius. Such radii exist by strict decrease. This
also gives a strictly negative second radial derivative of $V_i$ at zero by
\eqref{eq:31} and any compact positive range of source radii. Thus
$f_i(0)-f_i(r)\sim c_i' r^2$ with $c_i'>0$. The same regularity argument applies
to any competing profile in Theorem~\ref{thm:3}.

\Needspace{7\baselineskip}
\subsection{Comparing layers counted from the top}\label{sec:8.2}

Use the layer coordinates of \eqref{eq:32} but now label the layers \emph{from
the peak}. For $0<t<M_i$ write $b_i(t)$ for the reciprocal volume,
$q_i=b_i^\theta$, and $h_i(t)=\int_t^{M_i} b_i(v)\,dv$ for the height. Formula
\eqref{eq:30} and the pressure identity \eqref{eq:34} give
\begin{equation}\label{eq:35}
 D_i m\, b_i(t)^{1-\theta}\int_0^t h_i(v)^{\theta-1}\,dv
     =\theta\lambda\sum_j\chi_{ij}
          \int_0^{M_j}\partial_1\mathcal B(q_i(t),q_j(v))\,dv.
\end{equation}
This is the layer computation of \S\ref{sec:7.2} with equality, reversed labels
and no symmetry required. By continuity it holds at every interior label and at
the bottom by one-sided limit. The bottom $b_i(M_i)$ is positive and finite. The
integral is finite there since $h_i(v)$ is comparable to $M_i-v$ near the
bottom. At the top $b_i(t)\sim c_i''t^{-d/(d+2)}$ by the quadratic drop and
$t=\int(f_i-h_i(t))_+$.

For the endpoint comparison note that $\partial_1\mathcal B(x,y)=\mathcal
T(y/x)$, a positive continuous strictly increasing function of the ratio. As
$z\downarrow0$, $\mathcal T(z)\sim c z^{1+2/a}$ with $c>0$ by
\eqref{eq:30}--\eqref{eq:31}, taking $R/S=z^{1/a}$ and subtracting the boundary
value from the ball average of the quadratic expansion. As $z\to\infty$,
\eqref{eq:30} with a shrinking source ball and fixed target gives a finite
positive limit, since $K$ is locally integrable and strictly decreasing. In
particular
\begin{equation}\label{eq:36}
                \inf_{z>0} \mathcal T(z/b)/\mathcal T(z)\longrightarrow1
                         \qquad (b\downarrow1).
\end{equation}
This follows from the two endpoint asymptotics and uniform continuity on compact
subintervals.

Compare profiles $f,g$ of masses $M\ge N>0$ entrywise with
$\lambda_f\ge\lambda_g$. By a common spatial dilation of $f$ arrange
\[
          b_i^f(t)\ge b_i^g(t)\quad(0<t\le N_i),\qquad
          \min_{i,\,0\le t\le N_i} b_i^f(t)/b_i^g(t)=1 .
\]
Indeed dilation multiplies every reciprocal volume by the same factor, and the
ratios have finite positive top limits. Thus $h_i^f\ge h_i^g$ on the same
labels. For a row whose mass or layer function differs, the height inequality is
strict at the top and in a neighborhood of it. At a contact in this row with
$t>0$ the left side of \eqref{eq:35} is strictly smaller for $f$ by
$\theta-1<0$, while the right side is at least as large by \S\ref{sec:7.1}. At a
top contact the ratio of left sides tends to $(h_i^f(0)/h_i^g(0))^{\theta-1}<1$
while the right ratio has lower limit at least one by \eqref{eq:36}. Both are
impossible. Thus a contacting row is identical. Then \eqref{eq:35} forces equal
multipliers and identical incoming neighbors by strict increase of $\mathcal T$
and positivity of every extra layer. Strong connectivity forces identity
throughout. This proves uniqueness up to dilation and strict decrease in each
mass.

For mass vectors converging to a positive vector, normalize peaks to one and
repeat the compactness and retention argument with zero confinement. Its
constants are uniform on such a sequence. Uniqueness identifies the multiplier
of every limit, proving continuity. Multiplying densities by $b$ changes
$\lambda$ by $b^{\theta-1}$. In the balanced case testing the stationary
equation with dilation gives $U=\lambda W$ by \eqref{eq:15}.
Section~\ref{sec:7.2} with coefficients $\lambda a_{ij}$ also gives $\lambda
W(\tilde f)\le U(\tilde f)$ for all competitors. This proves
Theorem~\ref{thm:3}.

\Needspace{7\baselineskip}
\section{Directed comparison up to Newtonian singularity}\label{sec:9}

In \S\S\ref{sec:9}--\ref{sec:10} assume $0<a\le d-2$, so $d\ge3$, $\gamma\le1$.
Write $s=\omega r^d$ for volume, $P_0(s)=d\omega^{1/d}s^{1-1/d}$ for perimeter,
$P_0^2=K_0s^n$ with $n=2-2/d$, $K_0=d^2\omega^{2/d}$. The positive operator
replacing Newton's law is
\[
 T=-\Delta K=
 \begin{cases} a(d-2-a)|x|^{-a-2},&a<d-2,\\
                a\sigma\,\delta_0,&a=d-2.
 \end{cases}
\]
This follows by radial differentiation and the flux at the origin. For radial
$v$ write $Q(s)=\int_{B_r}v$, and
\begin{equation}\label{eq:37}
 \mathcal A[Q]\,(s)=\int_{B_r}T*v
                 =\int_0^\infty Q(z)\,d\mu_s(z),\qquad
 \|\mu_s\|=C_T s^{1-\gamma}.
\end{equation}
Here $\mu_s$ is minus the Stieltjes derivative of
$(T*\mathbf 1_{B_r})((z/\omega)^{1/d})$ in $z$, with the right-continuous
version. This is positive by ball overlap, has the indicated mass by scaling,
and in the Newtonian case is $a\sigma$ times point mass at $s$. The formula
follows by parts, including signed radial inputs. For $\gamma<1$ its mass on
every nonempty open subinterval is positive by strict decrease of the potential
of a ball. Define $A_i[Q]=\sum_j\chi_{ij}\mathcal A[Q_j]$ with internal sums
when working on one component. Scaling gives
\[
       \mathcal A[Q(\cdot/L)]\,(Ly)=L^{1-\gamma}\mathcal A[Q]\,(y).
\]
For a radial continuous compact density $q=Q'$ the ratio $\mathcal A[Q]\,(s)/s$
is continuous through zero, with limit $(T*v)(0)$. For bounded integrable inputs
the convolution is bounded by $C_M B^\gamma$ by splitting at $B^{-1/d}$ (or
directly for the delta), and its ball integral has bounded slope. For $Q$ from
\S\ref{sec:8}, $A_i[Q]\,(y)/y$ is positive with positive minimum through every
bounded interval, including zero.

\Needspace{7\baselineskip}
\subsection{Upper bounds without symmetry of the data}\label{sec:9.1}

Set $C_i(h,t)=\int(u_i-h)_+$ and $s_i(h,t)=|\{u_i>h\}|$ for $h>0$,
$C_i(0,t)=M_i$. Each $C_i$ is jointly continuous and convex in height, with
derivative $-s_i$ almost everywhere. Let $U_i^*(s,t)$ denote the integral of the
decreasing rearrangement up to volume $s$. Then
\begin{equation}\label{eq:38}
 U_i^*(s,t)=\inf_{l\ge0}(C_i(l,t)+ls),\qquad
 \int_E T*u_i\le \mathcal A[U_i^*]\,(|E|).
\end{equation}
The first equality follows by taking a threshold filling the volume, splitting
tied levels if needed. The second is Riesz rearrangement, or direct for the
point mass. In particular an excess of at most $b$ over a comparison entropy at
all heights costs at most $C_Ts^{1-\gamma} b$ in the right side of
\eqref{eq:38}.

For each constant $z\ge0$, in distributions on positive heights,
\begin{equation}\label{eq:39}
 (C_i)_t\le D_i m h^\theta\{z^2(C_i)_{hh}-2zP_0(s_i)\}
                  +h\sum_j\chi_{ij}\int_{\{u_i>h\}}T*u_j .
\end{equation}
Integrate the entropy against a nonnegative smooth height test $\phi$ supported
away from zero and apply \eqref{eq:7}. The diffusion gives $-D_i m\int
u_i^\theta\phi(u_i)|\nabla u_i|^2$. Use $-|\nabla u_i|^2\le z^2-2z|\nabla u_i|$,
with the first term given by the pushforward of Lebesgue measure at positive
heights and the second by coarea and isoperimetry. Truncations on positive bands
have integrable gradients by finite band volume. In the drift integrate by parts
with primitive $\int_0^{u_i}h\phi(h)\,dh$, using the bounded field divergence.
Time testing gives \eqref{eq:39}, including joint tests by time-dependent
testing. No differentiability of inverse distribution functions at a plateau is
required.

Consider cumulative comparison profiles $Q_i(s,t)=\int_0^s q_i(v,t)\,dv$ with
fixed masses, continuous decreasing densities strictly decreasing with
continuous negative derivative on the positive spatial interior, continuous
peaks and support edges, and continuous $(Q_i)_t$ in the interior. They vanish
in density beyond finite support. Write $\bar C_i(h,t)=\sup_s(Q_i(s,t)-hs)$.
Allow a continuous upper bound $E_i(s,t)$ on the incoming $\sum_{j\
{\mathrm{outside}}}\chi_{ij}\int_E T*u_j$ for $|E|=s$. If
\begin{equation}\label{eq:40}
 (Q_i)_t\ \ge\ D_i K_0 s^n(q_i^m)_s+q_i(A_i[Q]+E_i)
                 \qquad (0<s<|\operatorname{supp}q_i|),
\end{equation}
then $C_i\le\bar C_i$ persists from initial ordering, assuming it at zero
height. One may start comparison profiles at point masses, meaning $\bar
C_i(h,0)=M_i$ continuously for bounded heights. We use this assertion only on
bounded solution intervals.

For a proof maximize $e^{-Lt}(C_i-\bar C_i)$ over the group, heights and a
closed time interval. If positive the maximum $b$ occurs at $t_*>0,h_*>0$, with
height bounded by the solution bound. At contact the two one-sided slopes of
$C_i$ agree with the derivative of $\bar C_i$ by convexity. The latter is $-s_*$
for the maximizing volume, including zero at or above the peak. Zero slope for
$C_i$ would give $C_i=0$, impossible. Hence $s_*>0$ is interior,
$h_*=q_i(s_*,t_*)$ and
\[
           (\bar C_i)_{hh}=-1/(q_i)_s,\qquad
           (\bar C_i)_t=(Q_i)_t(s_*,t_*).
\]
All nearby slopes of $C_i$ converge to $-s_*$ by bounding between secants and
using joint continuity. In \eqref{eq:39} freeze $z=P_0(s_*)/(\bar C_i)_{hh}>0$.
At contact the diffusion expression for $\bar C_i$ is exactly $D_i K_0
s_*^n(q_i^m)_s$. By \eqref{eq:37}--\eqref{eq:38} the internal drift excess at
nearby points costs at most
$h C_T s_i^{1-\gamma} b e^{Lt}\sum_j\chi_{ij}$. Since $s_i\le M_i/h$, the
coefficient is bounded on the full range of possible contacts independently of
$L$. Choose $L$ strictly larger than this bound. Equations
\eqref{eq:39}--\eqref{eq:40} and continuity of the comparison fields imply that
$v=C_i-\bar C_i-be^{Lt}\le0$ satisfies $v_t-D_i m z^2 h^\theta
v_{hh}\le-\epsilon_0$ on a small backward rectangle for some $\epsilon_0>0$.

To justify the strict contradiction, on a rectangle with bottom time $t_b$ and
height half-width $r_0$, add $c(t-t_b)(r_0^2-(h-h_*)^2)$ to $v$ for $c>0$
sufficiently small. The result is still a subsolution with nonpositive parabolic
boundary. Divide by the smooth strictly positive time-independent coefficient,
take forward time averages on the shortened rectangle and test by the positive
part. Integration by parts gives nonincrease of its squared weighted norm. The
initial averaged positive part tends to zero by continuity, and spatial testing
is legitimate by local Lipschitz continuity in height. Passing to the limit and
using continuity at the top contradicts contact. Consequently \eqref{eq:40}
gives $\|u_i(t)\|_\infty\le q_i(0,t)$.

\Needspace{7\baselineskip}
\subsection{Lower bounds for radial solutions}\label{sec:9.2}

For radial solutions write $H_i(s,t)=\int_{B_r}u_i(t)$. Radial integration gives
\begin{equation}\label{eq:41}
       (H_i)_t=D_i K_0 s^n\partial_s((H_i)_s^m)+(H_i)_s A_i[H] .
\end{equation}
Indeed $-\sigma r^{d-1}V_i'(r)=A_i[H]\,(s)$, and the test
$\int_s^\infty\varphi(z,t)dz$ through the origin excludes an integration
constant. On compact strips in $s>0$ the time derivative and the spatial
derivative of the flux power are locally square integrable. The masses have
continuous time traces and bounded slopes on bounded solution intervals.

We use comparison for bounded nondecreasing cumulative sub- and supersolutions
$J,H$ with these regularities, zero value at zero, bounded nonnegative slopes,
and ordered limiting masses at infinity uniformly on each compact time interval.
In the applications the subsolution slopes have uniformly compact support in
volume on each such interval, or we compare a compactly supported pure diffusion
profile. The same proof applies when $s^{1-\gamma}(J_i)_s$ is bounded. Known
external inputs may be replaced in the subsolution by smaller ones. Suppose
$b=\max_{i,s,t} e^{-Lt}(J_i-H_i)>0$. Uniform ordering at infinity and bounded
slopes at zero keep positive contact in a compact interior strip. For
$v_i=J_i-H_i$ the drift difference is bounded above by
\[
             (v_i)_s\, (A_i[H]+E_i)+ C (J_i)_s s^{1-\gamma} b e^{Lt}
\]
by \eqref{eq:37}, where $E_i$ is the actual incoming ball integral, locally
Lipschitz in $s$ uniformly. For $L$ larger than the bounded coefficient,
$w=v_i-be^{Lt}+\varepsilon$ satisfies
\[
 s^{-n}w_t\le D_i K_0\partial_s((J_i)_s^m-(H_i)_s^m)
                  +s^{-n}(A_i[H]+E_i)w_s
\]
for each row. Choose $0<\varepsilon<b/2$. The positive parts vanish initially
and near both spatial ends uniformly. Test with $w_+$, use monotonicity of the
flux power and integrate the drift by parts on the compact strip. Gronwall gives
$w_+=0$, contradicting contact. This proves the needed radial comparison.
Piecewise smooth profiles below have continuous flux powers across their moving
edges and the specified local time derivatives.

\Needspace{7\baselineskip}
\subsection{Scales and the mass threshold}\label{sec:9.3}

For the profiles of \eqref{eq:34} write $Q_i(y)=\int_{B_{(y/\omega)^{1/d}}}f_i$,
$q_i=Q_i'$, $S_i$ the support volume. They solve
\[
           D_i K_0 y^n(q_i^m)'=-\lambda q_i A_i[Q]\,(y).
\]
For $Q_i(s/L(t))$, $y=s/L$, the residual in \eqref{eq:40}, left minus right, is
\begin{equation}\label{eq:42}
 \frac{q_i(y)}{L}\left[-L'y+(\lambda-1)L^{1-\gamma} A_i[Q]\,(y)
                                      -E_i(Ly,t)\right],
\end{equation}
using $n-m=1-\gamma$. In a singleton without a loop take
$q(y)=H(1-y^{2/d})_+^{1/\theta}$ with $H$ fixed by mass. Replace $(\lambda-1)
A_i[Q]\,(y)$ in \eqref{eq:42} by $c_i H^\theta y$, $c_i=2D_i K_0 m/(d\theta)$.
The pure solution has $L'=c_i H^\theta L^{1-\gamma}$.

A bounded initial datum is ordered below the comparison if $L(0)S_i\le M_i/B(0)$
by concavity of $Q_i$ and the upper bound $\min(B(0)s,M_i)$ on arbitrary sets.
Process components in topological order. For previous bounded groups the
incoming term is $\le b(t)s$ with $b$ an upper bound on the negative divergence
of each incoming velocity. On any fixed finite horizon take a constant majorant. When
$\lambda\ge1$, $L'=-b L$ suffices, proving globality by \eqref{eq:2} and
positive-time restart. If critical groups have no incoming edges, take them
stationary. For a strictly subcritical group let $g>0$ be a lower bound on
$(\lambda-1)A_i[Q]\,(y)/y$ through its positive supports, using the pure
convention. With earlier heights $\le C B(0)$ one has $b\le C'B(0)^\gamma$. A
small constant multiple of $1/B(0)$ for $L$ makes $b L^\gamma\le g$. This proves
the uniform estimate. If every group is strictly subcritical take $L=(\kappa
t)^{1/\gamma}$ from a point mass. Earlier heights $\le C t^{-1/\gamma}$ give
$b\le C'/t$. Choose $\kappa(1/\gamma+C')\le g$. Contact in \S\ref{sec:9.1}
occurs at a positive time, so this proves decay from bounded starts and then
from integrable data by restart.

If $\lambda<1$, take $\beta_1<1$ close enough to one that
$\beta_1>\lambda\beta_1^\theta$. A radial subsolution ignoring all incoming
edges is $\beta_1 Q_i(s/L)$ with $L'=-c L^{1-\gamma}$, where
\[
       0<c\le(\beta_1-\lambda\beta_1^\theta)
                           \min_i\inf_{0<y\le S_i} A_i[Q]\,(y)/y .
\]
This follows by substituting in \eqref{eq:41}. Its scale reaches zero in finite
time.

To start below any hypothetical global radial solution, at a common positive
Sobolev time take a nonzero smooth radial bump below each density in a positive
annulus, possible by one-dimensional continuity away from zero. The radial pure
porous-medium evolution of each bump is a lower comparison by \eqref{eq:41},
since all inputs are nonnegative. It has bounded support on finite intervals by
comparison with a sufficiently large centered positive-age Barenblatt solution.
It dominates a small translated positive-age Barenblatt profile initially
supported in a ball in the positive annulus, by ordinary scalar porous-medium
comparison (see V\'azquez~\cite{Vaz}, Cauchy problem). This profile expands
without bound and is positive around zero at sufficiently large finite times.

Thus at a common time $H_i(s)\ge c_*s$ for small $s$, and $H_i(s)\ge\beta_1 M_i$
for large $s$. On the intermediate interval $H_i(s)/s$ has positive minimum. A
sufficiently large initial $L$ orders the shrinking profiles. Since
$H_i(s,t)/s\ge\beta_1Q_i(s/L)/s$ and the right limit at zero is $\beta_1
q_i(0)/L$, finite-scale collapse is incompatible with global boundedness on
compact intervals. This proves the asserted radial breakdown.

\Needspace{7\baselineskip}
\section{Growth at a critical component}\label{sec:10}

Suppose $S_{\mathrm{dir}}=1$ and one incoming edge from outside reaches $o$ in a
critical component. Use a pure porous-medium profile of the correct mass at the
sending vertex as its initial datum. For radial solutions \eqref{eq:41} bounds
that sender's enclosed mass below by the pure evolution with volume scale
$R(t)=(R_0^\gamma+v t)^{1/\gamma}$, $v>0$. By \eqref{eq:37}, for fixed $Y>\max_i
S_i$ the external field integral at $o$ is at least
\begin{equation}\label{eq:43}
                e\,s/(1+t)\qquad (0<s\le Y)
\end{equation}
for some $e>0$. Indeed scale out $R$, using the positive minimum of the ball
average of $T$ convolved with the unit profile through $Y/R_0$ (take $R_0>Y$).
This yields a factor $R^{-\gamma}$. We need the lower bound only on the active
comparison supports.

\Needspace{7\baselineskip}
\subsection{\texorpdfstring{Propagation through one edge when $\gamma<1$}{Propagation through one edge for gamma below one}}\label{sec:10.1}

Use constants $h_i>0$ and set
\[
 L=\ell(1+t)^{-b},\qquad \epsilon=L^\gamma/(1+t),\qquad
 y=s/L,\qquad J_i(s,t)=Q_i(y e^{\epsilon h_i}).
\]
The internal right side of \eqref{eq:41} divided by $(J_i)_s$ in the positive
interior equals
\[
 L^{1-\gamma}\sum_j\chi_{ij}\mathcal A[
      Q_j(\cdot\, e^{\epsilon h_j})-Q_j(\cdot\,e^{\epsilon h_i})]\,(y).
\]
Indeed applying the same constant dilation to \emph{every} input as to row $i$
gives a stationary vector, so its diffusion cancels exactly. With
$G_j(z)=zq_j(z)$, division by $L^{1-\gamma}\epsilon y$ gives uniformly for
$0<y\le Y$
\begin{equation}\label{eq:44}
               \sum_j c_{ij}(y)(h_j-h_i)+o(1),\qquad
               c_{ij}(y)=\chi_{ij}\mathcal A[G_j]\,(y)/y .
\end{equation}
To see uniformity down to zero, the derivative in the log dilation of $Q_j(z
e^h)$ is $G_j(z e^h)$. Its derivative in $z$ tends uniformly to $G_j'(z)$ as
$h\to0$, since $G_j'=q_j+zq_j'$ is continuous through zero and the edge,
compactly supported by \S\ref{sec:8}. Thus the first-variation remainder has
radial density $o(\epsilon)$ on a fixed ball, and convolution with locally
integrable $T$ divided after ball integration by $y$ still costs $o(\epsilon)$.

For each edge $c_{ij}$ is continuous and strictly positive on $[0,Y]$. For $y>0$
use \eqref{eq:37} and $G_j>0$ on the positive interior. At zero the value
divided by $\chi_{ij}$ is the central convolution of $T$ with the signed density
$G_j'$. In volume coordinates this is a positive constant times
\[
         \int_0^\infty z^{-\gamma}G_j'(z)\,dz
            =\gamma\int_0^\infty z^{-1-\gamma}G_j(z)\,dz>0 ,
\]
with zero boundary terms since $\gamma<1$. Thus a positive lower bound holds
even if the target has larger support than the sender.

Take $h_i=h_o\rho^{\operatorname{dist}(o,i)}$ with $h_o$ small relative to $e$
and $0<\rho<1$ sufficiently small. Row $o$ has loss at most $C h_o$. Each other
row has a predecessor contributing at least $c h_i/\rho$ before subtracting the
total loss $\le C h_i$. Hence the sum in \eqref{eq:44} plus $e\mathbf 1_{i=o}$ is
$\ge 2\nu>0$. By \eqref{eq:43} the external input supplies this term in the
divided inequality since $L^{1-\gamma}\epsilon=L/(1+t)$. Also
\[
             (J_i)_t/(J_i)_s=-L'y+L\epsilon' y h_i
                              \le b L^{1-\gamma}\epsilon y .
\]
Choose $0<b<\nu$ and then $\ell\le1$ sufficiently small. This proves the
subsolution inequality, including the plateau by continuity of the flux powers.

\Needspace{7\baselineskip}
\subsection{Newtonian endpoint}\label{sec:10.2}

Here $\gamma=1$, $n=m$. For the following computation only put
$c_{ij}=a\sigma\chi_{ij}$, so $\mathcal A[Q]=a\sigma Q$. The coefficients
multiplying the differences of constant dilations can vanish beyond a sender's
support. Use the following variable dilations from the directed Newtonian
argument.

Write $A_i^*=\sum_jc_{ij}Q_j$ for internal sums, $a_i(y)=D_i K_0 m y^m
q_i(y)^\theta$, and define the operator
\begin{equation}\label{eq:45}
 (\mathcal L h)_i=a_i h_i''+(2a_i/y-m A_i^*)h_i'
                      +\sum_jc_{ij}q_j(h_j-h_i) .
\end{equation}
Use continuous limits at zero and zero extensions of $q_i$ past their endpoints.
There exist positive smooth functions $h_i$ on $[0,Y]$ and $\nu>0$ with
\begin{equation}\label{eq:46}
                 (\mathcal L h)_i+e\mathbf 1_{i=o}\ge 2\nu
\end{equation}
on the entire interval. To see this, fix $0<r<\min_i S_i$ and set $h_i=\gamma_i
f$, $f(y)=(r+y)^{-p}$, $p\ge4$. For $r\le y\le Y$,
\[
 \frac{a_i f''+(2a_i/y-m A_i^*)f'}{f}-\sum_jc_{ij}q_j
 =\frac{p a_i}{(r+y)^2}(p+1-2(r+y)/y)
     +\frac{mp A_i^*}{r+y}-\sum_jc_{ij}q_j>0 .
\]
Indeed $A_i^*/y\ge\sum_jc_{ij}q_j$ and $A_i^*>0$ there. All off-diagonal inputs
are nonnegative. On $[0,r]$ the possible cost in row $i$ is at most $C\gamma_i$,
whereas each incoming edge delivers at least $c\gamma_j$ from its other
endpoint. Take $\gamma_o>0$ small relative to $e$, then
$\gamma_i=\gamma_o\rho^{\mathrm{dist}(o,i)}$ with $\rho>0$ small, using directed
distance. Every other row has a predecessor at one smaller distance. This proves
strict positivity and hence \eqref{eq:46} by compactness.

Let
\[
 L=\ell(1+t)^{-b},\qquad \epsilon=L/(1+t),\qquad
 y=s/L,\qquad z_i=y\exp(\epsilon h_i(y)),\qquad J_i(s,t)=Q_i(z_i).
\]
Extend $J_i$ constantly at $M_i$ for $y\ge Y$. Take $\ell\le1$ small enough for
$z_i'>0$ on $[0,Y]$, where primes indicate $y$ derivatives. In the region
$0<z_i<S_i$ divide the right side of \eqref{eq:41}, omitting exterior inputs, by
$(J_i)_s$. Using the stationary equation with $\lambda=1$ yields exactly
\begin{equation}\label{eq:47}
 T_i=\sum_jc_{ij}Q_j(z_j)
      -(y z_i'/z_i)^m A_i^*(z_i)
      +D_i K_0 m y^m q_i(z_i)^\theta (z_i')^{m-2}z_i''.
\end{equation}
Uniformly there, $T_i/(\epsilon y)=(\mathcal L h)_i+o(1)$ as $\ell\downarrow0$.
Indeed $z_i-y=\epsilon y h_i+O(\epsilon^2 y)$, $y z_i'/z_i=1+\epsilon y h_i'$,
and $z_i''=\epsilon(2h_i'+y h_i'')+O(\epsilon^2)$. Uniform continuity of the
extended $q_j$ gives a remainder $o(\epsilon y)$ in each $Q_j$. The last term
after division uses only the bounded factor $y^{m-1}$ and uniform continuity of
$q_i^\theta$. This avoids differentiating a power at a moving support edge.

The input in \eqref{eq:43} divided by $\epsilon y$ contributes at least $e$ at
$o$. On the other side
\[
 \frac{(J_i)_t}{(J_i)_s}
   =-L'y+L\epsilon'\frac{y h_i}{1+\epsilon y h_i'}
   \le b\epsilon y .
\]
Choose $0<b<\nu$ and then $\ell$ sufficiently small. This gives the lower
comparison in every row. On the plateau both derivatives vanish and the
diffusion flux power is continuous through the join. In both \S\S\ref{sec:10.1}
and~\ref{sec:10.2} take the radial densities with enclosed masses $J_i(s,0)$ as
data in this group, filling any other unspecified vertices by bounded radial
compactly supported densities of their masses. These data are nonnegative with
the prescribed masses, since the dilated arguments are increasing. Equation
\eqref{eq:41} now gives
\[
               B(t)\ge \lim_{s\downarrow0} J_i(s,t)/s
                       \ge q_i(0)\ell^{-1}(1+t)^b.
\]

This proves the necessity assertion in Theorem~\ref{thm:4}. The global upper
bound on every finite horizon was established independently in \S\ref{sec:9.3}.

\Needspace{7\baselineskip}
\subsection{Prescribed matching powers}\label{sec:10.3}

Take a critical group and a pure diffuser with an arrow of strength $\kappa$ to
\emph{every} group vertex, no feedback, no other inputs. Let $v_0$ be the
unit-volume profile of that diffuser and $R(t)=(R_0^\gamma+v t)^{1/\gamma}$ its
evolving volume as above. The negative divergence of the incoming velocity at the center is
\[
               b(t)=\kappa (T*v_0)(0)/(R_0^\gamma+vt).
\]
This negative divergence is radially nonincreasing by convolution and has maximum $b(t)$. On
a ball of volume $s\le R(t)$ the cumulative input lies between
$b(t)s[1-C(s/R(t))^{1/d}]$ and $b(t)s$. Indeed $T*v_0$ is Lipschitz on the unit
ball by transferring the derivative to the compact Lipschitz density, also for
the delta kernel. The upper bound holds on any measurable set of volume $s$.

Choose $S_*=\max_i S_i$ and $\ell>0$ sufficiently small so $S_*\ell<R_0$ and
$\eta(t)=C(S_*\ell/R(t))^{1/d}<1$. Start the group at $Q_i(s/\ell)$. Define
\[
 L_-(t)=\ell\exp(-\int_0^t b),\qquad
 L_+(t)=L_-(t)\exp(\int_0^t b\eta).
\]
Both scales are nonincreasing. Equation \eqref{eq:42} gives an upper comparison
with $L_-$ and a radial lower comparison with $L_+$ since $s\le S_*\ell$ on the
latter's active region. Thus
\[
 \frac{q_i(0)}{L_+(t)}\le\|u_i(t)\|_\infty\le\frac{q_i(0)}{L_-(t)} .
\]
The ratio of scales stays bounded by integrability of $b\eta$, and $1/L_-$ grows
as $(1+t)^{\kappa(T*v_0)(0)/v}$. Varying $\kappa$ realizes any positive
exponent. This completes Theorem~\ref{thm:4}.

\Needspace{7\baselineskip}
\section{\texorpdfstring{Further directed dynamics for all $0<a<d$}{Further directed dynamics for all Riesz powers}}\label{sec:11}

Two arguments survive without the order property \eqref{eq:37}. The first allows
an arbitrary directed graph between internally balanced components. The second
gives infinite-time concentration even above Newtonian singularity, with just
one input at one vertex.

\Needspace{18\baselineskip}
\begin{theorem}[Internally balanced components]\label{thm:5}
Suppose each strongly connected component separately admits detailed balance.
There is no restriction on the arrows between components.

\begin{enumerate}
\item If all components are strictly subcritical, every maximal solution is global with
$B(t)\le C t^{-1/\gamma}$. If every component is at most critical and all
critical components are sources, every maximal solution is global with $B(t)\le C B(s)$
for $t\ge s>0$, including $s=0$ for bounded data. A supercritical source forces
finite-time breakdown of every maximal solution.
\item Take two connected, internally balanced critical components, with one positive
arrow from a vertex of the first into any vertex of the second and no other
external arrows. There exist bounded compactly supported radial data for which
the first group is stationary, the whole solution is global and \emph{every
species in the second group converges narrowly to its mass at the origin} as
$t\to\infty$. In particular the height of each such species tends to infinity.
The conclusion holds for every maximal radial solution from these data. One may use two
singletons with critical self-attraction. This example applies also in dimension
two.
\end{enumerate}
\end{theorem}

\Needspace{7\baselineskip}
\subsection{Strictly subcritical receivers}\label{sec:11.1}

Use induction in topological order. For a receiving group write
$E_i=\nabla\sum_{j\ {\mathrm{outside}}}\chi_{ij}K*u_j$, and take $F,g,D$ for its
internal coefficients. The computation of \eqref{eq:14} and \eqref{eq:21} gives
\begin{equation}\label{eq:48}
             F'\le -D/2+C\sum_i\int u_i|E_i|^2
                  \le -c F^{(2a+2)/a}+C\sum_i\int u_i|E_i|^2.
\end{equation}
Use the shape-independent coercivity $F\ge(1-S)U$. In this argument
\eqref{eq:21} applies to an isolated diffuser as well.

On any fixed time interval where the receiver heights are $\le 2$ and \emph{all}
its upstream heights tend uniformly to zero along a sequence, the time integral
of the last term tends to zero. Indeed for the closed upstream subsystem with
bound $\epsilon\downarrow0$, \eqref{eq:6} has a uniform right side with $B=1$.
Split \eqref{eq:5} at a small fixed $l$. The near term costs $O(l^{2\delta})$
after integration and the far fields tend uniformly to zero by splitting again
at large radius and using the vanishing heights on the intermediate annulus.
First pass to the sequence limit and then take $l\downarrow0$.

For the uniform bound, normalize a putative sequence of unbounded ratios in the
receiver by its own running height, starting at bounded traces, as in
\S\ref{sec:3.2}. The upstream heights tend uniformly to zero by induction. At a
detected slice from \eqref{eq:9}, $U$ is bounded below. To apply \eqref{eq:9}
the upstream heights are eventually $\le1$, and the downstream equations can be
discarded. If the lengths to the detected slices are bounded, \eqref{eq:48} and
vanishing initial normalized heights contradict this lower bound. Otherwise
apply \eqref{eq:48} on the last $L$ units before detection, for each fixed $L$.
For $Y'\le-cY^p+G$, $p>1$, $G\ge0$, the final value is at most
$[c(p-1)L]^{-1/(p-1)}+\int G$, by subtracting the accumulated input and
comparing positive parts. Let the sequence tend to infinity and then
$L\to\infty$. Again this contradicts coercivity. Sources use
Theorem~\ref{thm:2}. This proves the uniform bound and globality.

For decay argue by contradiction at a near maximum of
$(s-t/2)^{1/\gamma}B_{\mathrm{rec}}(s)$ on $[t/2,t]$, as in \S\ref{sec:4.2}, where
$B_{\mathrm{rec}}$ denotes the
receiver height. Normalize by $(5/4)B_{\mathrm{rec}}(s)$. If the weighted maxima
diverge, the preceding interval on which the normalized receiver is bounded by
one has length tending to infinity in normalized time. The upstream bounds on
this interval tend uniformly to zero by their inductive decay. Interior
detection within a bounded distance of its right endpoint again contradicts
\eqref{eq:48} on the last $L$ units before detection. This proves the first
claim. The supercritical source claim follows by restricting the trajectory to
that source and applying Theorem~\ref{thm:2}, with \eqref{eq:2} for the full
system.

\Needspace{7\baselineskip}
\subsection{An autonomous attractive input}\label{sec:11.2}

Choose the stationary source of Theorem~\ref{thm:3}. Its trajectory must be
stationary by \eqref{eq:14}, nonnegativity of $F$ and zero initial energy. Work
only in the receiving group with its internal $F$. Write
\[
 \begin{gathered}
 P_i^{\mathrm{ext}}(x)=\sum_{j\ {\mathrm{outside}}}\chi_{ij}
                    ((K*f_j)(0)-(K*f_j)(x)),\\
 X_i=\nabla P_i^{\mathrm{ext}},\qquad \mathcal E=F+\sum_iw_i\int P_i^{\mathrm{ext}} u_i .
 \end{gathered}
\]
Only row $o$ receiving the arrow has nonzero external potential. There it is
bounded, strictly increasing radially, has bounded continuous gradient and is
smooth near zero with $|X_o(x)|\le C|x|$ there, by \S\ref{sec:8}. Define
\[
 \mathcal D=\sum_i w_i^{-1}\int |g_i+w_i\sqrt{u_i}X_i|^2.
\]
The tests of \S\ref{sec:3} with the fixed external potential added yield
$\mathcal E'=-\mathcal D$ (cut off at infinity using bounded potential, gradient
and mass). In particular $\mathcal E\ge0$. Start the receiver at its stationary
\emph{internal} profile concentrated by a common dilation at zero. Its full
energy can be made arbitrarily small since $F=0$.

We record a compactness fact. For fixed connected critical masses, any sequence
with $U=1$, $F\to0$ is tight up to translations along a subsequence, with all
masses retained. Indeed $W\to1$ rules out vanishing in every ball of every fixed
radius. Split the interaction into distances $<l$, between $l$ and $L$, and
$>L$. The first is uniformly small by the Young estimate in \S\ref{sec:4.2} and
the last by mass, while vanishing kills the middle. Translate to keep a positive
mass on a fixed ball and take a weak $L^m$ limit. As in \S\ref{sec:3.2} interior
interaction converges, now by the same small-distance estimate, and the exterior
has nonnegative energy. The cross term costs arbitrarily little at short
distances, $O(R^{-a})$ beyond $R/2$, and at most $C_l$ times the mass on
$[R/2,2R]$ in between. Send the subsequence index, then $R$, then $l^{-1}$ to
infinity. The nonzero limit has zero energy and retains every mass by the
single-addition argument of \eqref{eq:16}, which needs only $L^1\cap L^m$. For
radial sequences translations can be omitted. Otherwise a translated ball
retaining definite mass with center tending to infinity would have arbitrarily
many disjoint rotations of the same mass.

Consequently, among radial profiles $\mathcal E\downarrow0$ forces narrow
convergence of \emph{all} receiver species to the centered atoms. The forced
species does so by its external term, hence $U\to\infty$ by H\"older. Normalize
to $U=1$ by the length $U^{-1/a}$ and apply the compactness fact. Undoing that
scale gives the conclusion. In particular for any prescribed $\epsilon_0>0$ we
can fix the initial dilation so that the initial support is inside $B_{1/4}$ and
\begin{equation}\label{eq:49}
                   \sup_t\int_{|x|>1/2}u_\Sigma(t)\le\epsilon_0
\end{equation}
throughout the radial lifespan.

\Needspace{7\baselineskip}
\subsection{Globality for the radial trajectory}\label{sec:11.3}

A finite maximal time would give diverging running heights. Repeat the
normalization of \S\ref{sec:3.2} by those heights. The fixed source after
normalization tends uniformly to zero, so \eqref{eq:9} applies. Internal $F$
tends to zero uniformly by $0\le F\le\mathcal E(0)$ before scaling. The selected
slices on the normalized scale have a nonzero weak limit without translation by
rotation invariance and \eqref{eq:9}, as just explained. Section~\ref{sec:3.1}
gives full mass and compact limiting support. The same fixed function $\Phi$ as
in \S\ref{sec:3.2} can therefore be used at the origin. For physical length
scale $r$ in that normalization the additional gradient is $r^{a+1}X_i(rx)$. On
the fixed support of $\nabla\Phi$ its size is $\le C r^{a+2}|x|$ for large
indices. Since $|x||\nabla\Phi|\le 2\Phi$ by monotonicity of the cutoff, the new
inequality is
\[
                        J'\ge -C r^{a+2}J
\]
whenever $J$ is below the chosen barrier. More explicitly, choose $J_*$ above
the limiting second-moment sum as before, and a threshold
$J^{**}>2J_*\exp(CT_*)$. In the construction of \eqref{eq:18} require the
derivative inequality for $J\le J^{**}$, and choose the exterior constant large
enough that initially $J>J^{**}$. The constant $C$ here depends only on the
original field near zero. The normalized interval has length at most
$T_*r^{-a-2}$. Integration from the last crossing of $J^{**}$ forbids $J<J_*$ at
detection. This proves globality.

\Needspace{7\baselineskip}
\subsection{Small height in the exterior}\label{sec:11.4}

For any fixed $\varepsilon>0$, \eqref{eq:49} with sufficiently small
$\epsilon_0$ implies
\begin{equation}\label{eq:50}
                         u_i(x,t)\le\varepsilon |x|^{-d}\quad (|x|\ge2)
\end{equation}
almost everywhere, uniformly in time in the sense of essential bounds on every
finite interval. We detail the localization because a global estimate on the
central peak would be circular.

A local version of \eqref{eq:8}--\eqref{eq:9} only needs a fixed bound on the
densities on a larger spatial ball and a fixed preceding time interval, together
with the global mass bounds. The initial positive parts must vanish if the
cylinder hits time zero. Indeed the outer part in \eqref{eq:5} uses the local
bound to a fixed distance and then only mass. To initialize the gradient
iteration without a global bound in its constants, take concentric cylinders
with radii $s<t$ between two fixed positive radii inside the bounded region. In
the cutoff proof of \eqref{eq:8} test on the intermediate cylinder and split
\eqref{eq:5} at $l=c(t-s)$. With the fixed local height bound, $u^{2-2\theta}\le
C$ suffices on these cylinders. The mixed term estimate of \eqref{eq:8} gives
\[
                   G(s)\le C_c(1+(t-s)^{-N})+C c^{2\delta}G(t)
\]
for $t-s\le1$, with some fixed $N$, for example $2a+4$. The cutoff derivatives
cost at most $C(t-s)^{-2}$ in the energy inequality and the far field at most
$C_c(t-s)^{-a-1}$. Choose $c$ small and iterate with geometrically halved gaps
as in \eqref{eq:20}. The last term vanishes by individual finiteness on each
bounded time interval. This starts \eqref{eq:8} on smaller cylinders and then
proves \eqref{eq:9} at any fixed positive height gap under the fixed local
bound. One can either include the stationary source among the bounded densities,
or use its mass alone outside its support. In the application below it is
separated by choosing the spatial unit sufficiently far out, as specified next.

As part of the initial choice of source, fix its dilation with support inside
$B_{1/4}$ before choosing the receiver scale. On any finite time horizon and for
$N_0\ge1$ let
\[
       H=\mathop{\rm ess\,sup}_{i,x,t}\min\{(|x|-1)_+,N_0\}^{d}u_i(x,t)
\]
over the receiver. If $H>\varepsilon/2^d$, take a parabolic Lebesgue point
attaining more than $H/2$. Put $h=\min\{(|x|-1)_+,N_0\}$ at that point and scale
lengths by $\ell=h H^{-1/d}$. On a normalized ball of fixed radius
$c_\varepsilon>0$ such that $c_\varepsilon\ell\le h/4$, the height is bounded by
$(4/3)^d$ by the Lipschitz property of the distance, the center value exceeds
$1/2$, and the initial densities there vanish. The ball is outside $B_1$,
including for the source. Local detection forces a fixed positive mass there at
some time, contradicting \eqref{eq:49} for sufficiently small $\epsilon_0$
independently of $N_0$ and the horizon. Let $N_0\to\infty$ to get \eqref{eq:50}.

\Needspace{7\baselineskip}
\subsection{Keeping the second moment bounded}\label{sec:11.5}

We need an estimate on a \emph{fixed} annulus in which the action enters
linearly.
\begin{equation}\label{eq:51}
                    \int_{3\le|x|\le6}u_\Sigma\le C\mathcal D .
\end{equation}
It holds at each regular slice under \eqref{eq:49} with small enough
$\epsilon_0$. Write $A_j=\{3-2^{-j}\le |x|\le6+2^{-j}\}$,
$\mu_j=\int_{A_j}u_\Sigma$, and $h_j=2^{-j-1}$. Take a smooth radial field $Z$
pointing outward with magnitude in $[0,1]$, one on $A_{j+1}$, supported inside
$A_j$ at distance at least $h_j/3$ from its complement, with Lipschitz constant
$\le C/h_j$. Pair the \emph{total} weighted flux with $Z$ as in \eqref{eq:15},
adding $\sum_i w_i\int Z\cdot X_i u_i\ge0$. The left side is at most
$C\sqrt{\mu_j\mathcal D}$. Interaction with $B_{1/2}$ gives at least $c\int
|Z|u_\Sigma$ because each row has a neighbor with at least half its mass there.
The constants are uniform on the annulus. Pairs inside $A_j$ cost at most $C
h_j^{-1}\int_{A_j}P$ by \eqref{eq:4}, and the diffusion has the same bound.
Other sources outside $B_{1/2}$ and outside $A_j$ cost at most
\[
 C\left(\epsilon_0+\sum_{k=0}^{j-1}2^{(a+1)k}\mu_k\right)\int |Z|u_\Sigma .
\]
Indeed outside $A_0$ a uniform separation holds on the support, also for $j=0$.
On $A_k\setminus A_{k+1}$ the separation is $\ge c\,2^{-k}$, including $k=j-1$.
Tracking the previous annuli here avoids a growing factor on the entire exterior
mass.

For the pressure on the support of $\nabla Z$ and in contributing close pairs
one needs only the slightly enlarged support inside $A_j$ at distance $h_j/6$
from the complement. More precisely split pairs within $A_j$ at separation
$h_j/6$. The closer pairs and the diffusion use this enlarged support, and the
other pairs cost $\le C h_j^{-a-1}\mu_j\int |Z|u_\Sigma$. Cover the enlarged
support by half-balls of radius comparable to $h_j$ whose full balls remain
inside $A_j$, with bounded overlap. Apply \eqref{eq:20} after scaling, using the
bounded external fields in the residual (the proof of \eqref{eq:20} allows a
separate added field for each row). As in \eqref{eq:22} the resulting pressure
cost including the derivative is at most
\[
                   C 2^{(a+1)j}(\mu_j^{1+\zeta}+\mu_j^\eta\mathcal D^\beta).
\]
We spell out the iteration. Choose $K_1>a+1$ with $K_1\zeta>a+1$, and put
$b_j=\epsilon_0 2^{-K_1j}$. While $\mu_k\le b_k$ for $k\le j$, both coefficients
multiplying $\int |Z|u_\Sigma$ above can be absorbed into the core term by
smallness of $\epsilon_0$. If $\mathcal D\le c_* b_j$ with $c_*\le1$, we obtain
\[
 \mu_{j+1}\le C\sqrt{c_*} b_j+C 2^{(a+1)j} b_j^{1+\zeta}\le b_{j+1}
\]
by first making $c_*$ and then $\epsilon_0$ small. Start with \eqref{eq:49}. At
the first failure of $\mathcal D\le c_* b_j$ the desired mass is $\le
b_j<\mathcal D/c_*$. If no failure occurs, it is zero. This proves
\eqref{eq:51}.

Now use $\Phi=(|x|-3)_+^2$ with convex gradient field $Z=\nabla\Phi$ in the
sense that $(Z(x)-Z(y))\cdot(x-y)\ge0$. The external drift gives a nonpositive
contribution to the moment derivative. The same is true of every paired
interaction. For $|x|\ge6$, $|y|\le1/2$, its kernel in \eqref{eq:15} is at least
$c|x|^{-a}$. The diffusion contribution is at most $C\int_{|x|>3}P$. By
\eqref{eq:50} its part beyond six is absorbed into the core interaction upon
choosing $\varepsilon$ small, since $d\theta=a$. On the remaining annulus use
\eqref{eq:50} and \eqref{eq:51}. Thus
\begin{equation}\label{eq:52}
             \frac{d}{dt}\sum_i w_i\int\Phi u_i\le C\mathcal D .
\end{equation}
To justify this unbounded test on a compact lifespan interval, first cut off a
quadratic on expanding balls with uniformly bounded Hessians. Internal
contributions are controlled by \eqref{eq:4} and bounded heights, and
$|x||X_i(x)|$ is bounded by smoothness at zero and decay outside the compact
source. Fatou gives finite moments there from compact initial support. Smooth
the join at radius three and use the same cutoffs for $\Phi$ itself, passing by
dominated convergence in \eqref{eq:15}. This justifies \eqref{eq:52} in
integrated form. Since $\int_0^\infty \mathcal D\le\mathcal E(0)$, \eqref{eq:52}
gives a uniform second-moment bound and hence tightness. Fix the source first.
Choose the small exterior height needed in \eqref{eq:52}, then the small mass in
\eqref{eq:49} required for \eqref{eq:50} and \eqref{eq:51}, and finally the
initial receiver dilation.

\Needspace{7\baselineskip}
\subsection{The only possible late limit}\label{sec:11.6}

On any sequence of regular times tending to infinity with $\mathcal D\to0$, if
$U$ tends to infinity along a subsequence, $F/U\to0$ and the normalization
argument of \S\ref{sec:11.2} gives the common atom at zero. Otherwise pass to a
bounded-$U$ subsequence. Tightness gives full masses, and the $L^m$ bound
precludes atoms. Repeat \S\ref{sec:6} at scale one with the separate fields
$X_i$. The confinement term on each interval is nonnegative by radial direction
and oddness, so \eqref{eq:28} still applies. The radial limits are already
centered by the symmetry of the trajectory. The translation and segment proofs
give decreasing densities satisfying
\[
                    p_i^w(v_i)-V_i^w+w_i P_i^{\mathrm{ext}}=C_i
\]
on their positive interiors. Section~\ref{sec:7.2} applies with this external
potential in place of the quadratic. In row $o$ its strict radial increase makes
the pressure comparison \emph{strict} on every ball of positive radius inside
the support, also with a possible edge jump. Compare with the internal critical
stationary vector of \S\ref{sec:8} of these full masses. Its $\tilde q_o$ is
strictly positive on the open label interval, and \eqref{eq:32} gives finite
energy. We obtain $W(\tilde v)<U(\tilde v)$, contradicting equality for that
vector. Thus the bounded-$U$ alternative cannot occur.

For arbitrary times $t\to\infty$ select regular times in $[t,t+1]$ with action
tending to zero. Against a bounded smooth test with bounded gradient the mass
change costs at most $C\|\nabla\phi\|_\infty(\int_t^{t+1}\mathcal D)^{1/2}$ by
the continuity equations. Tightness and the preceding limit give the claimed
narrow convergence at all times. A bounded-height subsequence cannot converge to
a positive atom. This finishes Theorem~\ref{thm:5}.

\Needspace{7\baselineskip}
\section{What fails above Newtonian singularity}\label{sec:12}

\Needspace{3\baselineskip}
\textbf{A strict reversal.} For $d-2<a<d$ there are smooth compact radial
decreasing densities $f,g$ of the same mass with $\int_{B_r} f\ge\int_{B_r}g$
for every $r$, but
\[
          -\partial_r (K*f)(1)<-\partial_r(K*g)(1).
\]
In fact use any smooth radial nonincreasing probability bump $\beta$ supported
on the unit ball, and compare its dilations of radii $h$ and $2h$ for small
$h>0$. On $3/4<r<5/4$ Taylor expansion in the \emph{source} with one radial
derivative gives
\[
 (K*\beta_h)(r)=r^{-a}+
       \frac{h^2}{2d}\left(\int |x|^2\beta\right) a(a+2-d)r^{-a-2}
             +O_{C^1}(h^4).
\]
Thus doubling the source radius strictly \emph{increases} the inward field at
one. This reverses the order required in \eqref{eq:37} even for decreasing
inputs. In addition a positive source supported away from a test ball gives
$\int_{B_r}(-\Delta K)*f<0$ since $\Delta K=a(a+2-d)|x|^{-a-2}$ off zero. The
argument dropping arbitrary incoming radial fields in \eqref{eq:41} fails as
well. Equivalently $-\Delta K$ acts by a positive multiple of
$(-\Delta)^{(a+2-d)/2}$ on densities, as seen by the Riesz multiplier. Its
negative response inside a ball separated from a positive source is consistent
with the fractional maximum principle.

The reversal also occurs \emph{between actual solutions}, even on a graph with
only one arrow. Take the pure diffuser in the sending row at two different
positive ages of its Barenblatt solution, giving support radii $h$ and $2h$ at
time zero. The Taylor argument only used second and fourth moments, radial
symmetry and support of the bump, so it applies to this pair of profiles,
uniformly for $r$ in a small fixed annulus around one. Give the receiving row no
internal edges and the same smooth radial decreasing compact datum in both
experiments, positive across that annulus. Use radial solutions and a smooth
radial nonincreasing compact test $\phi$ constant near zero, with derivative
supported in the annulus and strictly negative on a subinterval. The time
derivative at zero of the receiving integral against $\phi$ is
\[
 D_i\int (u_i^0)^m\Delta\phi+
            \chi_{ij}\int u_i^0\nabla\phi\cdot\nabla(K*u_j^0).
\]
This follows from the integrated equation, boundedness, $L^1$ continuity and
uniform field convergence on the annulus while the sender stays separated. The
pure sender can be taken explicitly throughout by ordinary porous-medium
uniqueness. The receiving derivative is strictly larger for the more spread-out
sender. Hence at small positive times the initially more concentrated experiment
has strictly \emph{smaller} receiving integral against $\phi$. Since that
integral is a nonnegative mixture of enclosed masses with weight $-\phi'(r)$,
the order of enclosed masses fails for at least one radius. Both experiments
nonetheless obey Theorem~\ref{thm:5}. Failure of this comparison is compatible
with global decay.

\Needspace{3\baselineskip}
\textbf{A directed cycle that can be solved on an invariant family.} For any
$a,d$ and positive numbers $b_i$, take an irreducible array satisfying
\[
          D_i=b_i^{1-m},\qquad \sum_j\chi_{ij}b_j=1 .
\]
Substitute $u_i=b_i v$ with $v$ solving \eqref{eq:1} for a single species with
unit coefficients. Then all three terms acquire factor $b_i$. With three or more
vertices this gives genuinely nonreciprocal cycles, for example
$\chi_{i,i-1}=1/b_{i-1}$ and no other entries. If $M_c$ is the scalar critical
mass, Theorem~\ref{thm:3} gives $\lambda(t b M_c)=t^{\theta-1}$ by the common
stationary vector at $t=1$. Every scalar solution thus supplies a trajectory on
the predicted side of the threshold, including collapse from positive-energy
scalar data. Here $t$ in the mass formula is a mass factor.

The reversal settles the sign of the order lemma. It leaves the possible
dynamical threshold undecided. For $d-2<a<d$ the general dynamical
classification for internally nonreversible components is unresolved by this
argument. For internally balanced components, Theorem~\ref{thm:8} handles forced
supercritical groups in the choice-of-data sense.
Theorems~\ref{thm:9}--\ref{thm:12} and
\ref{thm:14}--\ref{thm:15} give additional results without that order.
General forced critical groups still require another argument. In particular the
example in \S\ref{sec:11} establishes actual infinite-time concentration for
one-way attraction, without establishing the incoming-edge equivalence for
arbitrary graphs in this range.

\Needspace{7\baselineskip}
\section[Exact expanding and collapsing solutions on every directed mass ray]{Exact expanding and collapsing solutions\\ on every directed mass ray}\label{sec:13}

\Needspace{16\baselineskip}
\begin{theorem}[Self-similar solutions on mass rays]\label{thm:6}
Fix any internally interacting strongly connected array and a positive mass
vector $M$, with no external inputs. In the entire range $0<a<d$ put
$\lambda_*=\lambda_C(M)$. Multiply the sensitivities by $\lambda$.

\begin{itemize}
\item Every $0<\lambda<\lambda_*$ admits a compact radial expanding solution with
those masses.
\item At $\lambda=\lambda_*$ there is the stationary family of Theorem~\ref{thm:3}.
\item For some $\Delta>0$, \emph{every} $\lambda_*<\lambda<\lambda_*+\Delta$ admits a
compact radial solution collapsing in finite time, with exact height
proportional to $(T-t)^{-d/(a+2)}$.
\end{itemize}

Equivalently, with coefficients fixed, on every positive mass ray there is
expansion at every strictly subcritical mass factor and finite-time collapse for
an open interval of mass factors immediately above the stationary threshold.
This is an existence statement. It includes irreducible arrays lacking detailed
balance, without a compatibility restriction on the mass ratios.
\end{theorem}

\Needspace{7\baselineskip}
\subsection{A sign test for the trap}\label{sec:13.1}

Use $G_i(r)=V_i(0)-V_i(r)$ and seek bounded radial profiles with peak maximum
one satisfying on each support
\begin{equation}\label{eq:53}
       p_i(f_i(r))=c_i-\lambda G_i(r)-b r^2/2 .
\end{equation}
For the scalar Newtonian equation the expanding solutions are classical, and
Blanchet and Lauren\c{c}ot~\cite[Theorem~1]{BL} give a bounded interval of
masses with radial self-similar collapse. Here a positive $b$ means confinement
in profile coordinates. For $b<0$ this formula is required only up to the first
zero, and the density is then set to zero. We require strictly decreasing
interior pressure and a strictly quadratic central drop, in the sense of the
positive second-order density decrease in \S\ref{sec:8.1}. Under these
assumptions $b>0$ implies $\lambda<\lambda_*$, and $b<0$ implies
$\lambda>\lambda_*$.

Indeed denote by $L_i(t)$ the left side of \eqref{eq:35}, by $R_i(t)$ the right
side with multiplier one, and by $r_i(t)$ the layer radius in that equation. The
pressure-drop integral now gives
\begin{equation}\label{eq:54}
 L_i(t)=\lambda R_i(t)+
     \frac{b}{2} b_i(t)^{1-\theta}\int_{B_{r_i(t)}}(r_i(t)^2-|x|^2)\,dx .
\end{equation}
Here $b_i(t)$ is still reciprocal volume. If $b>0$ and $\lambda\ge\lambda_*$,
use the trapped profile as the first and the stationary one as the second
profile of \S\ref{sec:8.2}. If $b<0$ and $\lambda\le\lambda_*$, take them in
reverse order. The first profile in either comparison has $L_i\ge\lambda_f R_i$
and the second $L_i\le\lambda_g R_i$, with $\lambda_f\ge\lambda_g$ and one
inequality strict. Common dilation of one vector preserves the sign of its trap.
The contact contradiction is exactly the one for \eqref{eq:35}, including
\eqref{eq:36} for a top contact in a differing row. In an identical contacting
row the strict inequality at any interior label already contradicts the ordering
of the right sides. This proves the sign test.

\Needspace{7\baselineskip}
\subsection{Preventing a second positive region in the fixed point construction}\label{sec:13.2}

For a negative trap the unconstrained positive-part formula eventually increases
at infinity. We regularize the \emph{radial pressure drop} before finding the
first zero. For $\tau\ge0$ and an increasing continuous $G$ vanishing at zero
put
\begin{equation}\label{eq:55}
 \mathcal H_{\lambda,\tau}(G)(r)=\frac{\lambda}2 G(r)
          +\max_{0\le s\le r}\left(\frac{\lambda}2G(s)-\frac{\tau}2s^2\right).
\end{equation}
Its increment from $r_1$ to $r_2$ is between $\lambda\Delta G/2$ and
$\lambda\Delta G$. For the upper bound compare a new maximizer with the
preceding value at $r_1$. For the lower use monotonicity of the running maximum.
When $\lambda G(r)/2-\tau r^2/2$ is increasing on the support, \eqref{eq:55}
equals the desired $\lambda G(r)-\tau r^2/2$ there.

For $\eta>0$ small take exactly the input set and mass roots of \S\ref{sec:8.1},
now with
\[
                          H_i(r)=\mathcal H_{\lambda,\tau}(G_i)(r)+\eta r^2/2 .
\]
The output support bound $R_\eta$ still holds. Increasing $\lambda$ strictly
increases the drop at every positive radius by the first summand in
\eqref{eq:55}, and at fixed mass root the mass tends to zero. As before the peak
equation defines a unique $\lambda=\lambda(f,\tau,\eta)$ continuously, since the
running maximum is continuous in the uniform norm on compact intervals. For each
$\tau$ a fixed point exists. All the half-mass bounds and retention in
\S\ref{sec:8.1} hold uniformly along any sequence of such fixed points with
$\eta\to0$ and bounded $\tau$. Indeed lower drops lose at most a factor two,
upper increments still give equicontinuity, and zero limiting multiplier would
still imply constant limits. In particular support radii stay bounded, the
multipliers stay in a compact subinterval of $(0,\infty)$ and the peak-one
limits retain all masses. These conclusions apply also if $\tau$ varies along a
convergent sequence.

We verify that the modification in \eqref{eq:55} is inactive on the positive
supports for all sufficiently small $\tau,\eta$. For fixed points with, say,
$0\le\tau\le1$ and sufficiently small $\eta$, let $R_*$ bound all supports, and
take a positive lower bound on $\lambda$, using the preceding sequential
argument. The mixture representing each input has a fixed positive mass on ball
radii in $[r_*,R_*]$ for some $r_*>0$. Indeed weight on smaller radii is bounded
by the mass inside $r_*$ and hence by $\omega r_*^d$ by the peak bound. For
every such ball of radius $S$ and $0<r\le R_*$, $r\ne S$, its potential has
negative derivative of magnitude at least $c r$ uniformly. To see this use the
boundary expression in \S\ref{sec:7.1} scaled by $S$. For $z\in[1/4,1/2]$ pair
the terms with axial coordinates $\pm z$. The difference
\[
 (1+t^2-2tz)^{-a/2}-(1+t^2+2tz)^{-a/2}
\]
is bounded below by $c t$ on $0<t\le R_*/r_*$ by the mean-value theorem. All
other paired terms are nonnegative. Continuity across $r=S$ gives the
corresponding integrated lower bound. Mixing yields $G_i(r_2)-G_i(r_1)\ge
c'(r_2^2-r_1^2)$ through $R_*$. Choose $\tau_0>0$ small enough, independently of
small $\eta$, that the running maximum is attained at the current radius for
$\tau\le\tau_0$, with a strict quadratic margin. Thus these fixed points satisfy
\eqref{eq:53} with $b=\eta-\tau$. The same holds at all limits as
$\eta\downarrow0$. The regularity proof in \S\ref{sec:8.1} applies locally
through the edge using the positive part of \eqref{eq:53} in a neighborhood of
the first zero. The strict margin persists a little past the edge by the same
ball estimate on a slightly larger interval, decreasing $\tau_0$ if necessary.
In particular there is a strictly quadratic central drop.

\Needspace{7\baselineskip}
\subsection{Hitting each multiplier without assuming a continuous branch}\label{sec:13.3}

At $\tau=0$ every fixed-point multiplier is below $\lambda_*$ by \eqref{eq:54}.
At $\tau=\tau_0$ and sufficiently small $\eta$ every fixed-point multiplier
exceeds $\lambda_*+\Delta$ for some common $\Delta>0$. Otherwise compactness at
$\eta\downarrow0$ produces a profile with $b=-\tau_0$ and multiplier at most
$\lambda_*$, contrary to the sign test. Given a target $\lambda_0$ between
$\lambda_*$ and $\lambda_*+\Delta$, augment the continuous output map by the
scalar update
\[
                  \tau\longmapsto
       \operatorname{proj}_{[0,\tau_0]}(\tau+\lambda_0-\lambda(f,\tau,\eta)).
\]
The product set is convex compact. Schauder gives a joint fixed point, and the
strict endpoint signs force $0<\tau<\tau_0$, hence multiplier $\lambda_0$. The
sign test forces $b<0$, since $b=0$ has the unique stationary multiplier. This
supplies a profile for each requested multiplier.

For $0<\lambda_0<\lambda_*$ use the ordinary positive trap $H_i=\lambda G_i+\eta
r^2/2$. At $\eta=0$ in the compactness limit the multiplier must be $\lambda_*$.
Thus for small positive $\eta_-$ all fixed-point multipliers exceed $\lambda_0$.
Let $\eta_+$ be the first positive confinement for which the largest pure peak
at $\lambda=0$ equals one, which exists by the scaling of the pure mass roots.
At $\eta_+$ the selected multiplier is zero for every input. Work on the common
compact input set of support bound $R_{\eta_-}$ and the interval
$[\eta_-,\eta_+]$. The peak multiplier is continuous also at the upper endpoint
by the strict mass-root dependence. Append the scalar update
$\eta\mapsto\operatorname{proj}_{[\eta_-,\eta_+]}(\eta+\lambda(f,0,\eta)-\lambda_0)$.
A joint fixed point has an interior parameter and multiplier $\lambda_0$. This
proves existence with $b>0$.

Finally put $R(t)=(1+(a+2)bt)^{1/(a+2)}$ and $u_i(x,t)=R(t)^{-d}f_i(x/R(t))$. On
the positive interior \eqref{eq:53} makes the flux in profile variables $-b x
f_i$. The density and flux vanish at the edge, so integration by parts gives
\eqref{eq:1} with coefficients $\lambda\chi$ until the scale reaches zero, or
forever if $b\ge0$. The prescribed height follows from the peak normalization.
To return to fixed coefficients multiply densities by $c$ and evaluate time at
$c^\theta t$ when the original multiplier is $\lambda=c^{1-\theta}$. This
changes masses to $cM$. Thus the mass-factor threshold is
$\lambda_*^{1/(1-\theta)}$.

\Needspace{22\baselineskip}
\section[A compactness criterion for the remaining directed decay problem]{A compactness criterion\\ for the remaining directed decay problem}\label{sec:14}

\Needspace{16\baselineskip}
\begin{theorem}[A criterion using bounded ancient solutions]\label{thm:7}
Fix $d,a,D_i,\chi_{ij}$ and upper masses $M_i$. Species are allowed to have any
constant masses in $[0,M_i]$. The following are equivalent.

\begin{enumerate}
\item All maximal solutions for this box of masses are global and satisfy $B(t)\le C
t^{-1/\gamma}$ with a common constant.
\item Every solution on $(-\infty,0]$ in the bounded-interval class, with the
indicated masses and $\sup_{t\le0} B(t)<\infty$, is zero.
\end{enumerate}

The property is open under small changes of the matrix, diffusivities and upper
mass vector, with one common decay constant on a neighborhood (within the
admissible parameters, fixing $a,d$). In particular it holds on an open
neighborhood of every strictly subcritical internally balanced system of
Theorem~\ref{thm:5}, even if the perturbation closes a directed cycle through
several components. For any fixed directed array it holds for a sufficiently
small multiple of any given positive mass vector.
\end{theorem}

\begin{proof}
The first property applied on every finite interval to an ancient solution
implies the second by sending the starting time to minus infinity. Here one may
extend the restriction maximally, by \S\ref{sec:2}.

Conversely assume a sequence of parameters tending to the specified ones admits
solution intervals and times $t_j$ with $t_j^{1/\gamma}B(t_j)\to\infty$. Finite
maximal times are included by \eqref{eq:2}. On $[t_j/2,t_j]$ choose times $s_j$
of near maximum of $(s-t_j/2)^{1/\gamma}B(s)$ as in \S\ref{sec:4.2}. Normalize
by $(5/4)B(s_j)$, move $s_j$ to zero, and keep the preceding intervals with
normalized bound one and lengths tending to infinity. By \eqref{eq:9} at points
near zero in these coordinates, after spatial translations one species has a
fixed positive space-time mass on $B_1\times[-2,0]$. All constants there are
uniform on compact parameter sets with positive diffusivities and bounded mass
ceilings.

Extract on each fixed time interval with \eqref{eq:5}--\eqref{eq:7} and local
compactness, as in \S\ref{sec:2.3}. No tightness of the \emph{sequence} is
required. Local limits retain at most the mass bounds by exhaustion, the distant
field costs $CM L^{-a-1}$ beyond $L$, and the regularity and flux bounds on the
whole space pass by weak compactness. This gives a nonzero solution on
$(-\infty,0]$. To check the traces, take the $H^{-1}$ representative on each
finite time interval. Nonnegativity, the height and the upper masses pass weakly
by compact tests. The limiting flux has finite space-time $L^1$ on every such
interval by the weighted bounds. Increasing cutoffs with gradient $O(1/R)$
therefore give constant masses at all times. The same exterior tests starting at
any fixed slice give tightness for this single limiting curve, and \eqref{eq:7}
gives strong $L^1$ continuity. Thus the second property precludes the sequence.
This proves both the converse and the common neighborhood assertion.

To apply this at a strictly subcritical internally balanced array, decreasing
the masses preserves strict subcriticality by \eqref{eq:4} and keeps internal
detailed balance after deletion of zero vertices. Theorem~\ref{thm:5} gives
decay at every smaller vector, possibly with constants depending on that vector.
Apply this to the fixed masses of each ancient solution to obtain property 2,
hence the uniform conclusion. The zero array is one such point. For sufficiently
small $c>0$ the matrix $c^{1-\theta}\chi$ is in its neighborhood. The amplitude
and time rescaling at the end of \S\ref{sec:13} now gives the small-mass
assertion for $\chi$.
\end{proof}

In particular a counterexample to decay for strictly subcritical directed arrays
would, after allowing smaller masses, produce a bounded nonzero ancient
trajectory. Theorem~\ref{thm:10} below rules out any stationary profile of the
stated class for an isolated interacting component below its own threshold. It
supplies no reason that a general ancient trajectory has to be stationary. This
is the remaining distinction in applying the criterion.

\Needspace{7\baselineskip}
\subsection{Crossing the Newtonian power without a symmetry assumption}\label{sec:14.1}

\Needspace{9\baselineskip}
\begin{corollary}\label{cor:7.1}
Fix $d\ge3$ and any directed array, diffusivities and upper masses for which
$S_{\mathrm{dir}}<1$ at $a=d-2$ in the normalization \eqref{eq:1}. Then for some
$\epsilon>0$ at \emph{every} $d-2<a<d-2+\epsilon$ all maximal solutions in that mass box
are global and obey $B(t)\le C t^{-d/(a+2)}$ with a common $C$. Small changes in
the coefficients and mass ceilings are also allowed. For $d=2$, any fixed array,
positive diffusivities and finite mass ceilings have this conclusion for all
$0<a<\epsilon$. The last assertion uses $K=|x|^{-a}$ with sensitivities bounded
as $a\downarrow0$.
\end{corollary}

Indeed at the Newtonian point the upper comparisons in \S\ref{sec:9.3} for the
full upper masses work for every smaller vector. Use the original graph with
absent rows set to zero. At height zero the ordering is still valid, a zero row
cannot give positive contact and the input estimates use only upper bounds. This
proves property 2 at the reference array. Now suppose the asserted estimate
fails along $a_n\to a_0=d-2$. Apply the normalization of Theorem~\ref{thm:7}
with each solution's \emph{own} exponent $\gamma_n$. The normalized backward
lengths still tend to infinity since the exponents stay bounded away from zero
and infinity.

To justify the varying powers, in \eqref{eq:5} take any fixed positive lower
bound for $\delta_n$, and in \eqref{eq:8} a fixed $\kappa$ below that bound and
one. On unit-height intervals all the constants in \eqref{eq:6}, \eqref{eq:8}
and \eqref{eq:9} are uniform when $\sup\theta_n<1$. The diffusion is uniformly
elliptic on the positive level bands of the detection test. On compact subsets
$z^{m_n}$ and $z^{\alpha_n}$ converge uniformly on the unit height range to the
corresponding powers at the limit. Local strong convergence of the densities and
weak compactness thus identify the powers and their weak gradients for $a_0>0$.
The pressure test has uniform constants for exponents in compact subintervals of
$(0,d)$. The kernels and their derivatives converge uniformly on every fixed
annulus, and the two ends of the field split are uniformly negligible as in
\S\ref{sec:14}. We obtain a nonzero bounded ancient solution at the reference
point, a contradiction.

For $d=2$ let $a_n\to0$. The same estimates for the unweighted derivative and
detection remain uniform, and the field converges to zero since $\nabla
K_{a_n}\to0$ on annuli and the distant tail is $O(1/R)$. The limit diffusion is
linear. Only local compactness and an upper mass bound are needed here. The
ancient limit in each row solves the heat equation with diffusivity $D_i>0$.
Convolution from any prior time a distance $T$ away bounds its height by $(4\pi
D_i T)^{-d/2}M_i$, by the heat formula for bounded solutions. Sending
$T\to\infty$ contradicts detection. This argument would not give a zero field
under the logarithmic renormalization involving $1/a$.

The assertion gives no common width of the interval as the Newtonian threshold
is approached. In particular its proof does not transfer critical boundedness
through the sign reversal in \S\ref{sec:12}.

\Needspace{7\baselineskip}
\section{A supercritical component with arbitrary incoming arrows}\label{sec:15}

\Needspace{9\baselineskip}
\begin{theorem}[A forced supercritical component]\label{thm:8}
For every $0<a<d$, if even one strongly connected component admits internal
detailed balance and has internal quotient $S>1$, there are bounded compactly
supported data of the prescribed full mass vector for which \emph{every maximal
solution} breaks down in finite time. Other components and all incoming arrows
may be arbitrary. This is a choice-of-data statement for a forced component. For
a supercritical source Theorem~\ref{thm:5} gives the stronger all-data
statement.
\end{theorem}

The difficulty is that for $a\ge d-1$ a height bound on the upstream densities
alone gives no pointwise control of their gradients of potential. We first keep
the upstream group out of the core for a common short time. The next lemma holds
also without balance.

\Needspace{7\baselineskip}
\subsection{Short persistence of a simultaneous vacuum}\label{sec:15.1}

On a closed subsystem of bounded height $\le B$ and bounded masses, suppose all
its densities vanish initially on $B_4$. There exists $t_0>0$ depending only on
these bounds and the coefficients such that they vanish in $B_1$ for $0\le t\le
t_0$ as long as the solution exists there. Translation and a fixed dilation
allow any pair of radii in this ratio.

Write $u_\Sigma$ for the subsystem sum, $R_j(t)=2+2^{-j}-vt$ and $h_j=2^{-j-1}$.
Use $0<T\le\min(1,1/v)$, $v\ge1$, and
\[
 \mu_j=\sup_{0\le t\le T}\int_{B_{R_j(t)}}u_\Sigma,\qquad
 Q(l)=\{(x,t):0<t<T,\ |x|< R_j(t)-l\}.
\]
All bounds apply also on shorter compact subintervals. Below $h=h_j$,
$\mu=\mu_j\le1$, and constants are independent of $j,T,v$. Powers denoted by $N$
may increase finitely many times and depend only on fixed parameters.

First the localized calculation of \eqref{eq:6} gives
\begin{equation}\label{eq:56}
                 \sum_i\iint_{Q(h/8)}|\nabla u_i|^2\le C h^{-N}\mu .
\end{equation}
Let $G(l')=\sum_i\iint_{Q(l')}|\nabla u_i|^2$. For $0\le l_1<l_2\le h/8$ put
$g=l_2-l_1$. Take $\xi^2$ equal to one on $Q(l_2)$, supported inward by at least
$g/3$ from the boundary of $Q(l_1)$, with $|\nabla\xi|\le C/g$. Its transition
follows the shrinking radius. The time derivative is nonpositive and the initial
entropy vanishes.

Use \eqref{eq:6a} with the smooth vector split at $l=cg$, $0<c<1/4$. The two
separated integrals together cost at most
\[
 C_{B,M}\big(l^{-a-2}+g^{-1}l^{-a-1}\big)
       \iint_{Q(l_1)}u_\Sigma\le C_{B,M,c}g^{-a-2}\mu .
\]
The remaining cutoff costs are bounded by $C_B g^{-2}\mu$. The buffered support
and \eqref{eq:5} give a near cost of at most $C_B(cg)^{2\delta}G(l_1)$. As in
\S\ref{sec:2.1} pass $\ell\downarrow0$ before absorbing gradients. With $N=2a+4$
and $g\le1$ we obtain
\[
                  G(l_2)\le C_c g^{-N}\mu+C_B c^{2\delta}G(l_1).
\]
Choose $C_B c^{2\delta}2^N<1$ and iterate with $l_2=(h/8)2^{-k}$, $l_1=l_2/2$,
$k=0,1,\ldots$. The remainder tends to zero by individual finiteness of $G(0)$.
This proves \eqref{eq:56} with no cost proportional to the speed $v$.

For a cutoff supported on $Q(h/8)$ equal to one on $Q(h/4)$, apply to the cutoff
times the density at each time
\[
              \int w^{2+2/d}\le C\left(\int w\right)^{2/d}
                                                  \int|\nabla w|^2 .
\]
For $d>2$ use Sobolev and H\"older, and for $d=2$ apply $W^{1,1}\hookrightarrow
L^2$ to $w^{3/2}$. Integrating and interpolating with the space-time mass
yields, with $\sigma_0=2/(d+2)$,
\begin{equation}\label{eq:57}
 \iint_{Q(h/4)} u_\Sigma^2\le C h^{-N}\mu^{1+\sigma_0},\qquad
 \iint_{Q(h/4)}\sum_i u_i^m\le C h^{-N}\mu^{1+\theta\sigma_0}.
\end{equation}
On $Q(h/2)$ the near field of radius $h/8$ has space-time $L^2$ norm $\le C
h^{-N}\mu^{1/2+\sigma_1}$ for some $\sigma_1>0$. In fact split again at
$l=(h/8)\mu^{\sigma_0/4}$ when $\mu>0$. Inside $l$ use \eqref{eq:5} and
\eqref{eq:56}. On the difference of the two cutoffs, supported between $l/2$ and
$h/8$, the kernel gradient has $L^1$ norm $\le C/l$, so use \eqref{eq:57} on
$Q(h/4)$. This gives $\sigma_1=(\sigma_0/4)\min(1,\delta)$, including the case
of several species. The case $\mu=0$ needs no estimate.

Fix $K_2$ sufficiently large and $b_j=\varepsilon 2^{-K_2 j}$. Assume $\mu_k\le
b_k$ for $k\le j$. On $Q(h/2)$ the far field for the split at $h/8$ (distances
$\ge h/16$) is bounded by
\begin{equation}\label{eq:58}
                C\left(M_\Sigma+\sum_{k=0}^j 2^{(a+1)k}\mu_k\right).
\end{equation}
Indeed at each time the sources outside $B_{R_0(t)}$ are separated by a fixed
distance, those between $R_{k+1}(t)$ and $R_k(t)$ for $k<j$ by $\ge c2^{-k}$,
and the remainder has the same lower separation $h/16$. Choose $K_2>a+1$ and $v$
larger than this uniform bound for $\varepsilon\le1$. Test each continuity
equation by a radially nonincreasing cutoff one inside $B_{R_{j+1}(t)}$,
supported inside $B_{R_j(t)-h/2}$, whose transition translates inward at speed
$v$. There $\phi_t=-v|\nabla\phi|$, so the time term absorbs the entire
separated drift. The diffusion term costs $C h^{-2}$ times the second integral
in \eqref{eq:57}, and the near drift costs $C h^{-1}$ times the product of the
$L^2$ norms of the density and near field. We obtain
\begin{equation}\label{eq:59}
                 \mu_{j+1}\le C h^{-N}\mu_j^{1+\sigma_2},\qquad
           \sigma_2=\min(\theta\sigma_0,\sigma_1+\sigma_0/2)>0 .
\end{equation}
The constants in \eqref{eq:59} are independent of $v$. Take $K_2\sigma_2>N$ as
well, and then $\varepsilon$ so small that \eqref{eq:59} propagates $\mu_j\le
b_j$. To start, use a fixed smooth cutoff one on $B_3$ and supported in $B_4$ in
\eqref{eq:1}. Its initial integral is zero, and \eqref{eq:5}--\eqref{eq:6} and
Cauchy--Schwarz bound the change by $C(T+\sqrt T)$. Choose $T$ sufficiently
small. Since $R_j(t)\ge1$ on that interval, sending $j\to\infty$ proves the
lemma.

\Needspace{7\baselineskip}
\subsection{Fast collapse in the empty region of the upstream system}\label{sec:15.2}

Choose bounded compact initial densities for all strict ancestors of the
selected component supported outside $B_{32}$. They form a closed subsystem.
Estimate \eqref{eq:10} gives a common height bound on a fixed interval
$[0,T_0]$, shortening it as needed, and \S\ref{sec:15.1} after dilation keeps
them outside $B_8$. In particular on $B_4$ their fields $E_i$ entering the
receiver are uniformly bounded. Globally each $E_i$ is a sum of a bounded field
and a field with uniformly bounded space-time $L^2$ integral by
\eqref{eq:5}--\eqref{eq:6}. These constants are independent of the receiver
datum. Statements are restricted throughout to available solution intervals.

Choose a bounded compact internal vector of the prescribed masses with $F<0$ by
\eqref{eq:3}, truncation, mass restoration and \eqref{eq:4}. Concentrate it by
length $r\downarrow0$ at zero. Then $F(0)=-c_0 r^{-a}$, and its weighted second
moment $I(0)=\sum_i w_i\int |x|^2 u_i^0$ is $C_0r^2$. Its support is inside
$B_{1/2}$ for small $r$. Fill other vertices arbitrarily by bounded compact
data.

As long as $I\le I_*$ for sufficiently small fixed $I_*$, the receiver has a
uniform height bound outside $B_2$, independent of $r$. Here is the precise use
of \S\ref{sec:11.4}. Take the maximum over \emph{receiver} rows with weight
$\min((|x|-1)_+,1)^d$ on a compact time interval. If that maximum in the
essential sense exceeds a large constant, normalize at a point exceeding half
the supremum as in \S\ref{sec:11.4}. On a fixed normalized ball the receiver
heights are bounded and the normalized upstream heights are at most one by their
original bound and the small scale. The receiver initial positive parts there
vanish. Thus \eqref{eq:9} in its local form detects a fixed positive
\emph{receiver} mass outside $B_1$, contrary to small $I_*$. This uses only the
receiver and its ancestors. Consequently
\begin{equation}\label{eq:60}
             \int_0^t\sum_i\int u_i|E_i|^2\le C\qquad (t\le T_0)
\end{equation}
by the near-core field bound and the exterior height and field estimates.

The first inequality of \eqref{eq:48} holds at any internal mass, hence
$F(t)\le-c_0 r^{-a}+C$. The weighted second moment is continuous on each bounded
lifespan interval and satisfies
\[
                   I'=2aF+2\sum_i w_i\int x\cdot E_i u_i .
\]
For justification first take smooth capped quadratics increasing to $|x|^2$,
bounded by it, constant outside a ball, with bounded Hessians and squared
gradient bounded by a constant times the test. Equation \eqref{eq:15} controls
the internal part, and Cauchy--Schwarz with the weighted external cost gives
finite second moment uniformly on each compact interval by Gronwall. For this
preliminary bound the solution's own finite height on the interval suffices.
Then remove the cap by dominated convergence on the internal terms and
Cauchy--Schwarz on the external term. The identity gives continuity, including
at the initial time.

While $I\le I_*$ and $t\le T_0$, the identity, \eqref{eq:60} and small $r$ yield
\[
                I(t)\le C_0r^2-a c_0 r^{-a} t+C\sqrt{I_*t}.
\]
The positive correction after maximizing the last two terms is $O(I_* r^a)$,
closing the strict bootstrap on $I$ by continuity. At the fixed time $T_0$ the
displayed bound is negative for sufficiently small $r$. The trajectory cannot
exist globally. Theorem~\ref{thm:1} gives the blow-up conclusion, completing
Theorem~\ref{thm:8}.

\Needspace{7\baselineskip}
\section{Critical bounds near reversible stochastic matrices}\label{sec:16}

In a localized moment identity, stationarity of a probability law on
the species cancels the two terms linear in the deviations from
the mean. The remaining term contains two deviations, one acted on
by $Tf=\nabla K*f$. For $a\le d-1$ a local $L^2$ estimate suffices.
For $a>d-1$ the operator has positive order. In fact
Theorem~\ref{thm:13} gives arbitrarily negative initial derivatives
of a fixed nonconstant radial cap at bounded heights whenever
$w_i\chi_{ij}\ne w_j\chi_{ji}$ for some pair. We subtract a bounded
energy correction from the moment. Its derivative supplies the
missing control on spatial differences.

\Needspace{7\baselineskip}
\subsection{Statement}\label{sec:16.1}

Let $M_c$ be the positive scalar mass for $S=1$ with $D=\chi=1$, which exists by
positivity and homogeneity in \eqref{eq:3}. Fix an irreducible row-stochastic
matrix $P^0$ reversible with respect to a positive probability vector, and fix
$c_i>0$. Use densities $v_i$ satisfying
\begin{equation}\label{eq:61}
 \partial_t v_i=c_i\operatorname{div}
  \left(\nabla v_i^m-v_i\sum_j P_{ij}\nabla K*v_j\right),
 \qquad P\mathbf 1=\mathbf 1,\quad P\ge0.
\end{equation}
Here $P$ denotes the matrix of normalized coefficients. With $u_i=b_i v_i$ for
arbitrary $b_i>0$ this is \eqref{eq:1} with $D_i=c_i b_i^{-\theta}$,
$\chi_{ij}=c_i P_{ij}/b_j$. Write $L_i=\int v_i$ and
$B_v(t)=\max_i\|v_i(t)\|_\infty$.

Every irreducible array with an internal edge admits at least one such row
normalization. On the probability simplex normalize the vector with entries
$T_i(b)=((\chi b)_i/D_i)^{1/\theta}$ by its sum. The denominator never vanishes
since every column sends an arrow. Brouwer gives $T(b)=\lambda b$ with
$\lambda>0$. The support propagates along every arrow, hence $b>0$. By
homogeneity, replacing $b$ by $\lambda^{-\theta/(1-\theta)}b$ gives $T(b)=b$.
Now set $c_i=D_i b_i^\theta$ and $P_{ij}=\chi_{ij}b_j/c_i$. The restrictions in
the next theorem concern this normalized matrix and the mass box. Only existence of
a normalization is needed.

\Needspace{17\baselineskip}
\begin{theorem}[Perturbations of a reversible matrix]\label{thm:9}
Fix $0<a<d$ and the speeds $c_i>0$. There are a relative neighborhood
of $P^0$ among row-stochastic matrices and a constant $C$ with the
following properties for every $P$ in this neighborhood.
\begin{enumerate}
\item For all $0\le L_i\le M_c$, every maximal solution of \eqref{eq:61}
is global, with $B_v(t)\le C B_v(s)$ for $t\ge s>0$, also for $s=0$
at bounded starts.
\item In this box, if $\Delta=\sum_i(M_c-L_i)>0$, then
$B_v(t)\le C(\Delta t)^{-1/\gamma}$ for $t>0$. A deficit in just
one species suffices.
\item On the ray $L_i=r M_c$ in all rows, $\mathcal G$ holds exactly
for $r\le1$. At $r=1$ there are stationary dilations. At each $r>1$
some bounded compact data force every maximal solution to collapse.
The power $\Delta^{-1/\gamma}$ in part 2 is optimal already for
common speeds, and also at fixed unequal speeds if $a>d-2$.
\item On the closed box add $-\operatorname{div}(v_i E_i)$ to the
right of \eqref{eq:61}. Let $T_*$ be a finite endpoint. On some left
neighborhood of $T_*$ assume the velocities are continuous in space,
measurable in time and satisfy, uniformly for some $G,L\ge0$,
\begin{equation}\label{eq:incoming}
 |E_i(x,t)|\le G,\qquad
 (E_i(x,t)-E_i(y,t))\cdot(x-y)\ge-L|x-y|^2 .
\end{equation}
No solution in the local class of \S\ref{sec:1} has unbounded peaks
as $t\uparrow T_*$. The matrix neighborhood is independent of $G,L$.
\end{enumerate}

\end{theorem}

The last assertion is an a priori estimate for prescribed fields.
It makes no claim of existence for arbitrary $E_i$ or of boundedness
as $t\to\infty$. In this convention $E_i$ includes any speed factor.
The bounds apply to arbitrary shapes, without any common center or relation
between the initial densities. For one or two species every irreducible
stochastic matrix is reversible. In the two-row case, if $P_{12}=p$ and
$P_{21}=q$, the invariant law $(q,p)/(p+q)$ balances that pair. With at least
three species these neighborhoods contain genuinely nonreversible matrices. For
example, add to the matrix with all entries $1/3$ a small positive multiple of
\[
 \begin{pmatrix}0&1&-1\\-1&0&1\\1&-1&0\end{pmatrix}.
\]
The invariant probability is uniform, and the opposite transition probabilities
differ. One can also start at a reversible connected graph missing an undirected
edge and add just one direction there, reducing another positive entry of the
receiving row. No pairwise balance then exists. With at least three species and
all off-diagonal entries positive, add a small antisymmetric circulation on
three vertices to $\operatorname{diag}(\pi^0)P^0$, where $\pi^0$ is the
invariant probability. Both marginals stay fixed. Dividing row $i$ by $\pi_i^0$
gives a nonreversible stochastic matrix. The neighborhood in the theorem is
independent of the mass deficit. The openness statement in \S\ref{sec:14} by
itself loses this uniformity at equality.

\Needspace{7\baselineskip}
\subsection{An ancient solution at the reversible limit}\label{sec:16.2}

We first establish a fact valid for \emph{every} $0<a<d$. At $P=P^0$, every
nonzero uniformly bounded ancient solution on the closed mass box has all its
masses $M_c$, is stationary, and has compact support. Indeed for invariant
probability $\pi^0$ the weights in \eqref{eq:3} are $\pi_i^0/c_i$. The quotient
at the top corner is one by the common scalar stationary profile and
Theorem~\ref{thm:3}. On the entire box the energy is nonnegative. It is bounded
on a bounded ancient orbit, hence has a finite past limit, and \eqref{eq:14}
gives finite total action in the past.

Choose regular slices going to minus infinity with action tending to zero and
$\sum_i\|\nabla v_i\|_2^2$ bounded. Such a choice follows by applying
\eqref{eq:6} on disjoint unit intervals and using Markov's inequality for the
gradients on half of each interval. If the past energy limit is positive, $U$ is
bounded below along these slices. Vanishing of all ball masses at a fixed
sufficiently small radius is impossible by the covering argument of
\S\ref{sec:4.2}. Translate to retain mass and use local $H^1$ compactness. The
local limit $f$ has strong local $L^m$ convergence, and bounded height. Pass to
\eqref{eq:15} and then to the dilation test exactly as in \S\ref{sec:4.2} to get
$U(f)=W(f)$. Alternatively the possible pressure defect there would already give
$U(f)\le W(f)$. The single-neighbor argument in \S\ref{sec:3.1}, with the
\emph{top corner} as prescribed masses, forces full mass in every row. Thus the
slices are tight up to these translations. Their energies tend to zero by strong
$L^1$ convergence and bounded heights, using \eqref{eq:17}. This contradicts the
positive past limit.

It follows that $F=0$ on the whole ancient solution. Equation \eqref{eq:14}
forces zero flux and stationarity, and \S\ref{sec:3.1} gives the mass and
support assertion. Zero rows can be kept throughout with zero flux. In
particular an ancient limit cannot lose even one species and remain nonzero.

\Needspace{7\baselineskip}
\subsection{A capped moment and the remaining error}\label{sec:16.3}

Work in a neighborhood where $P$ stays irreducible. Its invariant
probability $\pi$ converges to $\pi^0$ by uniqueness at the limit.
Put
\[
 P^*_{ij}=\pi_jP_{ji}/\pi_i,\quad H=(P+P^*)/2,\quad
 A=(P-P^*)/2,\quad w_i=\pi_i/c_i .
\]
Thus $A\mathbf 1=0$, $\pi^t A=0$ and $\|A\|\to0$ as $P\to P^0$.
The $\pi_i$ stay bounded below. For $n>1$, $H$ has a uniform
spectral gap at the top eigenvalue, since it is reversible and
irreducible. Use the symmetric energy of $H$ even though the
equation contains $P$. Define
\[
 \begin{gathered}
 \rho=\sum_i\pi_i v_i,\qquad z_i=v_i-\rho,\\
 F=F(v)=\sum_i\frac{\pi_i}{\theta}\int v_i^m
       -\frac12\sum_{ij}\pi_i H_{ij}\int v_i(K*v_j).
 \end{gathered}
\]
All estimates through \S\ref{sec:16.7} concern $0\le v_i\le1$. Put
$F_s(f)=\theta^{-1}\int f^m-\frac12\int f(K*f)$. On the mass box, for some
$0<\sigma\le1$,
\begin{equation}\label{eq:gap}
 F\ \ge\ (1-\sigma)\sum_i\pi_i F_s(v_i)+\sigma F_s(\rho)
     +\frac{\sigma}{\theta}\int\Big(\sum_i\pi_i v_i^m-\rho^m\Big)
 \ \ge\ 0 .
\end{equation}
Indeed $\mathcal K(f,g)=\int f(K*g)$ is positive semidefinite by
the Fourier representation of the Riesz potential, with absolute
integrability by \eqref{eq:4}. Choose $\sigma$ so that the eigenvalues
of $H$ on the mean-zero subspace of $\ell^2(\pi)$ are at most
$1-\sigma$. Diagonalizing there bounds the interaction by
\[
  (1-\sigma)\sum_i\pi_i\mathcal K(v_i,v_i)/2+
                        \sigma\mathcal K(\rho,\rho)/2 .
\]
Now use the scalar sharp inequality. The tangent inequality for $t^m$
bounds the Jensen difference in \eqref{eq:gap} below by
$c\sum_i\pi_i|v_i^{m/2}-\rho^{m/2}|^2$. At unit heights it also
controls $\sum_i|z_i|^2$ up to a constant.
For a single row take $P=H=(1)$, $\pi_1=1$, $A=0$ and $\sigma=1$.
The deviation space is zero and \eqref{eq:gap} is the scalar
inequality itself.

With a fixed finite $J_0>0$, use a radial cap $\Phi$ centered for the moment at
zero, $X=\nabla\Phi=x\psi(|x|)$, $\Phi(0)=0$. Take $\psi$ nonincreasing from one on
$[0,R]$ to zero beyond a finite radius, with $0\le\psi\le1$ and $r\psi'\ge-\eta$. A
cutoff in $\log(r/R)$ suffices. In particular $\nabla X\le I$,
$\operatorname{div}X\ge-\eta$. Put
\[
 J=\sum_i w_i\int\Phi v_i,\qquad \mu=\sum_i\int_{|x|>R}v_i,\qquad
 \mathcal E=F+\mu+\Delta .
\]
On the part of the trajectory where $J\le J_0$, assume $M_c/2\le L_i\le M_c$.
Choose $R$ large and then $\eta$ small. For the internal contribution to $J'$ one
has
\begin{equation}\label{eq:shell}
 J'_{\mathrm{int}}\ge c(F+\mu+\Delta)+\mathcal R,\qquad
 \mathcal R=\sum_{ij}\pi_i A_{ij}\int z_i X\cdot T z_j .
\end{equation}
To retain the full energy, first restrict the densities to the ball. At least
$M_c/4$ in each row lies in a fixed inner ball by the cap bound. A larger fixed
dyadic shell has small total mass by the same bound. For $f_i=v_i\mathbf 1_{B_R}$,
adding a small fixed fraction of each missing mass uniformly on that shell gives
$F(f)\ge c_*(\Delta+\mu)$ by \eqref{eq:16}. For a shell of inner radius $D$, the interaction gain per unit
added mass is at least $c D^{-a}$. For row $i$, Jensen's inequality
bounds the cost per unit by
$C D^{-a}[(\int_{\mathrm{shell}} f_i)^\theta+\beta_i^\theta]$
if the addition is $\beta_i$. The constants are uniform by stochasticity and the
lower bounds on $\pi_i$. Pairing for $H$ gives the lower bound
$aF(f)-C[\eta+R^{-a}+(J_0/R^2)^{1-\theta}]\mu$, by \eqref{eq:15} and \eqref{eq:17}.
Choose the errors less than $a c_*/2$. Since $F\le F(f)+C\mu$, this gives
\eqref{eq:shell}. The two linear terms in the skew contribution cancel by the two
zero sums of $A$. The estimates hold at any translated center.

\Needspace{4\baselineskip}
\textbf{One row.} Here $\mu=\int_{B_R^c}v_1$ and
$\Delta=M_c-L_1$. Shell addition in \eqref{eq:shell}
gives $J'_{\mathrm{int}}\ge c(F+\mu+\Delta)$ for every $0<a<d$.
Take $J_c=J$ throughout. The coefficient $c$ is uniform for
$M_c/2\le L_1\le M_c$. We use the ancient solution of
\S\ref{sec:16.2} and both crossings in \S\ref{sec:16.8} also in
this case. In the moving frame of \S\ref{sec:16.9} the residual
constant velocity vanishes. The fixed-mass decay estimate in
Theorem~\ref{thm:2} alone would give no uniform dependence on
$\Delta$.

\Needspace{4\baselineskip}
\textbf{Fields of nonpositive order.} For $a\le d-1$ and any fixed
ball $B_D$ containing the support of $X$,
\begin{equation}\label{eq:65}
             \|Tz\|_{L^2(B_D)}\le C_D(\|z\|_2+\|z\|_1).
\end{equation}
For $a<d-1$ split the gradient into a locally integrable kernel
truncated to the unit ball and a bounded far kernel. At $a=d-1$
the Fourier multiplier is a constant times $i\xi/|\xi|$, so
Plancherel applies. This definition agrees with \eqref{eq:5}.
Since $\|z_i\|_1^2\le C_R\|z_i\|_2^2+C\mu$ by bounded mass,
$|\mathcal R|\le C_X\|A\|(F+\mu)$. This suffices even when
the far gradient fails to be square integrable on the whole space.

For the next estimates, through \S\ref{sec:16.7}, assume
\begin{equation}\label{eq:singular}
 d-1<a<d,\qquad p=\theta-\tfrac12\in(0,\tfrac12),
             \qquad \alpha=1+p,\qquad b=1/\theta>1.
\end{equation}
The multiplier of $T$ now grows at high frequencies. We first
estimate the work of this field by a dissipation, then recover
that dissipation by differentiating a bounded correction.

\Needspace{7\baselineskip}
\subsection{Comparison up to the free boundary}\label{sec:16.4}

The next estimates are spatial and are used at almost every regular time in
\eqref{eq:shell}. Constants may depend on the fixed cap. Put
\[
 \mathcal P(t)=m t^\theta/\theta \qquad(t\ge0).
\]
There is a scalar optimizer $Q$ of mass $M_c$, with center in a fixed bounded set
and scale in a fixed compact subinterval of $(0,\infty)$, such that
\begin{equation}\label{eq:optimum}
 \sum_i \|v_i^{m/2}-Q^{m/2}\|_2^2\le C\mathcal E.
\end{equation}
Indeed $\rho$ retains fixed positive mass in a fixed ball. Normalize it to $M_c$ by
multiplying by $\lambda\in[1,2]$. Then $F_s(\lambda\rho)\le\lambda^m F_s(\rho)$ and
$|\lambda-1|\le C\Delta$. The stability estimate of Carlen, Lewin, Lieb and
Seiringer~\cite[Theorem~1]{CLLS} applies to the probability density
$\lambda\rho/M_c$ with power $m$ since $2/(2-\theta)<1+\theta<2$ and $d-2<a<d$. The
exponent of the $m$-power integral in that inequality is one.
If $A_{\mathrm{LE}}$ is its sharp constant on probability densities,
$A_{\mathrm{LE}}M_c^{2-m}=2/\theta$. Multiplying the deficit
$A_{\mathrm{LE}}\int f^m-\int f(K*f)$ at $f=\lambda\rho/M_c$ by
$M_c^2/2$ therefore gives $F_s(\lambda\rho)$. By \eqref{eq:gap} choose an optimizer
at squared power distance at most a constant times the scalar energy when that
energy is positive. At zero energy the normalized density itself is optimal.
Removing the normalization costs at most $C\Delta^2$ in squared distance. This
proves \eqref{eq:optimum}. For small $\mathcal E$, the bounds above and below on
$\int\rho^m$ confine the scale by \eqref{eq:optimum}. The fixed inner mass confines
the center by H\"older there and compact support. If $\mathcal E$ is bounded below
use any one fixed optimizer. Throughout we only use the comparison on individual
slices.

The optimizers are translates and dilates of the scalar radial critical profile.
This follows from the optimizer classification in~\cite{CLLS} and the scalar Euler
equation, equivalently \S\ref{sec:3} and \S\ref{sec:8}. Write $V=K*Q$, $B_Q=\nabla
V$, $t=V-\Lambda$, with $\Lambda$ the boundary potential, so $\mathcal P(Q)=t_+$.
Uniformly for these translates and scales,
\begin{equation}\label{eq:fieldQ}
 \|B_Q\|_\infty\le C,\qquad \operatorname{div}B_Q\ge-C
 \quad\text{in distributions}.
\end{equation}
See the independent field estimate \eqref{eq:70} in \S\ref{sec:18.1}, applied to
the scalar source. The divergence bound follows by splitting $K$ at a small radius
and using convexity of the positive-part power in $Q=(\theta/m)^b t_+^b$ to absorb
the negative second differences. Also $B_Q$ is continuous and strictly inward away
from the center. For strictness one may integrate the paired hemispheres formula
for the potential of a uniform ball over the decreasing layers of $Q$. On any
annulus take a positive set of layers with smaller radii to give strict negativity
of the radial derivative. The remaining layers give a nonincreasing potential. In
particular on $B_R$, either $Q\ge c$ or $|B_Q|\ge c$, uniformly by compactness of
the parameters.

Put
\[
 D_0=\sum_i\int |g_i|^2,\qquad
 g_i=\frac m\alpha \nabla v_i^\alpha-\sqrt{v_i}\,B_Q,\qquad
 h(x)=\sum_i|\sqrt{v_i(x)}-\sqrt{Q(x)}| .
\]
We claim
\begin{equation}\label{eq:roots}
 \|h\|_2^2+\sum_i\|\nabla(v_i^\alpha-Q^\alpha)\|_2^2
                      \le C(D_0+\mathcal E).
\end{equation}
Near vacuum the power distance in \eqref{eq:optimum} loses a
factor of order $v_i^{\theta/2}$ relative to the square-root
distance when $Q=0$. The pressure equation of $Q$ supplies a
different estimate there.

\Needspace{4\baselineskip}
\textbf{A primitive in two pressures.} For $s\ge0$ and signed $t$, set
\[
 l(s,t)=
 \begin{cases}
 s^b,&t\le0,\\
 s^{b-1}(s-t),&0<t\le s,\\
 s^b(s/t-1),&t>s ,
 \end{cases}
 \qquad \mathcal H(s,t)=\int_{t_+}^{s} l(r,t)\,dr .
\]
Use zero values at $s=0$ for $l$. With $D_b=|s^{b/2}-t_+^{b/2}|$ we have, almost everywhere,
\begin{equation}\label{eq:primitive}
 0\le\mathcal H\le C|s^{(b+1)/2}-t_+^{(b+1)/2}|^2,\quad
 |l|\le C s^{b/2}D_b,\quad
 (\partial_s+\partial_t)\mathcal H\ge c D_b^2 .
\end{equation}
For $t<0$ these follow immediately. For $t>0$ the derivative in the last bound
equals the integral from $t$ to $s$ of
\[
 (\partial_r+\partial_t)l(r,t)=
 \begin{cases}
 (b-1)r^{b-2}(r-t),&r\ge t,\\
 r^{b-1}(r/t-1)(b-r/t),&r<t .
 \end{cases}
\]
This uses $l(t,t)=0$. The integral is strictly positive off the diagonal since
$b>1$. At the diagonal it is asymptotic to $(b-1)t^{b-2}(s-t)^2/2$. After
normalizing $s+t=1$ its limits at both ends are positive. In particular as
$t\downarrow0$ the limit at $s=1$ is $(b-1)/b$. This proves the lower bound. The
two upper bounds follow by the same homogeneity and the linear zero of $l$ at the
diagonal, with $|l|\le s^b$ near $s=0$. The ratio of the directional derivative to
$D_b^2$ has limits
$1/(b+2)$ at $s=0$ with $t>0$, $(b-1)/b$ at $t=0^+$ with $s>0$,
and $2(b-1)/b^2$ on the positive diagonal. The primitive is
locally Lipschitz across $t=0$, although the one-sided derivatives
there differ.

Substitute $s=\mathcal P(v_i)$ and $t=V-\Lambda$. The composition is in $H^1\cap
L^1$ and may be tested by truncation at infinity. In fact $t<0$ sufficiently far
away, where the value is $s^{b+1}/(b+1)$. Indeed $l\,\mathcal P'(v_i)$ is bounded
on bounded ranges, the $t$ derivative is bounded and vanishes for $t<0$, and
\eqref{eq:primitive} gives integrability. The zero level of $t$ is a sphere. At
$v_i=0$ use the zero gradient of the density there. Thus the chain rule, in the
form
\[
 \nabla\mathcal H=l(\nabla s-B_Q)+(\mathcal H_s+\mathcal H_t)B_Q ,
\]
is legitimate with the first product interpreted by $l\,\mathcal P'(v_i)\nabla
v_i-l B_Q$. Pair with $B_Q$, integrate and use \eqref{eq:fieldQ}. Testing the
distributional lower bound by a nonnegative Sobolev function follows by positive
mollification after a cutoff. The error from the cutoff vanishes by $\mathcal H\in
L^1$. We obtain
\[
 c\int D_b^2 |B_Q|^2
 \le C\int \mathcal H+C\int D_b |g_i|\,|B_Q| .
\]
Here $s^{b/2}$ is a constant times $\sqrt{v_i}$ and $s^{(b+1)/2}$ a constant times
$v_i^{m/2}$. Absorb by Young's inequality and apply \eqref{eq:optimum}. This proves
the first bound in \eqref{eq:roots} where $|B_Q|\ge c$ and on the remaining part of
$B_R$ use $Q\ge c$ and \eqref{eq:optimum}. Outside $B_R$, if $Q$ has support there,
apply the same argument on a fixed larger ball covering all its possible supports,
then use $\mu$ beyond that ball. Finally $(m/\alpha)\nabla Q^\alpha=\sqrt Q B_Q$
gives the gradient bound. This proves \eqref{eq:roots}.

\Needspace{7\baselineskip}
\subsection{A correction for rows of very different heights}\label{sec:16.5}

The gradient of $v_i^\alpha$ carries the factor $v_i^p$.
Where a sending row is nearly empty and its receiver is large,
this factor gives too little control on the gradient of the source. The following
correction addresses that issue. Put $U=\max_i v_i$ pointwise, fix
$0<\kappa_0<1/4$, and let
\[
 \mathcal D_{\mathrm{low}}=\sum_{i\ne j}\int_{\{v_i\le\kappa_0 v_j\}}
                          v_j^{2p}|\nabla v_i|^2 .
\]
Take a smooth cutoff $\xi$ equal to one on $[0,\kappa_0]$ and zero on
$[2\kappa_0,\infty)$, with $0\le\xi\le1$. Define
\begin{equation}\label{eq:low}
 C_*(v)=\sum_{i\ne j}\int H_*(v_i,v_j),\qquad
 H_*(r,s)=s^{2p}r^{2-\theta}\xi(r/s),\qquad H_*(r,0)=0.
\end{equation}
The degree is $m$. On its support $\sqrt s\le C h$ because $r\le 2\kappa_0s$. In
particular $0\le C_*\le C$ at unit heights. Use
\[
 \mathcal W=\sum_i\int U |T(v_i-Q)|^2 .
\]
For given velocities $E_i$ write $g=\max_i\|E_i\|_\infty$, zero in the unforced
equation. On intervals with the cap and mass assumptions the chain rule gives
\begin{equation}\label{eq:lowd}
 C_*'\le -c\mathcal D_{\mathrm{low}}+C(D_0+\mathcal E+\mathcal W+g^2).
\end{equation}
Here and below estimates involving a slice-dependent $Q$ are valid for each choice
satisfying \eqref{eq:optimum} with the fixed constants. We give details, including
the chain rule at zero.

For a pair $r=v_i$, $s=v_j$ on $0<r\le\kappa_0s$, the $rr$ derivative times
$r^\theta$ is $(2-\theta)(1-\theta)s^{2p}$. In the diffusion term it carries the
negative factor $-c_i m$. The mixed and $ss$ derivatives satisfy
\[
 |H_{*rs}|\le C s^{2p-1}r^{1-\theta},\qquad
 |H_{*ss}|\le C s^{2p-2} r^{2-\theta}.
\]
After multiplication by either diffusivity the mixed coefficient is at most $C
s^{2p}$. Spend a fraction of the negative $r$ gradient square. The remaining cost
is $C s^{2p}|\nabla s|^2$. On the transition region $r\asymp s$ both gradients with
weight $s^{2p}$ are allowed as costs. In all these costs $t^{2p}|\nabla t|^2$ for
$t=r$ or $s$ is bounded by $C(|g_k|^2+t |B_Q|^2)$ for the corresponding row $k$.
The last term on this region is bounded by $C h^2$ by disparity. For transport,
each Hessian entry multiplied by its corresponding mobility $r$ or $s$ is at most
$C s^\theta$, including $r H_{*rr}$ on the small side. Young's inequality costs
fractions of $s^{2p}$ times the gradient squares plus $C s$ times the squared
velocities, since $2\theta-2p=1$. The common part $B_Q$ costs $C h^2$, the rest
$C\mathcal W+C g^2\int U$ after integration. The small-gradient costs with
$r\le\kappa_0 s$ can be absorbed by the $rr$ term, and \eqref{eq:roots} bounds the
remaining ones. This yields \eqref{eq:lowd}.

For a rigorous limiting test, write $H_*=s^m \varphi(r/s)$,
$\varphi(y)=y^{2-\theta}\xi(y)$. Replace $y^{2-\theta}$ by
$(y+\varepsilon)^{2-\theta}-\varepsilon^{2-\theta}-(2-\theta)\varepsilon^{1-\theta}y$,
and multiply by a smooth cutoff zero for $s\le\varepsilon$ and one for
$s\ge2\varepsilon$. On its support the cutoff derivatives are bounded by
$C/s,C/s^2$. The resulting first derivatives are Lipschitz on bounded quadrants and
vanish at the origin. The second derivative in $y$ before the ratio cutoff is
bounded by $C y^{-\theta}$, and the function and first derivative are bounded by $C
y^{2-\theta}, C y^{1-\theta}$. Thus the above absolute bounds on diffusion and
mobility times Hessians are uniform, including the transition of the $s$ cutoff.
The time formula follows by smoothing in time in the $H^1,H^{-1}$ pairing, or by
adding and subtracting a sufficiently large quadratic in both variables and using
the convex chain rule. A Lipschitz gradient on the quadrant suffices for the latter
by the tangent inequalities on nonnegative vectors. Dominated convergence uses the
given $L^2$ gradients and weighted field bounds on compact bounded intervals, with
zero density gradients on the zero sets. For instance all transport products are
bounded by $C(|\nabla r|^2+|\nabla s|^2+s\sum_k|P_{k\cdot}Tv|^2+s g^2)$ on this
region. The factor $s$ times each squared field is locally integrable in time over
all space by the near/far split and bounded heights. Endpoint convergence follows
by the mass bound. This proves absolute continuity and \eqref{eq:lowd} for the
unregularized correction.

\Needspace{7\baselineskip}
\subsection{A weighted estimate for the singular field}\label{sec:16.6}

For each $\varepsilon>0$ we assert
\begin{equation}\label{eq:absorb}
 \mathcal W\le\varepsilon(D_0+\mathcal D_{\mathrm{low}})+C_\varepsilon\mathcal E.
\end{equation}
The fact that the target weight is the largest \emph{of all rows} is important. Set
$w=n^{-1}\sum_i v_i$ (unweighted average, distinct from the constants $w_i$),
$Z_i=w^p(v_i-w)$ and $Y=w^\alpha-Q^\alpha$. First,
\begin{equation}\label{eq:fluct}
 \|\nabla Y\|_2^2+\sum_i\|\nabla Z_i\|_2^2
             \le C(D_0+\mathcal D_{\mathrm{low}}+\mathcal E).
\end{equation}
On $\min_i v_i\le\kappa_0 U$, $\sqrt U+\sqrt Q\le C h$. The gradients of $w^\alpha$
and $Z_i$ are bounded by $C U^p\sum_j|\nabla v_j|$. For $v_j\le\kappa_0 U$ use
$\mathcal D_{\mathrm{low}}$ by choosing a maximizing other index when $U>0$. The
other rows use $v_j^p|\nabla v_j|\le C(|g_j|+\sqrt{v_j}|B_Q|)$. The gradient of
$Q^\alpha$ costs $C\sqrt Q$. Apply \eqref{eq:roots}.

On the complementary region use coordinates $y_j=v_j^\alpha$. As functions of $y$,
$w^\alpha$ and $Z_i$ are smooth homogeneous functions of degree one on this cone
away from zero. Their first derivatives are bounded. The sums of the coordinate
derivatives on the diagonal are respectively 1 and 0. Off the diagonal these sums
differ from those values by at most $C\sum_j|\sqrt{v_j}-\sqrt w|/\sqrt w$ by
smoothness on the normalized compact cone. Insert $\nabla
y_j=\nabla(y_j-Q^\alpha)+\nabla Q^\alpha$. If $Q\le 4w$ the error on the common
gradient is at most $C h$, since $\sqrt w$ lies between the extreme square roots.
If $Q>4w$ use bounded derivatives and $\sqrt Q\le C h$ by the smallest row. This
proves \eqref{eq:fluct}. The compositions in the original density coordinates are
Lipschitz on bounded sets, with derivative zero at the all-zero point.

Let $\mathcal M$ be the Hardy--Littlewood maximal operator and set
\[
 A_0(x)=h(x)+\mathcal M|\nabla Y|(x)+\sum_i\mathcal M|\nabla Z_i|(x).
\]
Then $\|A_0\|_2^2\le C(D_0+\mathcal D_{\mathrm{low}}+\mathcal E)$ by
\eqref{eq:roots}, \eqref{eq:fluct}. For almost all $x,y$, put
$\delta_{xy}f=f(x)-f(y)$ (a difference only), $l=|x-y|$, $L_0=\max(w(x),w(y))$,
$Q_0=\max(Q(x),Q(y))$. We prove
\begin{equation}\label{eq:pairdiff}
 L_0^p|\delta_{xy}(v_i-Q)|\le C l(A_0(x)+A_0(y)).
\end{equation}
For $Y,Z_i$ the ordinary difference estimate with $l$ times the sum of maximal
gradients follows by telescoping averages over dyadic balls about the two points
and applying Poincar\'e. Since $\mathcal P(Q)=t_+$ is Lipschitz, we also have
\[
 |\delta_{xy} Q|\le C l Q_0^{1-\theta},\qquad
 |\delta_{xy} Q^\alpha|\le C l \sqrt{Q_0}.
\]

For the mean define $D(r,s)=(r^\alpha-s^\alpha)/(r-s)$ by continuity. It is
comparable to $\max(r,s)^p$ and has bounded derivatives on nonnegative pairs
normalized by $\max(r,s)=1$, including the axes. Hence the difference between its
values on the $w$ and $Q$ pairs is at most
\[
 C(L_0+Q_0)^{p-1}\big(|w(x)-Q(x)|+|w(y)-Q(y)|\big).
\]
For pairs close compared with $L_0+Q_0$ integrate the derivative, and for separated
pairs use the size bound. Multiplying by $|\delta_{xy}Q|$ costs at most
$Cl(h(x)+h(y))$ since $p-1+1/2+1-\theta=0$. Subtract the two secant identities for
the powers. This yields \eqref{eq:pairdiff} for $w-Q$.

For $d_i=v_i-w$ take $w(x)=L_0\ge w(y)$, with $L_0>0$. Then
\[
 L_0^p|\delta_{xy}d_i|
 \le |\delta_{xy} Z_i|+
    C\frac{|d_i(y)|}{L_0}|\delta_{xy}w^\alpha|.
\]
This uses $1-r^p\le1-r^\alpha$ for $0\le r\le1$. The fraction is bounded. Write
$w^\alpha=Y+Q^\alpha$. If $Q_0\le 4L_0$ the last $Q^\alpha$ term costs $Cl h(y)$
since $|d_i(y)|\le C\sqrt{w(y)}h(y)$. Otherwise the larger $Q$ endpoint has $h\ge
c\sqrt{Q_0}$. This proves \eqref{eq:pairdiff}, with the $L_0=0$ case automatic.

Now $\sqrt{U(x)}\le C L_0^p$ since $p<1/2$ and heights are at most one. In the near
kernel of $T$ subtract the value at $x$, apply \eqref{eq:pairdiff}, then Young's
convolution inequality with $|x|^{-a}\mathbf 1_{|x|\le\ell}$. In the far kernel use
the $L^1$ norm of the cut gradient, finite because $a>d-1$, and $\|v_i-Q\|_2^2\le
C\mathcal E$ from \eqref{eq:optimum} and bounded heights. We obtain
\[
 \|\sqrt U\, T(v_i-Q)\|_2
       \le C\ell^{d-a}\|A_0\|_2+C_\ell\sqrt{\mathcal E}.
\]
Odd truncations give the same distributional field by the near-field estimate in
\S\ref{sec:2.1}. Choosing $\ell$ small after squaring proves \eqref{eq:absorb}. No
bound on $T$ from unweighted $L^2$ into itself has been used.

\Needspace{7\baselineskip}
\subsection{The corrected energy and moment}\label{sec:16.7}

There are fixed positive $\nu,c_0$ and a finite $C$ for which
\begin{equation}\label{eq:correct}
 \mathcal L=F+\nu C_*,\qquad 0\le\mathcal L\le C,\qquad
 \mathcal L'\le-c_0(D_0+\mathcal D_{\mathrm{low}})+C(\mathcal E+g^2).
\end{equation}
In fact the symmetric energy test of \eqref{eq:14} pairs
\[
 g_i^H=\frac m\alpha\nabla v_i^\alpha-\sqrt{v_i}\sum_jH_{ij}Tv_j
\]
with the actual flux divided by $\sqrt{v_i}$, with the convention
of zero product on vacuum. More explicitly the derivative is
\[
 F'=-\sum_i \pi_i c_i\int g_i^H\cdot
 \left(g_i^H-\sqrt{v_i}\sum_j A_{ij}Tv_j
                     -c_i^{-1}\sqrt{v_i}E_i\right).
\]
The difference of the internal fields is $A T(v-Q\mathbf 1)$, and
$g_i^H-g_i=-\sqrt{v_i}\sum_j H_{ij}T(v_j-Q)$. With the time weights this gives
\[
 F'\le-c\sum_i\int |g_i^H|^2+C(\mathcal W+g^2)
     \le-c' D_0+C'(\mathcal W+g^2).
\]
Only the tested energy is symmetric. The time chain rule does not require symmetry
of the evolution. Choose $\nu$ small to absorb the positive $D_0$ term in
\eqref{eq:lowd}, then use \eqref{eq:absorb} with sufficiently small $\varepsilon$
to absorb both gradient costs. This proves \eqref{eq:correct}. The scalar optimizer
is never differentiated in time.

By $|z_i|\le C\sqrt U\, h$ and $z_j=(v_j-Q)-\sum_k\pi_k(v_k-Q)$,
\begin{equation}\label{eq:skewwork}
 |\mathcal R|\le C_X\|A\|\|h\|_2\sqrt{\mathcal W}
        \le C_X'\|A\|(D_0+\mathcal D_{\mathrm{low}}+\mathcal E).
\end{equation}
In particular for a small fixed $\lambda_0>0$ the internal cap derivative minus
$\lambda_0\mathcal L'$ is bounded below by
\begin{equation}\label{eq:capwork}
 J'_{\mathrm{int}}-\lambda_0\mathcal L'
       \ge c_1\mathcal E-C_1 g^2,\qquad J\le J_0 .
\end{equation}
First choose $\lambda_0$ small enough that the $\mathcal E$ loss in
\eqref{eq:correct} costs less than a quarter of \eqref{eq:shell}, then require $P$
sufficiently close to $P^0$ to absorb \eqref{eq:skewwork}. We may further insist
that $0\le\lambda_0\mathcal L\le1$ by making this choice before imposing the matrix
tolerance. All constants in these estimates are determined \emph{after fixing the
cap}, uniformly over the allowed masses with $L_i\ge M_c/2$. For one row simply
read the correction term as zero. For $a\le d-1$ use \eqref{eq:shell} and the
subsequent local field estimate with $\lambda_0=0$ throughout. Denote the resulting
corrected moment by $J_c=J-\lambda_0\mathcal L$ in all ranges. It is absolutely
continuous and $J-1\le J_c\le J$. We apply \eqref{eq:capwork} on the set $\{J\le
J_0\}$ throughout.

\Needspace{7\baselineskip}
\subsection{Choosing the cap after extraction}\label{sec:16.8}

Suppose one of the two uniform bounds of Theorem~\ref{thm:9}, parts 1 and 2, fails
on every neighborhood, taking $P_k\to P^0$. A finite endpoint counts as failure by
Theorem~\ref{thm:1}. For the amplification bound take intervals whose running
height divided by initial height tends to infinity. Restart at any prescribed
positive time or at zero for bounded data. Normalize each by the running height, so
the initial heights tend to zero. The times in normalized units preceding the high
points tend to infinity by \eqref{eq:10} from the normalized starts. For the second
bound choose times with $\Delta_k t_k B_v(t_k)^\gamma\to\infty$ and use the
near-maximum procedure of \S\ref{sec:14}. The normalized preceding lengths $S_k$
satisfy $\Delta_k S_k\to\infty$. Here the deficits are bounded, and the
mass-preserving rescaling does not change the coefficients. In either construction
end at nearby space-time Lebesgue points above $3/4$, losing at most a bounded
amount of normalized time. Translate these to $(0,0)$.

On each bounded backwards interval use \eqref{eq:6}, the pressure bound, the field
splitting and the detection estimate as in \S\ref{sec:14}. We obtain a nonzero
ancient solution at $P^0$. In addition to local space-time convergence, pairings
with compact smooth spatial tests converge at the terminal slices by the uniform
flux bounds and time equicontinuity. The conclusion of \S\ref{sec:16.2} forces all
masses to equal $M_c$, hence $L_{ik}\to M_c$ and terminal tightness. In particular
the lower mass condition in \eqref{eq:shell} is eventually satisfied. Let $J_*>1$
exceed the weighted quadratic moment of the limiting stationary profile by more
than one. Fix $J_0>4e(J_*+2)$. Fix the cap as in \eqref{eq:shell}, increasing $R$
before fixing $\eta$ so that it covers the limiting support and the constant at
infinity times limiting weighted mass exceeds $2J_0$. Then $J_{\mathrm{end}}\le
J_*$ eventually. All choices in \eqref{eq:capwork} can now be made independently of
$k$ and $P_k$ eventually meets the required tolerance.

In the amplification case $J_{\mathrm{start}}>J_0$ by vanishing initial heights. At
a last crossing of $J_0$ the corrected value is at least $J_0-1$. It cannot
decrease afterwards by \eqref{eq:capwork} with $g=0$. This contradicts
$J_{\mathrm{end}}\le J_*$. In the second case the same argument precludes any such
crossing, so $J\le J_0$ on the entire preceding interval. Hence
\[
 J_*\ge (J_c)_{\mathrm{end}}\ge -1+c_1\Delta_k S_k ,
\]
again impossible. This proves uniformity on a common neighborhood, and continuation proves globality.

\Needspace{7\baselineskip}
\subsection{Following the center under time-dependent forcing}\label{sec:16.9}

Suppose part 4 of Theorem~\ref{thm:9} fails in every neighborhood, with $P_k\to
P^0$ and peaks unbounded at finite endpoints $T_k$. Use final intervals of lengths
$\tau_k<T_k/2$ where \eqref{eq:incoming} holds, with $2
L^{\mathrm{ext}}_k\tau_k\le1$. Here $L^{\mathrm{ext}}_k$ denotes the constant $L$
in \eqref{eq:incoming}. In each such interval take a running height so large that
its length scale $r_k=H_k^{-1/d}$ satisfies
\[
 r_k\to0,\qquad G_k r_k^{a+1}\to0,\qquad
 G_k^2\tau_k r_k^a\to0 ,
\]
the normalized initial heights tend to zero, $L_k^{\mathrm{ext}}r_k^{a+2}\to0$ and the preceding normalized
lengths tend to infinity. Indeed we may require the high point
to lie in the last half of the physical interval and
$\tau_k r_k^{-a-2}\ge 2k$ before trimming the normalized interval. This is possible
since in each individual trajectory the heights are bounded on every strictly
interior compact interval. Normalized fields are
$E_i^r(y,s)=r^{a+1}E_i(x_{\mathrm{ref}}+r y,t_{\mathrm{ref}}+r^{a+2}s)$.
They vanish uniformly on bounded normalized intervals. In the proof of \eqref{eq:6}
the global entropy drift with this added field can be integrated by parts against
$zE'(z)-E(z)\ge0$ since $\operatorname{div}E_i^r\ge-d L^{\mathrm{ext}}_k r^{a+2}$
in distributions. The latter bound is uniform by choosing heights larger if
necessary. Spatial mollification justifies the pairing. The local cylinder
estimates gain only a bounded-field cost $O(r_{\mathrm{cyl}}^{d+2})$. The pressure
and flux bounds use bounded velocity directly. Thus the same extraction, terminal
tightness and choices of cap and constants apply.

With indices suppressed, solve backwards from $Y(0)=0$ the bounded velocity equation
\[
 Y'=\frac{\sum_i w_i L_i E_i^r(Y,s)}{\sum_i w_i L_i}.
\]
Existence suffices by the Carath\'eodory existence theorem. Use the cap centered at
$Y(s)$. It is an admissible time-dependent test by approximation, and
\eqref{eq:capwork} holds at each position. The part of the external derivative
involving $E_i^r(x)-E_i^r(Y)$ is at least $-2 L^{\mathrm{ext}} r^{a+2}J$ by
\eqref{eq:incoming} and $|x||X(x)|\le2\Phi(x)$. For the rest set $d_i=E_i^r(Y)-Y'$.
Then $\sum_iw_i L_i d_i=0$, $|d_i|\le2G r^{a+1}$. In particular $d_1=0$ when $n=1$.
The one-sided term is still present and is controlled by the same
integrating factor below. In coordinates about $Y$ subtract from $\int X v_i$ the
vector $(L_i/\int\rho)\int X\rho$. The terms subtracted cancel, and the differences
are bounded by
$C_X(\|z_i\|_2+\Delta)$ by compact support of $X$ and $L_i\ge M_c/2$. Hence by
\eqref{eq:gap} and Young's inequality the total cost is at most $c_1\mathcal E/2+C
G^2r^{2a+2}$. Using $g\le G r^{a+1}$ in \eqref{eq:capwork} gives
\begin{equation}\label{eq:externalcap}
 (J_c+1)'\ge -2 L^{\mathrm{ext}} r^{a+2}(J_c+1)-C G^2r^{2a+2}
                                     \quad(J\le J_0).
\end{equation}
Initial $J>J_0$ holds regardless of the initial center, since the normalized
initial height tends to zero and the cap is constant off a fixed ball. From the
last crossing, integrating for at most $\tau r^{-a-2}$ yields
\[
 J_*+1\ge e^{-1}J_0-C G^2\tau r^a ,
\]
which contradicts our choices. This proves part 4. For a claim of unbounded peaks
at an endpoint, boundedness on every strictly interior interval is essential and is
part of the solution class.

\Needspace{7\baselineskip}
\subsection{Sharpness and graphs with a strict deficit}\label{sec:16.10}

At $L_i=M_c$ a common scalar stationary optimizer solves every
row regardless of $c_i$, so Theorem~\ref{thm:3} gives
$\lambda_C=r^{\theta-1}$ at $L_i=rM_c$. If $r>1$,
Theorem~\ref{thm:14} below supplies compact data forcing collapse
for any speeds. Its proof uses the spatial and energy estimates
of this section, independently of the assertion about the ray.

For common speed $c$ and $1/2\le r<1$ start each row at $rQ$
and take the same unit scalar solution at time $ct$. Its initial
energy is $(r^m-r^2)U(Q)\le C(1-r)$ and decreases. The second
moment has derivative $2ac F$ by \eqref{eq:15}, using capped
quadratics as in \S\ref{sec:15.2}. At time $(1-r)^{-1}$ the
moment is bounded uniformly. A fixed ball retains a fixed positive
mass, giving a lower bound for the peak. Since
$\Delta=n M_c(1-r)$, the deficit power in part 2 cannot be
improved. For $d-2<a<d$, Theorem~\ref{thm:15} gives the same
conclusion with unequal speeds.

On a directed graph delete zero-mass species or keep them as
identically zero. Suppose every interacting component has a
normalization as in Theorem~\ref{thm:9}, with mass ceilings in its
box and a positive total deficit in that box. Arbitrary arrows
between components are allowed. The full system satisfies
$B(t)\le C t^{-1/\gamma}$ with a constant depending on the system
and ceilings. Indeed in any bounded ancient solution eliminate
source components by applying part 2 from times tending to minus
infinity. A singleton without a loop becomes a pure diffuser once
its predecessors vanish, so the same conclusion follows by
Theorem~\ref{thm:2} at its actual mass. Continue in topological
order and apply Theorem~\ref{thm:7}. This also allows strictly
subcritical balanced components, or any components satisfying the
ancient-solution criterion on their own boxes.

\Needspace{6\baselineskip}
\textbf{From a reversible array to a one-way cycle.}
For a concrete example, take speeds $(1,2,5)$ and let
\[
  P_\varepsilon=\frac{1-\varepsilon}{3}
     \begin{pmatrix}1&1&1\\1&1&1\\1&1&1\end{pmatrix}
      +\varepsilon
     \begin{pmatrix}0&1&0\\0&0&1\\1&0&0\end{pmatrix},
      \qquad 0\le\varepsilon\le1 .
\]
The invariant law stays uniform. The stationary current
$\pi_1P_{12}-\pi_2P_{21}$ equals $\varepsilon/3$, so
every $\varepsilon>0$ violates detailed balance.
For sufficiently small $\varepsilon$ and $0\le h\le1$, the masses
$(1-h,1,1)M_c$ give globality of every maximal solution. For $h>0$
the estimate is $B_v(t)\le C(h M_c t)^{-1/\gamma}$ with $C$
independent of $h$. At $h=0$ the stationary family rules out
shape-independent decay.

Now take any $h>0$ and the mass vector
\[
             (1+h,\,1+2h,\,1+3h)M_c .
\]
Theorem~\ref{thm:14} gives compact data forcing collapse for
every $\varepsilon\in[0,1]$. When $d-2<a<d$ and $\varepsilon=1$,
Theorem~\ref{thm:15} still describes starts near a common optimizer
on the equal-mass ray. Globality for unrestricted shapes at or
below the corner remains open here at this end of the family.

\Needspace{32\baselineskip}
\section[Arbitrary directed arrays and the classification of fixed shapes]{Arbitrary directed arrays\\ and the classification of fixed shapes}\label{sec:17}

There is a second way to bypass the obstacle in \S\ref{sec:12}. For a profile
that keeps its shape, average the \emph{whole field of one row} over a line
segment. The segment may be translated before averaging. This resolves the
singularity even for $d-1<a<d$, where estimating a selected subset of the source
layers by the absolute force can give infinity.

\Needspace{22\baselineskip}
\begin{theorem}[Classification of fixed shapes]\label{thm:10}
Let an isolated strongly connected group have at least one internal edge. Allow
any directed coefficients and positive masses, and $0<a<d$. Consider global
solutions in \S\ref{sec:1} of the form
\begin{equation}\label{eq:66}
          u_i(x,t)=l(t)^{-d} f_i((x-y(t))/l(t)),\qquad
          l>0,\quad l,y\in C^1,\quad t>0 .
\end{equation}
No center, monotonicity, moments or support condition on the shapes is imposed.
There is a fixed spatial center. Relative to it every shape is compact and
radially decreasing. More precisely, with $\lambda_*=\lambda_C(M)$ and
sensitivities as in \eqref{eq:1},

\begin{itemize}
\item if $\lambda_*<1$, no such global solution exists,
\item if $\lambda_*=1$, the only possibilities are the translates and dilations of the
stationary vector of Theorem~\ref{thm:3},
\item if $\lambda_*>1$, the only possibilities are the expanding solutions. For a
fixed normalization of the positive quadratic coefficient there is \emph{exactly
one} centered expanding profile. The only time parameter is its positive initial
age.
\end{itemize}
\end{theorem}

In particular there is no traveling wave of nonzero speed. No rigidity of
general time-dependent shapes is asserted. We adapt the Newtonian
interval-center argument and the construction with independent sources in
\S\ref{sec:19} from Wu and Peng~\cite[Theorem~C and \S 10]{WP}. We give the
proofs for the Riesz kernel. Above the Newtonian power the pressure regularity,
far-field derivative and treatment of the extremal interval require care.

\Needspace{7\baselineskip}
\subsection{Recovering pressure and proving compact support}\label{sec:17.1}

At any positive time the shapes are bounded with finite mass, and a regular time
gives the spatial Sobolev properties. Testing \eqref{eq:1} in the moving
variables gives
\begin{equation}\label{eq:67}
 \operatorname{div}\{f_i\nabla[p_i(f_i)-V_i[f]+b\cdot x+\kappa |x|^2/2]\}=0,
 \qquad b=l^{a+1}y',\qquad \kappa=l^{a+1}l'.
\end{equation}
The coefficients are constant. Indeed subtract two identities, valid for every
time by continuity in the test pairings. A nonzero difference gives invariance
of the finite nonzero density under translations or dilations about a point. To
see this, test the difference against compact tests transported by the
corresponding affine flow and differentiate in the flow parameter. Infinitely
many disjoint translates of a slab or dilates of an annulus of positive mass
contradict finiteness. Thus $l^{a+2}$ is affine and $\kappa\ge0$ by globality.
For $\kappa>0$ translate the profile origin to $-b/\kappa$. Then $y-lb/\kappa$
is constant in physical variables and the new $b$ is zero.

Set $G_i=V_i[f]-b\cdot x-\kappa |x|^2/2$. For $\kappa=0$ test \eqref{eq:67} by
$(p_i(f_i)-h)_+-G_i$ times an expanding cutoff of radius $R$. The flux is in
$L^1\cap L^2$ by \eqref{eq:5} and $\sqrt{f_i}\nabla p_i(f_i)=(mD_i/\alpha)\nabla
f_i^\alpha$ on the occupied set. The cutoff error tends to zero since the test
grows at most linearly. Let $h\downarrow0$ using weighted square integrability.
For $\kappa>0$ use instead $\min((p_i(f_i)-h)_+-G_i-N,0)$, compactly supported
uniformly in $h$ for fixed $N$ by boundedness of the potentials. Pass first
$h\downarrow0$ at levels $N$ whose equality sets have zero measure, then
$N\to\infty$. These are local $H^1$ tests by truncation, and the flux is locally
square integrable. In either case the weighted square vanishes. In particular
\begin{equation}\label{eq:68}
 p_i(f_i)\in H^1_{\mathrm{loc}},\qquad
       \nabla p_i(f_i)=\mathbf 1_{\{f_i>0\}}\nabla G_i .
\end{equation}
For the unweighted statement let the clipped pressures converge. Their gradients
are $\mathbf 1_{\{p_i>h\}}\nabla G_i$ and $\nabla G_i$ is locally in $L^2$ by
\eqref{eq:5}.

We detail an implication of \eqref{eq:68}. On almost every coordinate line the
continuous representative of the pressure is nonnegative and differs from $G_i$
by a constant on each positive interval. Its oscillation between two points is
at most the oscillation of $G_i$ on their segment. If a zero intervenes, compare
each positive endpoint to its nearest intervening zero. The same bound on
coordinate segments implies local H\"older continuity of the pressure with any
available H\"older exponent of $G_i$ up to one. Indeed join almost every pair by
the coordinate polygon in a smaller cube, use Fubini, and extend from Lebesgue
points. The inverse pressure law is Lipschitz on bounded pressure ranges. Thus
on nested balls one can repeat the potential gain in \S\ref{sec:8.1} until $G_i$
is $C^{1,\varepsilon}$ for some $\varepsilon>0$. Now the pressures are locally
Lipschitz, and $f_i$ is $C^1$ because the inverse power has zero derivative at
vacuum. On each connected positive component $p_i(f_i)=G_i-C_{i,\mathrm{comp}}$.

The bounds just obtained are uniform on a smaller ball given the height bound on
a larger ball, total masses, fixed positive buffer widths and bounds on the
derivatives of the added polynomial there. Additive constants in $G_i$ do not
matter. The proof uses the separated kernel for the distant input, so no height
bound beyond the larger ball is needed. A bounded prefactor on the potentials
also preserves uniformity.

The unscaled potentials vanish uniformly at infinity by \eqref{eq:17} and
tightness. If $\kappa=0$, applying the preceding regularity argument on
translated unit balls shows $\nabla V_i\to0$ uniformly too, by compactness in
$C^1$. For $\kappa>0$, around a distant $x_0$ use length $h=1/|x_0|$ and bounded
densities $f_i(x_0+h z)$ without amplitude scaling. The local contribution to
the potential in $z$ has prefactor $h^\delta$. For clarity about the distant
part, cut the rescaled kernel smoothly outside a fixed local ball. At order
$k=0,1,2$ its derivatives there cost at most a constant times the original
positive potential, since the rescaled separation is bounded below. The
polynomial has bounded first and second derivatives on the rescaled ball. The
same bootstrap gives uniform $C^{1,\varepsilon}$ control of the rescaled
potentials on smaller balls. Their uniform convergence to zero gives $|\nabla
V_i(x_0)|/|x_0|\to0$. In this argument the local input has bounded height and
the exterior derivative estimate replaces a bound on the total rescaled mass.

For $\kappa>0$ the pressure therefore decreases with outward radial derivative
at most $-1$ at all sufficiently remote positive points. For $\kappa=0$, $b\ne0$
it decreases in direction $b/|b|$ with derivative at most $-|b|/2$ there. From
an occupied point follow the opposite direction as long as one is outside the
fixed ball. Pressure increases, so no zero can be reached, and its boundedness
bounds the length of that segment. This proves compact support in both cases.

It remains to justify compactness when $\kappa=0=b$. Every component constant is
positive. Otherwise strict positivity of $V_i$ would preclude a finite boundary,
and on the whole space a fixed positive amount of input mass would give
$f_i(x)\gtrsim |x|^{-d}$ at infinity. Hence $p_i(f_i)\le V_i$ everywhere. For
large $|x|$ let $s(z)$ be the distance to the boundary of $B_{|x|/2}(x)$ inside
this ball. At a maximizing point $z$ of $s(z)^d\max_i f_i(z)$ write $s=s(z)$ and
the maximum as $A>0$, if positive. On $B_{s/2}(z)$ the height is at most $2^d
A/s^d$, and the total mass there is at most $\epsilon=\sum_i\int_{|y|\ge |x|/2}
f_i(y)$. By \eqref{eq:17} the near potential is bounded by
$C\epsilon^{1-\theta}(A/s^d)^\theta$. The rest costs $Cs^{-a}$. Multiplication
by $s^a$ gives
\[
                      A^\theta\le C\epsilon^{1-\theta} A^\theta+C .
\]
Absorb for large $|x|$. At the center of that ball this yields $f_i(x)\le
C|x|^{-d}$.

Now apply \eqref{eq:68} to $f_i^R(z)=R^d f_i(Rz)$ on fixed annuli. The pressure
and potential both scale by $R^a$. The local heights and total masses are
bounded uniformly, hence the potentials are precompact in $C^1$ on smaller
annuli. The only possible limit is $(\sum_j\chi_{ij}M_j)|z|^{-a}$ by convergence
of the rescaled measures to centered atoms and local kernel integrability with
the annular bound. Consequently
\[
       \partial_r V_i(x)=-|x|^{-a-1}\left(a\sum_j\chi_{ij}M_j+o(1)\right)
                    \quad (|x|\to\infty)
\]
uniformly in angle, including when the absolute force kernel is not locally
integrable. Every exterior component meets a fixed closed ball by following an
inward ray. If its constant is smaller than the positive minimum of $V_i$ on
that ball, it contains the ball since no boundary is possible there. There is at
most one such component per row. The positive constants of components reaching
the exterior thus have a uniform positive lower bound, and decay of the
potentials proves compact support.

\Needspace{7\baselineskip}
\subsection{Translating the test interval}\label{sec:17.2}

Fix a unit direction $e$. Over all rows and all nonempty intervals of positive
superlevel sets on lines parallel to $e$, let $C$ be the supremum of the axial
coordinates of their centers. It is finite by compact support. Take intervals of
a single row $i$ with centers $c_n\to C$. The average of $\partial_e V_i$ on
each is $b\cdot e+\kappa c_n$ by the two equal endpoint pressures. Both
endpoints belong to the same positive component as the interval because the
level is positive. Translate the \emph{target interval} by $(C-c_n)e$. The new
average differs by $o(1)$ by uniform continuity of the whole field on a fixed
compact set, irrespective of the interval length.

Every source interval in \eqref{eq:27} has center $c'\le C$. For the translated
target the regularized kernel gives a nonpositive contribution to the average,
of magnitude at least $a(C-c')/D_0^{a+2}$ per unit source mass, where $D_0$
exceeds all pair distances plus one. This is exactly the paired one-dimensional
density calculation before \eqref{eq:28}, now used for a single ordered pair of
intervals. For $0<\epsilon<1$ the bound is uniform. Since the sources are $C^1$
and compactly supported, transferring the gradient to the sources gives locally
uniform convergence $\nabla K_\epsilon*f_j\to\nabla K*f_j$. Thus
\begin{equation}\label{eq:69}
 b\cdot e+\kappa C\le
          -aD_0^{-a-2}\sum_j\chi_{ij}\int(C-c')\,d\Lambda_j .
\end{equation}
No selected subcollection of singular forces was estimated in absolute value.

When $\kappa=0$ and $b\ne0$ take $e=b/|b|$ for a contradiction. For $\kappa>0$
we have set $b=0$. Using both directions forces every center to be zero. For
$\kappa=0=b$ all intervals of every incoming species are centered at $C$ almost
everywhere in their lift. Each such row has positive mass, so supplies intervals
at $C$ for the same argument. Propagate backwards by strong connectivity. By
layer cake all densities are reflection symmetric and nonincreasing away from
the central plane along its perpendicular lines. In the stationary case these
planes pass through the common barycenter. Taking all directions gives common
radial decrease.

\Needspace{7\baselineskip}
\subsection{Expanding profile uniqueness}\label{sec:17.3}

The radial pressures now satisfy \eqref{eq:53} with $\lambda=1$ and trap
coefficient $\kappa\ge0$. Section~\ref{sec:8} gives strict decrease, the edge
behavior and the quadratic central drop, with confinement only strengthening the
drop. Theorems~\ref{thm:3} and~\ref{thm:6} and the sign test in \S\ref{sec:13.1}
give the alternatives in Theorem~\ref{thm:10}. To settle uniqueness at fixed
$\kappa>0$, compare two profiles with the same masses and trap. After
interchanging them if necessary, let
\[
 s_*=\min_{i,t} b_i^f(t)/b_i^g(t)\le1
\]
in the top-down coordinates of \S\ref{sec:8.2}, with the top ratios given by
limits. Reduce the lengths of $f$ by the factor $s_*^{1/d}$. Its new reciprocal
volumes dominate those of $g$ and touch somewhere. Its new trap is $\kappa
s_*^{-(a+2)/d}\ge\kappa$. In \eqref{eq:54} the added term equals a positive
dimensional constant times the trap coefficient times the layer radius to the
power $a+2$. This follows by scaling the integral there and using $d\theta=a$.

At an interior or bottom contact the two radii agree, so the right side for the
dilated vector is at least as large. At a top contact their ratio tends to one,
and \eqref{eq:36} gives a lower limit at least one for the ratio of the two
right sides. A differing row has strictly smaller left side or strictly smaller
limiting ratio by \S\ref{sec:8.2}. Thus the row agrees identically. Equality in
\eqref{eq:54} forces equal trap coefficients, hence $s_*=1$, and equal incoming
rows by strict increase of $\partial_1\mathcal B$ in its second argument.
Propagating gives uniqueness. Dilation realizes any prescribed positive
coefficient from one such profile. The affine scale law in \eqref{eq:67} leaves
only the initial age, which cannot be zero because the trace must be an $L^1$
density. This completes the classification.

\Needspace{22\baselineskip}
\section{A sharp dynamical threshold with stationary inputs}\label{sec:18}

For the entire power range, a critical balanced component can receive distinct
nonzero fields at different vertices. Even a spatially constant field can move
the center of one row relative to the others. To handle this, we extract a
positive quadratic term in the relative centers from rearrangement. We will also
use the resulting criterion to exhibit opposite dynamics at identical
supercritical masses.

\Needspace{14\baselineskip}
\begin{theorem}[Prescribed critical sources]\label{thm:11}
Fix finitely many independent balanced critical source groups, each started at
any translated and dilated stationary vector from Theorem~\ref{thm:3}. Allow
arbitrary nonnegative arrows from these sources into a single connected
internally balanced receiving group. Use the prescribed source data throughout
and vary the receiver over \emph{all} $L^1$ data of its specified masses. For
$0<a<d$ every maximal solution is global for every such receiver datum if and
only if the receiver's internal $S\le1$. If $S>1$, some bounded compact receiver
data force every maximal solution to break down. At $S=1$ the conclusion is
finite-time regularity in the class of \S\ref{sec:1}. Theorem~\ref{thm:5} shows
why this permits unbounded peaks over infinite time.

For all $0<a<d$ the global assertion on the closed box of
\S\ref{sec:16} holds also for receivers \eqref{eq:61} in the
neighborhood of Theorem~\ref{thm:9}, with the prescribed stationary
inputs. On $L_i=rM_c$ the sharp all-data threshold for these
receivers is $r=1$ in each of the following settings.
\begin{itemize}
\item For common speed and identical incoming velocities, for every
$0<a<d$, there is a collapsing solution when $r>1$.
\item For arbitrary speeds and possibly distinct inputs, for
$d-2<a<d$, some bounded compact receiver data force every maximal
solution to collapse when $r>1$.
\end{itemize}
No uniform-in-time bound at the forced critical corner is claimed.

\end{theorem}

\Needspace{7\baselineskip}
\subsection{A one-sided bound on each external field}\label{sec:18.1}

\Needspace{3\baselineskip}
\textbf{A bounded trace in a closed balanced subsystem.} Consider an unbounded
full initial vector. A closed balanced subsystem with bounded initial densities
then inherits the positive-time assumptions of \S\ref{sec:1}. We prove it is
bounded up to zero, so we may apply \eqref{eq:14} starting at the source datum.

Write $B_0$ for its initial peak and $B(t)$ for its own peak. Use
$\phi_R(x)=(1+|x-x_0|^2/R^2)^{-p}$ with $p>d/2$ and $Q_R=\sum_i w_i\int\phi_R
u_i$. Its Hessian is bounded by $CR^{-2}\phi_R$, and
\[
 |\nabla\phi_R(x)-\nabla\phi_R(y)|
 \le CR^{-2}|x-y|(\phi_R(x)+\phi_R(y)).
\]
For separations $\le R$ compare the values along the segment, and otherwise use
the separate gradient bounds. Apply \eqref{eq:15}, first with expanding cutoffs,
and \eqref{eq:17} on positive time intervals. This gives
\[
 |Q_R'|\le CR^{-2}B(t)^\theta Q_R,\qquad
 Q_R(s)\le C B_0 R^d\exp\left(CR^{-2}\int_0^s B(q)^\theta\,dq\right).
\]
The cutoff passages use bounded Hessians on each fixed scale and \eqref{eq:4}.
The time integral is finite by \eqref{eq:2} and $\theta/\gamma<1$, and $Q_R$ is
continuous down to zero.

For small $t>0$ choose an interior time $s\le t$ and a space-time Lebesgue point
of height $H$ there with $s^{1/\gamma}H$ at least $7/8$ of the supremum of
$q^{1/\gamma}B(q)$ on $(0,t]$. This is possible by strong traces. Then
$B(q)\le(8/7)H(s/q)^{1/\gamma}$ for $q\le s$. Normalize by height $H'=5H/4$,
centering at this point, using length $(H')^{-1/d}$. On a fixed small fraction
of the preceding time $s$ the bound becomes at most one. The point has
normalized height $4/5$. Apply \eqref{eq:8}--\eqref{eq:9} with starting radius
$r=\epsilon\sqrt{s(H')^\gamma}$ in normalized variables. Here $\epsilon>0$ is
fixed sufficiently small, and $r$ is sufficiently small by \eqref{eq:2}. At any
such starting radius the proof gives $\iint_{Q_r}u_i\ge c r^{d+2}$ in normalized
variables, since the threshold for $A_0$ is independent of $r$. Thus some slice
before $s$ has mass at least $c r^d$ on the physical ball of radius
$R=r(H')^{-1/d}$. But $R^2=\epsilon^2 s(H')^\theta$, so the exponential in the
estimate for $Q_R$ is bounded. On this ball $\phi_R\ge 2^{-p}$. Hence $r^d\le C
B_0 R^d$ and $H\le C B_0$. The choice of the weighted point gives $B(t)\le C'
B_0$ for all sufficiently small $t$. Equations \eqref{eq:5}--\eqref{eq:7} and
the pressure test, started at positive times tending to zero, give the missing
Sobolev integrals. This proves the assertion for the subsystem, without a
uniqueness hypothesis.

\Needspace{3\baselineskip}
\textbf{Stationary external potentials.} The source groups stay stationary along
every solution by \eqref{eq:14}, as in \S\ref{sec:11.2}. Write the external
contribution to the velocity of row $i$ as $E_i=\nabla W_i$, including all row
factors in that velocity. For some finite $G,L$,
\begin{equation}\label{eq:70}
         |E_i|\le G,\qquad
         (E_i(x)-E_i(y))\cdot(x-y)\ge-L|x-y|^2 .
\end{equation}
Bounded continuous gradients follow from \S\ref{sec:8}. For the second assertion
write each source density as $f_j=\varphi_j(V_j)$ by \eqref{eq:34}, with
$\varphi_j$ a convex positive-part power, nondecreasing with bounded derivative
on the relevant range. For a nonzero increment $h$ set
\[
 \mathfrak d_h g(x)=\big(g(x+h)+g(x-h)-2g(x)\big)/|h|^2,
 \qquad N_h=\max_j\|(\mathfrak d_h f_j)_-\|_\infty .
\]
This number is finite for each fixed $h$. Split the \emph{potential} kernel by a
nonnegative smooth cutoff at radius $l$. The inner convolution of $\mathfrak d_h
f_j$ is bounded below by $-Cl^\delta N_h$. On the outer part transfer the
difference to the kernel and bound its Hessian by $Cl^{-a-2}$. Thus $\mathfrak
d_h V_j\ge-Cl^\delta N_h-C_l$. The convex tangent inequality gives $\mathfrak
d_h f_j\ge\varphi_j'(V_j)\mathfrak d_h V_j$. Choose $l$ small and absorb,
uniformly in $h$. The same potential split for the incoming sums gives
$\mathfrak d_h W_i\ge-L$. By continuity $W_i+L|x|^2/2$ is convex, proving
\eqref{eq:70}. No upper Hessian bound is needed.

\Needspace{7\baselineskip}
\subsection{A cost for different centers}\label{sec:18.2}

At the critical masses of a balanced receiver use the unit-height normalization
of \S\ref{sec:3.2}. In the range $J\le J_{\max}$ for a cap as there, put
$f_i=u_i\mathbf 1_{B_R}$, $m_i'=\int f_i$, and $b_i'=(m_i')^{-1}\int x f_i$. The
radii can be fixed so $m_i'\ge M_i/2$. Besides \eqref{eq:16} there is a second
lower bound,
\begin{equation}\label{eq:71}
 F(f)\ge c_R\sum_{ij}a_{ij}m_i'm_j'|b_i'-b_j'|^2.
\end{equation}
Indeed split off $\epsilon_R(4R^2-|x|^2)_+$ from $K$. For $0<2\epsilon_R\le
a(2R)^{-a-2}$ the remaining kernel is nonnegative radial decreasing. Its
interaction cannot decrease under simultaneous symmetric decreasing
rearrangement. All original and rearranged supports lie in $B_R$. The quadratic
piece therefore compares the pairwise squared distances exactly. Dividing by
$m_i'm_j'$, the original average squared distance is the sum of the two
variances about their own means and $|b_i'-b_j'|^2$. Rearrangement minimizes the
second moment about any prescribed center after translation, by layer cake on
sets. Thus the interaction gain is at least the right side of \eqref{eq:71} with
$c_R=\epsilon_R/2$. The rearranged energy is nonnegative. This proves
\eqref{eq:71}.

Spend half the interior energy on \eqref{eq:16} and half on \eqref{eq:71} in the
proof of \eqref{eq:18}, fixing the shell first, then $R$, then the cutoff slope.
By connectivity and positive lower bounds on the $m_i'$, the \emph{internal}
contribution to the derivative of the cap satisfies
\begin{equation}\label{eq:72}
       J'_{\mathrm{int}}\ge c_R'\left(\mu+\sum_i|b_i'-b_1'|^2\right),
       \qquad \mu=\sum_i\int_{B_R^c}u_i .
\end{equation}
Here and below constants following the choice of cap may depend on it. The small
exterior error is absorbed using \eqref{eq:16} alone, before the coefficient of
the center cost matters. This estimate concerns the balanced
receiver. For a directed receiver we use \eqref{eq:externalcap}
for the corrected moment.

\Needspace{7\baselineskip}
\subsection{Following the mean external velocity}\label{sec:18.3}

Suppose first a critical balanced receiver breaks down at finite time. Fix a
final interval of length $\tau<T_*/2$ with $2L\tau\le1$. Starting there,
normalize successive running peaks tending to infinity by lengths
$r\downarrow0$. The receiver is bounded by one in these variables, and the
normalized initial heights tend to zero. In physical variables $F$ has a uniform
upper bound on that interval by $F'\le-D/2+C G^2$ from \eqref{eq:48}. Hence in
normalized variables $0\le F\le C r^a$. The source heights tend to zero and
\eqref{eq:9} gives slices with a nonzero local limit after translation. As in
\S\ref{sec:3.2} the limit has full masses and compact support. Use this
translation for the terminal center of the cap at each detected slice.

In the rescaled variables write $E_i^r(x)=r^{a+1}E_i(x_{\mathrm{ref}}+rx)$ with the
spatial translation $x_{\mathrm{ref}}$ of that slice. Integrate backwards from center
zero at detection the equation
\[
     Y'=\frac{\sum_i w_i M_i E_i^r(Y)}{\sum_i w_i M_i}.
\]
A solution exists on the whole comparison interval by continuity and
boundedness. No flow uniqueness is needed. Use $J=\sum_i w_i\int\Phi(x-Y)u_i(x)$
with all densities in normalized variables. This is an admissible time-dependent
test by approximation after subtracting the exterior constant. Each
instantaneous internal estimate is translation invariant. The contribution from
$E_i^r(x)-E_i^r(Y)$ is bounded below by $-2L r^{a+2}J$ using \eqref{eq:70} and
$|x-Y||X(x-Y)|\le2\Phi(x-Y)$.

Put $d_i=E_i^r(Y)-Y'$. Then $\sum_iw_iM_i d_i=0$ and $|d_i|\le2G r^{a+1}$. In
coordinates about $Y$, subtract the reference first moment $M_i b_1'$ from $\int
X u_i$ in the sum against $w_i d_i$. The exterior part and the missing interior
masses cost $C_\Phi\mu$ in this difference, and the remaining cost is $m_i'
|b_i'-b_1'|$. In particular the absolute contribution is at most
\[
 C_\Phi G r^{a+1}\left(\mu+\sum_i |b_i'-b_1'|\right).
\]
By \eqref{eq:72} and Young's inequality, for $G r^{a+1}$ sufficiently small,
\begin{equation}\label{eq:73}
          J'\ge-2L r^{a+2}J-C_\Phi G^2 r^{2a+2}
                 \qquad (J\le J_{\max}).
\end{equation}
The terminal value is bounded by a fixed $J_*$ by tightness, after choosing
$J_*$ above the limiting quadratic moment. Choose $J_{\max}>4e(J_*+1)$ and a cap
as above with exterior constant large enough that initially $J>J_{\max}$
regardless of the initial center. The normalized duration is at most $\tau
r^{-a-2}$. Integrating from the last crossing of $J_{\max}$ gives
$J_{\mathrm{end}}\ge e^{-1}J_{\max}-C_\Phi G^2\tau r^a$, a contradiction.

For strict subcriticality one may use \S\ref{sec:11.1}. For $S>1$ concentrate a
bounded compact negative-energy vector by a length $r$ as in \S\ref{sec:15.2}.
Here the input cost is at most $C G^2 t$ globally, without a vacuum argument.
Equations \eqref{eq:60} and the subsequent moment proof apply on any fixed short
interval. This proves the balanced assertion with the sources held fixed.

\Needspace{7\baselineskip}
\subsection{Directed receivers with fixed sources}\label{sec:18.4}

By \S\ref{sec:18.1} the source groups remain stationary even when
the receiver has only an integrable initial trace. Their incoming
velocities in the normalized equations satisfy \eqref{eq:incoming}
by \eqref{eq:70}. Apply part 4 of Theorem~\ref{thm:9} to the receiver.
Since the sources are bounded, \eqref{eq:2} for the full system
excludes any finite maximal time. There is no dependence of the
matrix neighborhood on the chosen source profiles or their positions.

When the velocities are identical and $c_i=c$, take the scalar
receiver with diffusion and internal sensitivity both $c$ and
this same external velocity. For $r>1$ the balanced assertion just
proved supplies a collapsing trajectory at mass $rM_c$. Setting
every receiver equal to that trajectory solves the system by
stochasticity, and peak divergence precludes extension.
For $d-2<a<d$, the construction at the end of \S\ref{sec:21.9}
gives the stronger assertion with arbitrary speeds. It uses only
the source estimate of \S\ref{sec:18.1} and the separation argument
for a core placed far from the prescribed supports. This proves
the remaining assertion of Theorem~\ref{thm:11}, subject to that
construction. A mere height bound on a time-dependent upstream
solution would not supply the one-sided derivative bound needed here.

\Needspace{25\baselineskip}
\section{Coexistence at the same supercritical masses}\label{sec:19}

We give a dynamical counterexample to universal collapse for arbitrary directed
graphs. It works across $d-2<a<d$, including $d=2$. In the Newtonian
construction of Wu and Peng~\cite[Theorem~C and \S 10]{WP}, common-center radial
data give the collapsing experiment. Here we keep the separated stationary
sources fixed and change only the receiver data. The two lifespans differ.

\Needspace{18\baselineskip}
\begin{theorem}[Coexistence with fixed sources]\label{thm:12}
Let $N\ge2$ be an integer and let $\kappa>0$ be arbitrary. Use $N$ independent
scalar sources with unit coefficients and mass $M_c$ each. Each feeds the
receiver with sensitivity $\kappa$. The receiver is either a unit scalar
population or \emph{any} irreducible stochastic array \eqref{eq:61} with $c_i=1$
and the same incoming field in every row. Give each normalized receiver mass
$rM_c$ with
\[
                              1<r<N .
\]
Then one can fix the source profiles so that there are both a compact stationary
solution and a solution breaking down in finite time with exactly these
parameters and source data. Each stationary receiver row is nonradial about
every point. The collapsing receiver data can be compact and radial about one
point. For the scalar receiver every maximal solution from the chosen collapsing
data breaks down. For the matrix receiver the collapsing trajectory can be
chosen synchronized. Taking $N=2$ and the one-way three-cycle gives five
populations with a genuinely irreversible supercritical component. The internal
multiplier is $r^{\theta-1}<1$. These statements hold for all $0<a<d$.
\end{theorem}

The coefficient matrix, including $\kappa$, can be kept fixed across the
indicated interval of $r$. The required source separations may depend on $r$.
For the scalar receiver and for the near-reversible family of
Theorem~\ref{thm:11}, the same graph at $r\le1$ with any such
stationary sources gives globality for all receiver data. The critical sources
make the full graph reducible. Thus the example does not decide universal
collapse on an isolated irreducible component. It also does not contradict the
criterion for globality \emph{for all data}.

\Needspace{7\baselineskip}
\subsection{The variational problem in separated balls}\label{sec:19.1}

Let $f_*$ denote a centered compact unit-coefficient scalar optimizer of mass
$M_c$ and $V_*=K*f_*$. Put $x_l=l L e_1$, $1\le l\le N$, and keep the source
profiles $f_*(\cdot-x_l)$ stationary. For a scalar receiver minimize
\begin{equation}\label{eq:74}
 \mathcal E(g)=\frac1\theta\int g^m-\frac12\int g(K*g)
            -\kappa\sum_l\int g V_*(\cdot-x_l)
\end{equation}
over $g\ge0$ supported on $\bigcup B_T(x_l)$, of mass $M'=rM_c/N$ in each ball.
The radius $T$ will be fixed large, and $L>4T$ then taken large. We must show
there is a vacuum collar, since the problem in the whole space has no walls.

By the scalar sharp inequality the contribution of the first two terms within
each separate ball is at least $[1-(M'/M_c)^{1-\theta}]\int g_l^m/\theta$, where
$g_l$ is the restriction. Terms between balls cost $O((L-2T)^{-a})$ and the
potential terms are bounded by mass. Thus a minimizer exists by weak $L^m$
compactness and the diagonal truncation in \S\ref{sec:4.2}. With $T$ fixed the
$L^m$ bounds are uniform for large $L$. On each ball the first variation gives
\begin{equation}\label{eq:75}
    g=\left[\frac{\theta}{m}\left(K*g+
              \kappa\sum_k V_*(\cdot-x_k)-C_l\right)_+\right]^{1/\theta}.
\end{equation}
Indeed zero-integral bounded variations on sets where $g$ stays between positive
finite bounds give a common derivative value there. Increasing these sets
identifies a single value on the positive set. Moving a small amount to any
bounded test density on the zero set gives the complementary inequality. The
potentials are finite almost everywhere by local integrability. The same
argument applies to the one-ball problem.

Choose $c_0>0$ small and then $T_0$ large so that
\[
      \int_{B_{T_0}}\left[\frac{\theta}{m}
                       (\kappa V_*-c_0)_+\right]^{1/\theta}>M_c .
\]
This is possible since $V_*(x)\gtrsim |x|^{-a}$ at infinity and $a/\theta=d$. By
\eqref{eq:75} every $C_l$ exceeds $c_0$ for $T\ge T_0$, even without a bound on
the self-potential. In the one-ball problem every minimizer about zero is radial
nonincreasing, since rearrangement preserves diffusion, improves attraction and
strictly improves the external integral unless almost all layers are centered
balls. The strictness follows from strict radial decrease of $V_*$ and
comparison of sets of equal volume. At any radius $s>0$ the potential of such a
minimizer is at most $C M's^{-a}$. For sources at distance below $s/2$ from the
evaluation point, use the radial density bound $C M' s^{-d}$, and use mass for
the rest. Choose $T\ge T_0$ so large that for every such minimizer $K*g+\kappa
V_*<c_0/2$ on $3T/4\le|x|\le T$.

\Needspace{7\baselineskip}
\subsection{Removing the walls for all singularities}\label{sec:19.2}

For any sequence $L\to\infty$ move each ball back to zero. Each subsequential
weak limit obtained by compactness minimizes the corresponding one-ball problem.
Indeed all terms between distinct balls vanish uniformly and the minima are
bounded above by the sum of the separate minimum values plus $o(1)$. Weak lower
semicontinuity gives the reverse inequality, so each limit is a minimizer.

We justify uniform convergence of the potentials on the closed balls even when
$K$ has a nonintegrable gradient. Starting with $p=m$, suppose the densities
have a uniform $L^p$ bound. If $1/p<\delta/d$, the local potential is bounded by
H\"older, and \eqref{eq:75} bounds $g$ in $L^\infty$. Otherwise take a fixed
\[
             0<\epsilon<(1-\theta)(1-1/m)/2
\]
and apply Young's inequality to $K$ on a bounded ball with kernel exponent
$1/(\theta+\epsilon)<d/a$. It puts the local potential in $L^q$,
$1/q=1/p-(1-\theta)+\epsilon$. The other ball contributions are bounded. By
$C_l>0$ and \eqref{eq:75} we have a bound in $L^{p'}$ with
\[
             1/p'=\big(1/p-(1-\theta)+\epsilon\big)/\theta .
\]
The reciprocal decreases by at least $((1-\theta)(1-1/m)-\epsilon)/\theta>0$.
Finitely many steps give uniform boundedness. Consequently the potentials
converge uniformly along the extracted subsequence by diagonal truncation, weak
convergence and equicontinuity, with the other balls giving $o(1)$. The strict
collar inequality from the one-ball problem and $C_l>c_0$ now give $g=0$ on all
the indicated collars for every sufficiently large $L$. A violating sequence
would have the subsequence just excluded.

The extended densities are $C^1$ by \eqref{eq:75}, the collar and the local gain
in \S\ref{sec:8.1}. Their powers $m,\alpha$ have the required Sobolev
regularity, since the powers of the positive pressure are greater than one. The
pressure gradient equals the full potential gradient on each positive region.
Thus the total flux vanishes on all of space. A sphere of positive density about
any proposed radial center must lie inside a single ball by connectedness for
$d\ge2$, putting its center in that ball by convexity. Positive mass in two
separated balls is impossible for such a radial density.

\Needspace{7\baselineskip}
\subsection{The other trajectory}\label{sec:19.3}

Keep every source in exactly the same position. The negative-energy construction
for $S>1$ in \S\ref{sec:18.3} gives compact collapsing receiver data. One can
take a small-length dilation of $r f_*$ about zero, since its internal energy
before dilation is $(r^m-r^2)U(f_*)<0$. The bounded external velocities cannot
prevent the virial contradiction. In the matrix case lift each of the two scalar
trajectories by setting \emph{all} normalized receiver rows equal to that scalar
receiver. Row sums one give precisely its equation with the same external force.
The stationary vector is then nonradial in every receiving row. The diverging
peak of the other solution makes it maximal at its finite endpoint. This proves
Theorem~\ref{thm:12}.

\Needspace{7\baselineskip}
\subsection{Stationary populations with arbitrary internal coefficients}\label{sec:19.4}

A related construction works for any prescribed positive masses, sensitivities
and diffusivities of a receiver, with no row normalization. Here the number and
strengths of the source arrows are chosen to fit the receiver. The conclusion of
this construction alone is stationarity.

Let $R$ be the support radius of $f_*$ normalized to peak one. Write $V=V_*$,
$c=V(R)$ and $\varphi(t)=(\theta t_+/m)^{1/\theta}$, so $f_*=\varphi(V-c)$.
Choose $N$ independent copies of this source and put $b_i=M_i/(NM_c)$. Give each
source an arrow of strength $D_i b_i^\theta$ to row $i$. On balls $B_{2R}(x_l)$
seek $u_i=b_i h_i$. The normalized potentials there are
\[
        V(x-x_l)+\sum_{k\ne l}V(x-x_k)+
                   \sum_j\frac{\chi_{ij}b_j}{D_i b_i^\theta}K*h_j .
\]
All $h_j$ are zero outside the balls and between zero and two inside. For any
small $\epsilon>0$ first choose $N$ large and then $L$ large. The two extra
terms have combined size at most $\epsilon$, with Lipschitz constant at most
$\epsilon$ in the maximum norm of the $h_j$. Indeed the internal row sums are
$O(N^{\theta-1})$, the same-ball kernel integral is at most $\int_{B_{4R}}K$,
and for fixed $N$ all remote contributions tend uniformly to zero.

Subtract a constant from each normalized potential on each ball and apply
$\varphi$, choosing mass $M_c$ there. As in \S\ref{sec:8} the root is unique,
lies in $[c,c+\epsilon]$ and changes by at most the supremum change of the
potential. For $\epsilon$ small the output is between zero and two, is zero in a
fixed boundary collar, and has Lipschitz constant at most
$2\epsilon\operatorname{Lip}(\varphi)<1$ on the relevant bounded range. Banach's
fixed point theorem and the regularity argument after \eqref{eq:75} give a
stationary vector. Thus the internal multiplier alone cannot exclude global
solutions in the presence of such inputs. For an internally balanced
supercritical receiver \S\ref{sec:18} gives coexistence with collapse at these
same input profiles.

\Needspace{25\baselineskip}
\section{Sharp obstruction for weighted moments}\label{sec:20}

The order obstruction in \S\ref{sec:12} concerns positive comparisons between
two solutions. The following obstruction concerns a \emph{single} scalar
observable on one solution. It explains the endpoint in \eqref{eq:65}.

\Needspace{18\baselineskip}
\begin{theorem}[Initial derivatives of weighted moments]\label{thm:13}
Fix $d-1<a<d$ and positive weights $w_i$. Suppose $w_i\chi_{ij}\ne w_j\chi_{ji}$
for some pair. Let $\Phi$ be any smooth radial test, constant outside a ball,
with nonzero radial derivative somewhere. For \emph{any} prescribed positive
masses there are two sequences of bounded smooth compact radial initial vectors
converging uniformly and in $L^1$ to the same smooth vector, with a common
support bound, such that the right derivatives
\[
                         \left.\frac{d}{dt}\right|_{0+}
                       \sum_k w_k\int\Phi u_k(t)
\]
tend respectively to $+\infty$ and $-\infty$ along \emph{every} choice of
solutions. In contrast, if the weights balance the array, \eqref{eq:15} bounds
these derivatives uniformly for bounded heights and masses. If $0<a\le d-1$,
every weighted derivative here is bounded under those same bounds for fixed
$\Phi$. Thus for $a>d-1$ the existence of positive weights giving a uniform
instantaneous bound of this kind is equivalent to detailed balance.
\end{theorem}

\Needspace{7\baselineskip}
\subsection{The derivative is a derivative of solutions}\label{sec:20.1}

For the smooth initial vectors $f$ used below, $E'(f_i)\in H^1$ where
$E''(z)=z^{-\theta}$ with zero value and slope at zero. For each fixed datum on
a short bounded interval one has
\begin{equation}\label{eq:76}
       \sum_i\int_0^t\|\nabla u_i\|_2^2\,ds\le C_f t.
\end{equation}
Indeed the calculation for \eqref{eq:6}, retaining the two endpoint entropies
and not taking the supremum in time, bounds the left side times a positive
constant by $Ct+\sum_i\int(E(f_i)-E(u_i(t)))$. By convexity the difference is at
most $\sum_i\int E'(f_i)(f_i-u_i(t))$. Test the flux against these fixed $H^1$
functions. From \eqref{eq:5} at fixed length, the squared $L^2$ norm of the flux
is bounded by $C(1+\sum_i\|\nabla u_i\|_2^2)$ by height and mass.
Cauchy--Schwarz and absorption prove \eqref{eq:76}. Its constant need not be
uniform over the constructed data.

For the drift against $\nabla\Phi$, the time average of the near part at length
$l$ now costs $C_f l^\delta$ by \eqref{eq:5}. At fixed $l$ the remaining part is
continuous at zero by $L^1$ continuity and the bounded kernel. The near part for
the datum obeys the same small-length bound. Thus the derivative exists for
every solution and equals
\begin{equation}\label{eq:77}
      \sum_k w_kD_k\int f_k^m\Delta\Phi+
      \sum_{k,j}w_k\chi_{kj}\int f_k\,\nabla\Phi\cdot(\nabla K*f_j).
\end{equation}
For the balanced bound use \eqref{eq:15}. For $a<d-1$ the gradient is locally
integrable and bounded at infinity. For equality use the $L^2$ multiplier in
\eqref{eq:65}. These bounds hold on bounded solution intervals as well.

\Needspace{7\baselineskip}
\subsection{Two phases on one annulus}\label{sec:20.2}

Choose an annulus away from zero on which $\Phi'$ is strictly of one sign and a
real smooth nonzero radial function $h$ compactly supported there. Let
$S(x)=|x|$ there. Write $\delta=d-a\in(0,1)$. Uniformly on compact subannuli
containing the support,
\begin{equation}\label{eq:78}
 \begin{aligned}
 n^{\delta-1}e^{-inS(x)}\nabla K*(h e^{inS})(x)
       &\longrightarrow i c_{d,a}\,h(x)\nabla S(x),\qquad c_{d,a}>0 .
 \end{aligned}
\end{equation}
Indeed substitute $y=n(x-z)$ in the odd kernel formula and subtract the central
value. The resulting integral is
\[
 \int \nabla K(y)\big[h(x-y/n)e^{in(S(x-y/n)-S(x))}-h(x)\big]\,dy .
\]
The integrable majorant is $C|y|^{-a-1}\min(1,|y|)$, using the Lipschitz
property of $S$ also away from the annulus. For fixed $y$ convergence is uniform
on the compact subannulus. By rotation the limiting vector integral is in the
$\nabla S$ direction. With axis $e_1$, its imaginary coefficient is $a\int
y_1\sin(y_1)|y|^{-a-2}\,dy$, a positive constant times $\int_0^\infty
t^{\delta-2}\sin t\,dt$. Pair consecutive half-periods starting at zero to see
strict positivity. The real part vanishes by oddness.

Take positive multiples of one flat smooth radial bump of sufficiently large
support as the base densities, normalized to the prescribed masses. For example
the bump can be $\exp(-1/(R^2-|x|^2))$ inside $B_R$ and zero outside, positive
on the closed annulus. Perturb rows $i,j$ by $n^{-\lambda}h\cos(nS)$ and $\pm
n^{-\lambda} h\sin(nS)$, respectively, with $0<2\lambda<1-\delta$. In each
oscillation subtract its integral times a fixed smooth radial probability
supported in the open annulus. The subtracted coefficients decay faster than any
power by integration by parts in radius. The data stay nonnegative for all large
$n$ and have the regularity used in \eqref{eq:76}, since all changes occur
strictly in the positive interior.

In \eqref{eq:77} the diffusion stays bounded. The drift terms involving a base
density are bounded as well, by placing the derivative on the smooth base
density or on its product with the test gradient in the other order. The mass
corrections are negligible by \eqref{eq:78} or a direct polynomial derivative
bound. The two equal-phase terms have zero leading average. The two
opposite-phase terms give
\begin{equation}\label{eq:79}
 \pm\frac{c_{d,a}}{2}(w_i\chi_{ij}-w_j\chi_{ji})
       n^{1-\delta-2\lambda}\int h^2\Phi'(|x|)\,dx
                  +o(n^{1-\delta-2\lambda}).
\end{equation}
Here $\sin^2$ and $\cos^2$ average to $1/2$ and $\sin\cos$ to zero by radial
integration. The coefficient is nonzero, proving the theorem. All these data
have uniformly bounded diffusion and interaction energies. The argument excludes
bounds on the instantaneous drift by these quantities and a height bound alone.
A large negative initial derivative alone says nothing about
the lifespan. The extra dissipation in \eqref{eq:correct} is what
permits the integrated estimate \eqref{eq:capwork}.

\Needspace{10\baselineskip}
\section{Collapsing cores in arbitrary directed components}\label{sec:21}

The profiles in Theorem~\ref{thm:6} give one trajectory just
above the stationary threshold on each ray. Adding a distant
packet to such a solution changes the velocity immediately.
To handle an arbitrarily large excess and every continuation,
we isolate a smaller core and prove that the equation itself
keeps returning it to a class of controlled shapes.

\Needspace{12\baselineskip}
\begin{theorem}[A supercritical directed component]\label{thm:14}
Fix an irreducible stochastic $P$ in \eqref{eq:61} with arbitrary speeds $c_i>0$. For every $0<a<d$, if
\begin{equation}\label{eq:above}
 L_i>M_c\qquad\text{for every row},
\end{equation}
there exist bounded, compactly supported data with the prescribed
masses, radial about a common center, from which every maximal
solution collapses. This holds also when the block is a strongly connected
component of a larger directed graph with arbitrary additional masses and arrows
between components. No symmetry of a continuation is required. For the original
coefficients on the component, it suffices
that \emph{one} internal row normalization satisfy \eqref{eq:above}.
The data may depend on all masses and coefficients.
\end{theorem}

In particular the supercritical direction on the entire common normalized ray holds
for every irreducible stochastic matrix, with no common-speed restriction. Together
with parts 1 and 2 of Theorem~\ref{thm:9} this gives an exact all-data threshold on
that ray for arbitrary speeds near a reversible matrix. Condition \eqref{eq:above}
implies supercriticality by monotonicity in Theorem~\ref{thm:3}. The cycle in
\S\ref{sec:1} shows why the converse fails. For $a\le d-2$ use Theorem~\ref{thm:4}
with common-center radial bounded data and the uniqueness in Appendix~\ref{sec:B}.
We prove the remaining range $d-2<a<d$.

\Needspace{7\baselineskip}
\subsection{The core and its normalization}\label{sec:21.1}

A small mass excess above a common critical profile gives a negative virial of
first order in the excess. The skew error is quadratic in the differences between
rows. One must avoid losing the excess to a dispersing outer layer over many
contractions. We keep the core compact by a moving exterior estimate. Over a fixed
number of units of rescaled time we control its error by an energy estimate with no
smallness assumption on $A$. To repeat this indefinitely, we show that the error
returns below its starting allowance at some time in a fixed interval. A weighted
negative Sobolev norm of the linearized problem gives this return estimate even for
a one-way cycle. We recenter at the end of each step so that translation does not
accumulate in the estimate.

Fix $P$ throughout, write $\pi,H,A,w_i$ as in \S\ref{sec:16.3}, and write $Q$ for a
\emph{fixed} scalar optimizer centered at zero, of radius $R_*>0$. Put
\[
 I(f)=\frac12\sum_i w_i\int |x|^2 f_i,\quad I_*=I(Q\mathbf 1),\quad
 U(f)=\theta^{-1}\sum_i\pi_i\int f_i^m,\quad
 k_*=(2-m)U(Q\mathbf 1)>0 .
\]
In this section $U$ with a vector argument is the internal energy, while the
pointwise weight in \S\ref{sec:16.5} is still $\max_i v_i$. The core masses in
normalized units are $rM_c$, $r=1+e$, with $e>0$ sufficiently small. Define
\begin{equation}\label{eq:excess}
 \bar v=v/r,\qquad F_b=F(\bar v)\ge0,\qquad
       F(v)=r^2 F_b+(r^m-r^2)U(\bar v).
\end{equation}
The reversible energy in these formulas uses $H$, even though the dynamics uses
$P$. Choose fixed $R>4(R_*+1)$ and $B_0>8(1+\|Q\|_\infty)$. Write $Z(v)=\sum_i
w_i\int x v_i$ and $M_w=\sum_i w_i rM_c$. At a restart put the weighted center at
the origin, so $Z(v)=0$, and require
\begin{equation}\label{eq:restart}
 I(v)=I_*,\quad F_b\le \eta e,\quad
 \operatorname{supp}v_i\subset\overline B_R,\quad B_v\le B_0,
\end{equation}
where $\eta\in(0,1)$ will be fixed before $e$. For example take $v_i(x)=r^{1+d/2}Q(\sqrt r\,x)$.
The amplitude factor $r$ multiplies the moment by $r$, and the
mass-preserving dilation divides it by $r$. Thus $I(v)=I_*$,
$F_b=0$ and all conditions hold for small $e$. Incoming velocities in core units
will be smooth in space on the core, with norm and first spatial derivative at most
$e^2$. A smooth extension with the same bounds up to a fixed constant suffices. We
explain the separation from the remaining populations in \S\ref{sec:21.8}.

\Needspace{7\baselineskip}
\subsection{Estimates on a fixed interval}\label{sec:21.2}

Fix $S<\infty$. For the moment work up to any time $s\le S$ on which the core has
height $\le 4B_0$ and support in $\overline B_{2R}$. Denote its additional
velocities by $E_i$, and let
\[
 \mathcal B=F_b+e^2+(I-I_*)^2+|Z|^2,\qquad
 D_H=\sum_i\int|g_i^H|^2 .
\]
Constants throughout \S\ref{sec:21} can depend on $P$, including the spectral gap
of $H$, and on the fixed speeds. They do not require a neighborhood of
reversibility. In particular $H$ is irreducible and \eqref{eq:gap} holds for $\bar
v$ with some $\sigma>0$.

First, \eqref{eq:optimum} holds with the fixed $Q$ and right side $C\mathcal B$.
Indeed applying the stability estimate~\cite[Theorem~1]{CLLS} and \eqref{eq:gap} to
$\bar v$ gives an optimizer of bounded scale and center within squared power
distance $C F_b$ for small $F_b$. The compact support and mass give the required
upper and lower bounds on the $m$ integral. Bounded heights convert this to squared
$L^2$ distance, hence squared $L^1$ distance by bounded supports. The weighted
first moment of $\bar v$ is $Z/r$. Consequently the center of the common optimizer
is $O(\sqrt{F_b}+|Z|)$. Its scale relative to $Q$ differs from one by at most
$C(\sqrt{F_b}+e+|I-I_*|+|Z|)$ by the second moments. The maps of translation and
dilation of $Q^{m/2}$ are locally Lipschitz into $L^2$ since $Q^{m/2}$ is compactly
supported and Lipschitz by the pressure formula. This proves the fixed comparison.
Large $F_b$ is covered by increasing the constant. At the initial time in
\eqref{eq:restart} the constant in this comparison is independent of $S$.

In \eqref{eq:roots}, \eqref{eq:lowd}, \eqref{eq:absorb}, \eqref{eq:fluct},
\eqref{eq:skewwork} one can therefore replace $\mathcal E$ by $\mathcal B$
throughout the singular range, with the same proofs. The height can be any fixed
bound, and the support assumption replaces the tail term in \eqref{eq:roots}. For
$d-2<a\le d-1$, set $\alpha=\theta+1/2$ and
$b=1/\theta>1$ as before. Even if $\alpha<1$, the solution class
gives $v_i^\alpha\in L^2_tH^1_x$ and the chain rule applies on
positive sets, with zero gradient on the zero set. In this range
use \eqref{eq:roots} directly from the argument in \S\ref{sec:16.4}, valid for
$b>1$, and use the local $L^2$ field estimate of \S\ref{sec:16.3} on $B_{2R}$ to
obtain $\mathcal W\le C\mathcal B$. In that range drop $C_*$ and $\mathcal
D_{\mathrm{low}}$, and bound the skew work in the quadratic moment by $C\mathcal B$
on the fixed ball. In all ranges
\begin{equation}\label{eq:coarse}
 \begin{split}
 D_0&\le C(D_H+\mathcal W),\\
 F(v)'&\le -cD_H+C\mathcal W+C e^4,\\
 |I'|^2+|Z'|^2&\le C(D_H+\mathcal W+e^4).
 \end{split}
\end{equation}
The last inequality uses the actual flux and the fixed support. For the second use
the symmetric energy test in \S\ref{sec:16.7} with the actual field. Also
$C_*(v)\le C F_b$ by \eqref{eq:gap} because the ratio cutoff restricts to pairs
whose power difference squared dominates $H_*$. Combining \eqref{eq:lowd},
\eqref{eq:absorb} and \eqref{eq:coarse} gives for every $\epsilon>0$
\begin{equation}\label{eq:intfield}
 \int_0^s\mathcal W\le
 \epsilon\left(F_b(0)+\int_0^s D_H\right)+C_\epsilon\int_0^s\mathcal B.
\end{equation}
In the singular range integrate \eqref{eq:lowd}, use $C_*(s)\ge0$
and substitute the first line of \eqref{eq:coarse}. This gives
\[
 \int_0^s\mathcal D_{\mathrm{low}}
 \le C\left[F_b(0)+\int_0^s(D_H+\mathcal W+\mathcal B)\right].
\]
Here $e^4\le\mathcal B$. Taking the splitting coefficient in
\eqref{eq:absorb} small enough absorbs the resulting integrated
field term on its own left side. For $a\le d-1$ the estimate
$\mathcal W\le C\mathcal B$ already suffices. This argument does not use the sign of any skew work.

Here and below set $b_0=\eta e+e^2$. We claim
\begin{equation}\label{eq:uniform}
 \sup_{0\le t\le s}\mathcal B(t)
   +\int_0^s (D_H+D_0+\mathcal W+\mathcal D_{\mathrm{low}})\le C_S b_0 .
\end{equation}
For the proof, $|U(\bar v)-U(Q\mathbf 1)|\le C\sqrt{\mathcal B}$ by the fixed
comparison. Integrate \eqref{eq:coarse}, using \eqref{eq:excess} at the two
endpoints. The endpoint cost is $C e(\sqrt{\mathcal B(s)}+\sqrt{\mathcal B(0)})$.
Also
$(I(s)-I_*)^2+|Z(s)|^2\le C_S\int_0^s(D_H+\mathcal W+e^4)$. Add a small fixed
multiple of this last inequality so that the $D_H$ term is absorbed. Use Young's
inequality to absorb the endpoint square root into the resulting positive left
side, then \eqref{eq:intfield} with sufficiently small $\epsilon$. This gives
$\mathcal B(s)+c_S\int_0^s D_H\le C_S(b_0+\int_0^s\mathcal B)$. Gronwall,
\eqref{eq:intfield}, \eqref{eq:coarse} and \eqref{eq:lowd} give \eqref{eq:uniform}.
In particular the squared actual pressure residual, with or without the small extra
velocity, has integral $\le C_S b_0$.

The exact quadratic identity and \eqref{eq:skewwork} now yield \emph{uniformly for all shorter times}
\begin{equation}\label{eq:virial}
 \left|I(s)-I_*+a k_* e s\right|\le C_S(\eta e+e^2).
\end{equation}
In fact $I'=a F(v)+\mathcal R+\sum_i w_i\int v_i x\cdot E_i$, and
$|F(v)+k_*e|\le C(\mathcal B+e\sqrt{\mathcal B}+e^2)$. The skew term has integral
of its absolute value bounded by $C_S b_0$ by \eqref{eq:uniform}. For each
component of $Z$ the symmetric internal derivative is zero by pairing. Its skew
term is \eqref{eq:shell} with $X$ a constant coordinate vector and costs $C_S b_0$
in time integral by the identical estimate on the bounded support. Thus $|Z(s)|\le
C_S b_0$ as well. These estimates improve the preliminary squared-displacement
bound in \eqref{eq:uniform}.

\Needspace{7\baselineskip}
\subsection{Keeping the support inside a moving sphere}\label{sec:21.3}

We justify the use of the fixed ball for a full interval $[0,S]$. It suffices to
prove this for fixed $S\ge2$ as $e\to0$ with $0<\eta\le1$. The height cannot reach
$4B_0$ on such intervals for small $e$. Otherwise at the first running level,
detection with levels from $2B_0$ to $3B_0$ gives a fixed positive integral of the
squared high part, whereas \eqref{eq:uniform} and the fixed comparison give
$\sup_t\|v_i-Q\|_2^2\to0$. The initial high part vanishes. This uses the proof of
detection before replacing the squared positive part by mass. The same argument at
positive times gives $B_v\le B_0/2$ on $[1,S]$ for small $e$, choosing a cylinder
strictly shorter than one. The additional bounded smooth fields are harmless in
these tests. We next show that for some $\beta>0$ independent of $e$ and $S$ the
support is in $B_{R-\beta}$ for $1\le t\le S$, and in $B_{3R/2}$ before then.

Here is the moving cutoff argument, with the direction of motion specified since an
inward front is required. Choose a small fixed $v_0>0$ and $h_0=v_0/2<1/4$. For
$j=0,1,\ldots$ let
\[
 R_j(t)=R+h_0(1-2^{-j})-v_0\min(t,1),\quad h=R_{j+1}-R_j,
 \qquad \mu_j=\sup_{0\le t\le s}\int_{|x|>R_j(t)}\sum_i v_i .
\]
By \eqref{eq:uniform} and the support bound, $\mu_0\to0$ for fixed $S$. The part of
every field coming from $|y|\le R/2$ has radial component $\le -c_*<0$ in the whole
transition annulus $R-1\le |x|\le R+1$. Indeed every sending row retains a fixed
positive mass in $B_{R/2}$, the rows sum to one and $(x-y)\cdot x/|x|$ has a
uniform positive lower bound. Choose $v_0<c_*/4$, with $c_*$ including the speeds.
In a split of the kernel gradient at $h/8$ as in \S\ref{sec:2.1}, with cutoff
between zero and one, all other far sources with $|y|\le |x|$ have nonpositive
radial component. At $|x|\ge R_j+h/2$ the \emph{outward} part of the far field is
at most $C h^{-a-1}\mu_j$. Hence if $\mu_j\le\varepsilon 2^{-Kj}$ with $K>a+1$ and
$\varepsilon$ small, the separated velocity including the extra field is at most
$-2v_0$ radially on the transition. This uses only the mass beyond the moving
radius in the error.

Let $\mathcal O(l)$ be the space-time region $|x|>R_j(t)+l$, $0<t<s$. For suitable
finite $N$ (allowed to increase) one has
\begin{equation}\label{eq:front}
 \begin{aligned}
 \sum_i\iint_{\mathcal O(h/8)}|\nabla v_i|^2
    &\le C_S h^{-N}\mu_j,\\
 \iint_{\mathcal O(h/4)}\Big(\sum_i v_i\Big)^2
    &\le C_S h^{-N}\mu_j^{1+\sigma_0},\qquad \sigma_0=2/(d+2).
 \end{aligned}
\end{equation}
These are the exterior versions of \eqref{eq:56}--\eqref{eq:57}. To see the first,
between offsets $l_1<l_2\le h/8$ use a squared cutoff with buffer comparable to
$g=l_2-l_1$, spatial and temporal derivative bounds $C/g$, and the entropy in
\S\ref{sec:2.1}. The initial contribution is zero. The time term, even with its
unfavorable sign, costs $C_S g^{-1}\mu_j$. Split the field at $\epsilon_0 g$ and
integrate the separated part by parts. Its derivative and cutoff terms cost
$C_{S,\epsilon_0}g^{-N}\mu_j$ because both entropy primitives are bounded by a
constant times density. This also bounds the smooth external terms. The near part
costs $C(\epsilon_0 g)^{2\delta}$ times the gradient integral over $\mathcal
O(l_1)$, after absorbing a fraction of diffusion. Choose $\epsilon_0$ so small that
$C\epsilon_0^{2\delta}2^N<1$ and iterate with $l_2=(h/8)2^{-k}$, $l_1=l_2/2$. The
residual tends to zero by finiteness of the original gradients. To obtain the
second bound apply
$\int f^{2+2/d}\le C(\int f)^{2/d}\int|\nabla f|^2$
to a cutoff of each row, then interpolate in space-time with the mass integral. This also gives
$\iint_{\mathcal O(h/4)}\sum_i v_i^m\le C_S h^{-N}\mu_j^{1+\theta\sigma_0}$.

On $\mathcal O(h/2)$ the $L^2$ norm of each near field at cutoff $h/8$ is at most
$C_S h^{-N}\mu_j^{1/2+\sigma_1}$, $\sigma_1=\sigma_0\min(1,\delta)/4$. Split again
at $(h/8)\mu_j^{\sigma_0/4}$ for $\mu_j>0$, using the gradient estimate for the
inner part and the second bound of \eqref{eq:front} with the annular kernel $L^1$
cost at most the reciprocal of this smaller radius times a constant. When $\mu_j=0$
no estimate is needed.

Use an increasing radial cutoff zero through $R_j+h/2$ and one beyond $R_{j+1}$,
translating with the front. The sum of its time derivative and the separated
velocity dotted with its gradient is nonpositive on the transition. Diffusion costs
$C h^{-2}\iint_{\mathcal O(h/4)}\sum_i v_i^m$. Near drift costs $C h^{-1}$ times
the product of the two $L^2$ bounds just proved. Therefore
\[
 \mu_{j+1}\le C_S h^{-N}\mu_j^{1+\sigma_2},
       \qquad \sigma_2=\min(\theta\sigma_0,\sigma_0/2+\sigma_1)>0 .
\]
Take $K>\max(a+1,N/\sigma_2)$ and then $\varepsilon$ small. Since $\mu_0\to0$,
induction proves $\mu_j\le\varepsilon 2^{-Kj}$. After time one the limiting front
confines the support to the
closed ball of radius $R-v_0/2$. Thus the asserted open ball
works with $\beta=v_0/4$. All tests apply equally on shorter intervals.

The resulting strict height and support improvements justify continuation to $S$ so
long as the core and the exterior stay separated. For support, the short
persistence of a simultaneous vacuum in \S\ref{sec:15.1} applies in any gap where
the extra field is smooth with bounded first spatial derivative. The additional
separated terms satisfy the same bounds in its entropy and transport tests.
Equivalently, to continue just the core support, repeat the exterior iteration with
an \emph{outward} front in the available gap, translating faster than the bounded
far contribution as in \eqref{eq:58}. A fixed smooth cutoff and $L^1$ continuity
make the starting exterior mass arbitrarily small on a short interval. No
continuity of the support radius is assumed. \S\ref{sec:21.8} gives the
continuation in the full system.

\Needspace{7\baselineskip}
\subsection{The linearized equation and its boundary flux}\label{sec:21.4}

The constant in \eqref{eq:uniform} depends on $S$. To find a time
when the error is smaller than its initial allowance we need
information that survives a long observation interval. We pass
first to the linearized equation at order $\sqrt e$, then track
the remaining exterior energy at order $e$, and finally estimate
the time integral of the second variation.

We will choose $S$ large, independently of $\eta$. For fixed $\eta>0$ pass to any
sequence $e\downarrow0$ satisfying \eqref{eq:restart} with the fixed-interval
conclusions. Set
\[
 f_i^e=(v_i-Q)/\sqrt e .
\]
In what follows integrals without a time variable in a norm are spatial. After a
subsequence there are $f_i$ vanishing outside $\overline B_{R_*}$ with zero
integrals such that on the core interior
\begin{equation}\label{eq:linear}
 \partial_t f_i=c_i\operatorname{div}(Q\nabla l_i),\qquad
 l_i=m Q^{\theta-1} f_i-\sum_j P_{ij} K*f_j .
\end{equation}
They have traces $f_i^0$ satisfying
\begin{equation}\label{eq:initial}
 \sum_i\int_{B_{R_*}} Q^{\theta-1}(f_i^0)^2\le C_{\mathrm{in}}\eta,
\end{equation}
where $C_{\mathrm{in}}$ is independent of $S,\eta$. The bounds for later times may
depend on $S$. We establish the compactness and the energy convergence needed for
\eqref{eq:linear}.

The fixed comparison and bounded heights give $f_i^e$ bounded in $L^\infty_t
L^2_x$. The scaled fluxes are bounded in $L^2_{t,x}$ by \eqref{eq:uniform}. This
yields compactness against spatial tests up to the initial time and weak $L^2$
traces. The same statements apply to $(\bar v_i-Q)/\sqrt e$ with identical limits.
At time zero and each later time the squared $L^2$ norms of
$(v_i^{m/2}-Q^{m/2})/\sqrt e$ are bounded by $C\mathcal B/e$. On the interior the
weak limit is $(m/2)Q^{m/2-1} f_i$, by the bounded secant factors on compact
interior sets and strong unscaled convergence. Exhaustion proves \eqref{eq:initial}
and its bounded-time
analogue. In particular $\mathcal B(0)/e\le\eta+e$, so the
initial estimate uses only the comparison at the starting
slice and is independent of the length of the interval. On the exterior, at each
time $\int_{Q=0}v_i^m=O_S(e)$, hence $\int_{Q=0} v_i/\sqrt e=O_S(e^{1/m-1/2})$ by
bounded support. This proves exterior vanishing of the weak limits. The whole-space
integrals of $f_i^e$ equal $\sqrt e M_c$, so the limiting integrals vanish,
including initially.

We need stronger convergence in space-time. Put $Y_i^e=(v_i^\alpha-Q^\alpha)/\sqrt
e$. These functions are bounded in $L^\infty_t L^2_x\cap L^2_t H^1_x$ by
\eqref{eq:optimum}, \eqref{eq:roots}, \eqref{eq:uniform} in their fixed-profile
form, since $\alpha>m/2$. Thus $(Y_i^e)^2$ are uniformly integrable by parabolic
Sobolev. On every compact subset of the positive ball,
\[
 f_i^e-\frac{Y_i^e}{\alpha Q^{\alpha-1}}\to0\quad\text{in }L^2_{t,x}.
\]
Indeed the secant factor for the inverse is bounded there, even at $v_i=0$, and
converges in measure. Thus $f_i^e$ have uniform spatial translation continuity in
integrated $L^2$ on smaller interior sets along the sequence. Spatial mollification
there gives strong $L^2$ compactness because the time derivatives of $f_i^e$ are
bounded in $L^2H^{-1}$ by the flux estimate. More explicitly, for fixed smoothing
radius the mollified functions and their first space and time derivatives are
bounded in local space-time $L^2$, and the smoothing error tends to zero uniformly
in the limit. This yields strong interior convergence of the scaled $m/2$ powers
too.

For small $u_0>0$, on $\max(v_i,Q)\le u_0$ the squared differences of the $m/2$
powers divided by $e$ have space-time integral at most $C_S u_0^\theta$, by
\eqref{eq:roots} and \eqref{eq:uniform} applied to the square roots. On
$\max(v_i,Q)>u_0$ these squares are bounded by $C(u_0)(Y_i^e)^2$ by the power
secant ratio. Where $Q\le u_0/2$ the latter high-density portion has measure
tending to zero for fixed $u_0$. These facts give, on the whole space-time
cylinder,
\begin{equation}\label{eq:strong}
 \frac{v_i^{m/2}-Q^{m/2}}{\sqrt e}
       \longrightarrow \frac m2 Q^{m/2-1}f_i\,\mathbf 1_{B_{R_*}}
           \quad\text{strongly in }L^2,\qquad
 f_i^e\longrightarrow f_i\quad\text{strongly in }L^2.
\end{equation}
The last assertion uses the Lipschitz inverse power on bounded sets. Interpret the
right side of the first limit as zero off the positive ball. Both limits hold with
$\bar v_i$ as well.

By \eqref{eq:uniform} the fields $T f_j^e$ have bounded $L^2$ norm with weight
$\max_i v_i$. To identify the flux on compact subsets of the interior even when $T$
has positive order, use \eqref{eq:pairdiff} and the small-length split in
\eqref{eq:absorb} for $a>d-1$. The near part multiplied by $\sqrt{\max_i v_i}$ has
$L^2_{t,x}$ norm at most $C_S\ell^\delta$, after division by $\sqrt e$. The far
part for fixed $\ell$ converges strongly locally by \eqref{eq:strong}. On a compact
positive subset, differences between two such fixed far cutoffs of $T f_j$
therefore tend to zero in $L^2$ as their radii tend to zero, since the limiting
weight is bounded below there. The limit is the distributional gradient by local
integrability of $K$. It follows that $v_i T f_j^e$ converges locally to $Q T f_j$
in distributions. For $a\le d-1$ use the local $L^2$ bound directly. Subtracting
the stationary flux and dividing by $\sqrt e$ now gives interior limiting flux
\[
 c_i\left(\nabla(m Q^\theta f_i)-f_i B_Q-Q\sum_jP_{ij}T f_j\right)
                 =c_i Q\nabla l_i .
\]
The equality uses $\nabla\mathcal P(Q)=B_Q$ in the interior. By the actual squared
pressure estimate after \eqref{eq:uniform}, $\sqrt Q\,\nabla l_i\in L^2$ up to the
boundary. Indeed the fluxes are $\sqrt{v_i}$ times $L^2$-bounded scaled residuals.
Their weak limit has the same factor $\sqrt Q$ by bounded strong unscaled
convergence. It is zero outside the ball. Thus \eqref{eq:linear} holds with the
indicated flux and no additional boundary measure. Explicitly, for every
$\varphi\in C_c^\infty([0,S)\times\mathbb R^d)$ we have
\begin{equation}\label{eq:weakglobal}
 \int_0^S\!\!\int_{\mathbb R^d} f_i\,\partial_t\varphi
 +\int_{\mathbb R^d} f_i^0\,\varphi(0,\cdot)
 =c_i\int_0^S\!\!\int_{B_{R_*}} Q\nabla l_i\cdot\nabla\varphi .
\end{equation}
This identity permits test functions that meet the boundary.
It will determine the domain of the inverse operator.

\Needspace{7\baselineskip}
\subsection{Exterior transport and the first variation}\label{sec:21.5}

Strong convergence in \eqref{eq:strong} can miss energy at order
$e$. To see the issue, take a smooth radial probability density
$g$ supported on a closed annulus in $R_*<|x|<R$. For fixed
$\kappa>0$ put
\[
        u_e=(1-\kappa e/M_c)Q+\kappa e\,g .
\]
Its mass is $M_c$. Both $(u_e-Q)/\sqrt e$ and
$(u_e^{m/2}-Q^{m/2})/\sqrt e$ tend to zero in $L^2$. On the
annulus the latter squared norm is $O(e^{m-1})$. Yet with
$V=K*Q$ and boundary value $\Lambda$ as in \S\ref{sec:16.4},
the scalar first variation gives
\[
       \lim_{e\downarrow0} F_s(u_e)/e
          =\kappa\int(\Lambda-V)g>0.
\]
Indeed $\mathcal P(Q)-V=-\Lambda$ on the occupied ball and
equals $-V$ outside. Even multiplying by $r$ in each row and
resetting the moment by a dilation $1+O(e)$ only multiplies
$F_b$ by $1+O(e)$. Thus the energy comparison requires time for transport
from the exterior.

On the open exterior $|x|>R_*$ the measures $v_i\,dx\,dt/e$ have bounded total mass
by \eqref{eq:roots}, \eqref{eq:uniform}. Every weak local measure limit $\nu_i$
there satisfies
\begin{equation}\label{eq:outside}
 \partial_t\nu_i+c_i\operatorname{div}(\nu_i B_Q)=0
               \qquad (0<t<S,\ |x|>R_*).
\end{equation}
In fact $v_i^m/e\to0$ in $L^1$ there by \eqref{eq:strong}. Moreover
$\|\sqrt{\max_i v_i}\,T f_j^e\|_{L^2(\{Q=0\}\times(0,S))}\to0$.
For $a>d-1$ use again the arbitrarily small near bound from \eqref{eq:pairdiff},
then fixed-cutoff convergence and the vanishing weight. For the other powers use
the strong local field convergence on the fixed support ball. Cauchy--Schwarz with
$\int_{Q=0}v_i/e$ integrated in time proves that the excess drift vanishes when
testing \eqref{eq:outside}. The additional field costs $O(e)$ even by the total
unscaled mass bound.

On $R_*<|x|\le 2R+1$ the field $c_i B_Q$ is smooth and strictly inward, with radial
speed bounded below by a common $b_*>0$ by continuity up to the inner edge and
strictness there. Consequently $\nu_i=0$ on this exterior for $t>S_0$, for some
fixed $S_0>1$ independent of $S,\eta$. For example take $S_0>1+(2R+1)/b_*$.
Backward characteristics from any compact exterior test set move outward, beyond
$2R$ within that time. The transport identity against the backwards transported
test gives zero by the support bound. This reasoning holds for space-time measures
as well. In local flow coordinates the pullback of a measure satisfying
\eqref{eq:outside} has zero distributional time derivative, so vanishing on an
earlier open time strip propagates. Equivalently one may use the adjoint transport
test for a smooth space-time source supported after $S_0$, cutting it off outside
$2R+1$ where the measure vanishes. We never follow the velocity through the free
boundary.

On each closed interval $J_1\subset(S_0,S)$, expand
$F_b=F(\bar v)$ at $Q\mathbf 1$. The constant first variation cancels by the exact
masses. The remaining linear term is
$\sum_i\pi_i\int_{Q=0}(\Lambda-V)\bar v_i$. Its integral over $J_1$, divided by
$e$, tends to zero by \eqref{eq:outside} and the vanishing of $\Lambda-V$ at the
boundary, using the bounded exterior space-time masses just proved. More
explicitly, on an exterior strip of width $\varepsilon$
the integrated error is at most
$C_S\sup_{\mathrm{strip}}|\Lambda-V|$, which tends to zero
with $\varepsilon$. On the remaining compact exterior region
use \eqref{eq:outside}. The second-order diffusion remainder divided by $e$
converges in $L^1$ by \eqref{eq:strong}. Indeed the ratio of the power Taylor
remainder to the squared difference of $m/2$ powers is bounded on the nonnegative
quadrant, with a diagonal limit at positive values. On the exterior the squares
tend to zero. The interaction is continuous for strong $L^2$ convergence on fixed
supports since the truncated kernel is in $L^1$. Thus
\begin{equation}\label{eq:energyconv}
 \begin{gathered}
 \lim_{e\to0}\int_{J_1}\frac{F_b}{e}\,dt
   =\int_{J_1}\mathfrak f(f)\,dt,\\
 2\mathfrak f(f)=m\sum_i\pi_i\int_{B_{R_*}} Q^{\theta-1}f_i^2
                   -\sum_{ij}\pi_i H_{ij}\int f_i(K*f_j).
 \end{gathered}
\end{equation}

\Needspace{7\baselineskip}
\subsection{A weighted inverse norm independent of the observation time}\label{sec:21.6}

Let $\Omega=B_{R_*}$, $w_Q=Q^{1-\theta}$ and let $\mathcal V$ be the completion of
smooth functions on the closed ball modulo constants in the norm
\[
 \|\phi\|_{\mathcal V}^2=\int_\Omega Q|\nabla\phi|^2 .
\]
The elementary inequality needed here is
\begin{equation}\label{eq:poincare}
 \inf_{c\in\mathbb R}\int_\Omega w_Q |\phi-c|^2
              \le C\int_\Omega Q|\nabla\phi|^2 .
\end{equation}
To prove it, take $c$ equal to the mean on the ball of radius $3R_*/4$, where
ordinary Poincar\'e applies. Write $s=R_*-|x|$. Near the outer edge $Q\asymp s^b$
by the pressure formula and nonzero boundary field, so $w_Q\asymp s^{b-1}$. For
$r>3R_*/4$ and $r_0\in[R_*/2,3R_*/4]$, Cauchy--Schwarz on the radial segment in
direction $\omega$ gives
\[
 |\phi(r\omega)-\phi(r_0\omega)|^2
 \le C (R_*-r)^{1-b}
       \int_{R_*/2}^{R_*} Q(t)|\nabla\phi(t\omega)|^2t^{d-1}\,dt .
\]
Here $b>1$. Multiply by $w_Q(r)r^{d-1}$ and integrate, averaging $r_0$ on the
indicated annulus. The edge powers cancel. This proves \eqref{eq:poincare}.

Each $f_i$ with zero integral defines a functional in $\mathcal V'$ with squared
norm at most $C\int Q^{\theta-1}f_i^2$. Also $l_i\in L^2_t\mathcal V$. Indeed
$l_i\in L^2(w_Q\,dx\,dt)$ by \eqref{eq:linear}, the weighted bound on $f_i$ and the
locally integrable kernel on fixed supports. Its gradient satisfies the required
weighted bound. To check membership in the completion, truncate its values at $\pm
N$ first. For fixed $N$, cutting the truncated function off at distances $h$ to
$2h$ from the boundary costs at most $C N^2 h^{b-1}$ in squared gradient norm in
addition to the vanishing gradient integral in the boundary layer. The remaining
function is approximable by interior smoothing. Removing the value truncation is
justified by dominated convergence. This argument also identifies the
representative in weighted $L^2$ modulo constants by \eqref{eq:poincare}.

Let $\mathcal A:\mathcal V\to\mathcal V'$ be the Riesz isometry of this real
Hilbert space, defined by $\langle\mathcal A\phi,\psi\rangle=\int
Q\nabla\phi\cdot\nabla\psi$. The global identity \eqref{eq:weakglobal} gives
$(f_i)_t=-c_i\mathcal A l_i$ in $\mathcal V'$. To see this, restrict globally
smooth spatial tests to the ball, use the zero exterior limiting flux and density,
then take the completion. Thus $f_i\in H^1(0,S;\mathcal V')$ and its initial trace
there is $f_i^0$ by density. Put
\[
 \mathcal N=\frac12\sum_i\frac{\pi_i}{c_i}
                            \|f_i\|_{\mathcal V'}^2 .
\]
Differentiating the squared dual norms yields
\begin{equation}\label{eq:inverse}
 \mathcal N'=-\sum_i\pi_i\langle f_i,l_i\rangle
             =-\sum_i\pi_i\int_\Omega f_i l_i
             =-2\mathfrak f(f).
\end{equation}
In the last step the spatial pairing $\int f_i(K*f_j)$ is
symmetric in $i,j$, so replacing $\pi_iP_{ij}$ by
$\pi_iH_{ij}$ leaves the sum unchanged. The inverse speeds
in $\mathcal N$ cancel the $c_i$ in \eqref{eq:weakglobal}. No reversibility of the
directed array is needed. For radial $f_i$ the squared dual norm is precisely
$\int_0^{R_*}|\int_{B_r} f_i|^2/(|\mathbb S^{d-1}|r^{d-1}Q(r))\,dr$, as follows by
integrating $-\operatorname{div}(Q\nabla\phi)=f_i$ in balls. Formula
\eqref{eq:inverse} does not require radiality.

Here $\mathfrak f$ is nonnegative. For smooth bounded zero-mass perturbations
supported inside the positive ball this follows by expanding the nonnegative
$F(Q\mathbf 1+\epsilon f)$ to second order. Approximation in $L^2(Q^{\theta-1}dx)$
proves it for the present $f$, correcting the integral by a fixed interior bump
after truncation. The correction tends to zero by Cauchy--Schwarz, and the
interaction is continuous in this norm. From \eqref{eq:initial},
\eqref{eq:poincare}, \eqref{eq:inverse} we have
\begin{equation}\label{eq:average}
 \int_0^S\mathfrak f(f)\,dt\le C_0\eta
\end{equation}
with $C_0$ independent of $S$ and $\eta$. This is the reason for using the weighted
inverse norm in the limit. A Gronwall estimate for the original energy alone gives
a constant depending on the full interval.

\Needspace{7\baselineskip}
\subsection{A return at a smaller physical scale}\label{sec:21.7}

The two constants needed first have different origins.
The exterior travel time $S_0$ comes from \S\ref{sec:21.5}.
The bound $C_0$ in \eqref{eq:average} comes from the initial
comparison and \eqref{eq:poincare}. Neither depends on $S$ or
$\eta$. Fix $S$ large enough to choose a closed interval
$J_1\subset(S_0,S)$ of length $>4C_0+1$. Next fix $\eta>0$ so small that
\eqref{eq:virial} ensures $I(s)\le I_*-c_2 e$ on $J_1$ for some $c_2>0$ and all
sufficiently small $e$. For this fixed $\eta$, every sufficiently small $e$ admits
a time $s\in J_1$ with $F_b(s)\le\eta e/2$. Indeed a sequence for which no such
regular time exists
would give, by \eqref{eq:energyconv} and \eqref{eq:average},
\[
 \tfrac12\eta |J_1|
 \le\lim_{e\downarrow0}\int_{J_1}F_b/e\,dt
 =\int_{J_1}\mathfrak f(f)\,dt\le C_0\eta ,
\]
a contradiction. This argument is uniform in all core starts \eqref{eq:restart} and
allowed additional fields, since those were the only parameters varying along the
sequence. We may choose a regular time there.

Let $y=Z(s)/M_w$ and $\lambda=\sqrt{(I(s)-|Z(s)|^2/(2M_w))/I_*}$. By
\eqref{eq:virial} and the first moment estimate, $|y|\le C e$ and $1-C
e\le\lambda\le1-c_3 e$. Use $v^{\mathrm{new}}(x)=\lambda^d v(y+\lambda x,s)$. The
weighted center is zero, the moment is $I_*$ and the energy $F_b$ is multiplied by
$\lambda^a$. The new support radius is at most $(R-\beta+|y|)/\lambda\le R$, and
the height is at most $B_0$ by \S\ref{sec:21.3}. Thus \eqref{eq:restart} is
recovered with the same mass and error allowance.

A normalized core of physical length $\ell$ consumes physical time at most
$S\ell^{a+2}$ in one such interval. The new length is $\ell\lambda$ and the change
of physical center is $\ell y$. The sum of all center displacements is at most $C
e\ell_0/(c_3 e)=C'\ell_0$. Since $e$ is fixed throughout the iteration, the total
time is bounded by
\begin{equation}\label{eq:sum}
 \frac{S\ell_0^{a+2}}{1-(1-c_3 e)^{a+2}} .
\end{equation}
At successive restart times the physical support of the fixed positive core masses
tends to zero. Their heights must diverge. This cannot happen on a compact time
interval of a global solution.

\Needspace{7\baselineskip}
\subsection{Keeping the remaining masses outside}\label{sec:21.8}

Choose $e>0$ sufficiently small for the preceding arguments and such that
$(1+e)M_c<L_i$ in every normalized row of the block. Place the required excesses
$L_i-(1+e)M_c$, and every mass at vertices outside the block, in bounded smooth
radial bumps outside $B_{20}$. Use the change of density units on the block
throughout, so all coefficients in the full graph are fixed and finite. Place the
initial core of \eqref{eq:restart} at length $\ell_0$ with $2R\ell_0<1/2$. We
reduce $\ell_0$ below if needed.

Suppose there is any global solution, allowing arbitrary symmetry breaking. These
data do have radial maximal solutions by Theorem~\ref{thm:1}. While the inner
populations stay inside $B_1$ and all remaining populations outside $B_2$, split
the solution by a smooth cutoff transitioning in this empty annulus. The two
systems have separately conserved masses and the original local solution
regularity. Indeed the density, diffusion gradient and total flux vanish almost
everywhere on the open gap. Testing with the cutoff gives the equations on the two
sides, with the opposite side entering only through its field. Rows initially
absent from the core retain zero inner mass. The core equations are exactly
\eqref{eq:61} plus the field of the outer part. After a smooth spatial cutoff
beyond the region of each respective population, the extra velocities and their
first derivatives are bounded by a fixed $C_{\mathrm{sep}}$ by separation and mass,
independent of core height. The core fields in length units $\ell\le\ell_0$
therefore have size at most $C_{\mathrm{sep}}\ell^{a+1}$ and first derivative at
most $C_{\mathrm{sep}}\ell^{a+2}$ on $B_{2R}$, with a bounded extension of the
required type. Take $\ell_0$ small enough for the $e^2$ bounds. Choose $\ell_0$ so
small that the displacement bound and $2R\ell_0$ together are below $1/2$. The
physical images of all core balls then lie strictly inside $B_1$.

There is a time $T_0>0$ independent of $\ell_0$ on which the outer populations must
stay outside $B_4$ for as long as the separation holds. Apply the bounded-height
first-level argument of \S\ref{sec:2.2} to the outer system, using the initial
outer height and the fixed bounds on the cutoff core field. Its derivative bound
allows the additional integration by parts in the global entropy test. This gives a
uniform outer height bound on a common time interval, possibly shortened by the end
of separation. The simultaneous vacuum lemma of \S\ref{sec:15.1}, scaled from
$B_4,B_1$ to $B_{16},B_4$, applies on that interval. With an extra smooth velocity
the separated entropy costs there increase by at most $C(1+h^{-1})$ times the
buffered mass-time integral, and the comparison speed can be increased by the
velocity bound. Its initial smallness test costs an additional $C T$ by mass. Thus
the time can be fixed uniformly as asserted.

Finally reduce $\ell_0$ so \eqref{eq:sum} is less than $T_0/2$. There is no
circular assumption of an initial interval with a uniform gap time for the full
high-density system. For each individual global trajectory a positive gap interval
exists by the simultaneous vacuum lemma applied to finitely many balls in the empty
region of its initial datum. The following continuation argument works at each
finite step. Stop at the first possible loss of the coarser separation $B_1,B_2$,
of the current core support bound $2R\ell$, or of the normalized bound $4B_0$,
within the time reserved for this step. On every shorter interval the preceding
estimates give the strict improvements $B_4$ for exterior avoidance, $3R\ell/2$ for
core support, and a height strictly below $4B_0$ (one may use detection at $3B_0$).
They pass to the endpoint by strong traces. The compact set $\overline
B_3(0)\setminus B_{2R\ell}(x_{\mathrm{core}})$, where $x_{\mathrm{core}}$ is the
current center, is then contained in an open simultaneous vacuum. Cover it by
finitely many smaller balls whose fourfold dilates are in that open vacuum.
Applying \S\ref{sec:15.1} to the full solution from the endpoint preserves this
closed gap for a positive time depending on that step. The split persists there.
The outer height bound has a strict margin by shortening $T_0$ if needed, and the
core height cannot jump by detection. This excludes premature stopping. At each
step reserve the full interval before selecting the
next return. The sum of previous step durations plus this
reservation is bounded by \eqref{eq:sum}. Iteration now contradicts globality as in
\S\ref{sec:21.7}. This proves Theorem~\ref{thm:14}.

\Needspace{25\baselineskip}
\subsection{Unequal core masses}\label{sec:unequal}

The linear term in the energy under rowwise changes of amplitude
at a common optimizer depends only on the mean mass perturbation. The averaging law is $\pi$, even though the
moment uses the weights $\pi_i/c_i$.

\begin{corollary}\label{cor:unequal}
In Theorem~\ref{thm:14} let $d-2<a<d$. Fix a real vector $h$ with
$\bar h=\sum_i\pi_i h_i>0$. There is $e_h>0$ such that the same
conclusion holds whenever, for some $0<e<e_h$,
\[
                    L_i\ge (1+e h_i)M_c\qquad\text{for all }i .
\]
In particular, it suffices that $L_i\ge M_c$ for all $i$ with strict
inequality in at least one row.
\end{corollary}

\begin{proof}
Put $r_i=1+e h_i$, take core masses $r_iM_c$ and set
$\bar v_i=v_i/r_i$, $F_b=F(\bar v)$. Use the actual $v$ in the
evolution, $I$ and $Z$, with $M_w=M_c\sum_i w_i r_i$.
Use \eqref{eq:restart} as before. To realize it, take $r_i Q$ in
each row and apply the common dilation with factor
$(\sum_i w_i r_i/\sum_i w_i)^{1/2}$. The constants may depend on $h$.
No uniformity is asserted as $\bar h$ tends to zero.

On the fixed support and height range of \S\ref{sec:21.2},
passing from $v$ to $\bar v$ changes the moments by $O(e)$ and
the $m/2$ powers by $O(e)$ in $L^2$. Thus the fixed comparison
still holds with $C\mathcal B$, since it starts from
\eqref{eq:gap} for $\bar v$. For $a>d-1$ the pairwise
power differences give $C_*(v)\le C(F_b+e^2)$. In place of \eqref{eq:excess} use
\[
 F(v)=F_b-e k_*\bar h+O(e\sqrt{\mathcal B}+e^2).
\]
Indeed the coefficient of $e$ at fixed $\bar v$ is
\[
 \sum_i\pi_i h_i\left(\frac m\theta\int\bar v_i^m
              -\sum_j H_{ij}\mathcal K(\bar v_i,\bar v_j)\right).
\]
Reversibility of $H$ combines the two interaction terms.
Replacing every $\bar v_i$ by $Q$ costs $O(\sqrt{\mathcal B})$
by bounded heights, fixed supports and local integrability of $K$.
Now $\mathcal K(Q,Q)=2U(Q\mathbf1)$. The Taylor error is uniform
for $1/2\le r_i\le 2$.

The estimates \eqref{eq:coarse} concern $v$ itself, whose
equation has not changed. The new
$O(e^2)$ cost in \eqref{eq:intfield} is an initial cost, absorbed
in $b_0$. In the energy difference the constant $-e k_*\bar h$
cancels. The same Young and Gronwall estimates therefore give
\eqref{eq:uniform}, and the moment identity gives
\[
       |I(s)-I_*+a k_*\bar h\, e s|+|Z(s)|\le C_S b_0 .
\]
Every row still retains a uniformly positive inner mass, so the
inward front of \S\ref{sec:21.3} applies unchanged.

In \S\ref{sec:21.4} the integral of $f_i^e$ is now
$\sqrt e\,h_i M_c$, which tends to zero. Replacing $v_i$ by
$\bar v_i$ in either limit of \eqref{eq:strong} costs
$O_S(\sqrt e)$ in $L^2$. The exterior transport equation uses
$v_i/e$ as before, and division by $r_i$ preserves the exterior
mass bound. The limiting measure still vanishes on the open
exterior after $S_0$. Each $\bar v_i$ has exactly
mass $M_c$, so the constant first variation cancels row by row
in \eqref{eq:energyconv}. Thus the same zero-mass limit and
\eqref{eq:average} give the return window. After fixing that window,
choose $\eta$ and then $e_h$ small compared with the positive
moment drift coefficient $a k_*\bar h$. Recentering and dilation
again give $1-Ce\le\lambda\le1-ce$ and multiply $F_b$ by $\lambda^a$.
Place only the nonnegative remainders $L_i-r_i M_c$ outside,
omitting zero packets. The separation and time sum in
\S\ref{sec:21.8} prove the assertion. For the last claim take $h$
to be the coordinate vector of a row with positive excess.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Dynamics near a common optimizer}\label{sec:21.9}

For an isolated component we can track all three signs of the mass
perturbation. The estimates use the initial coordinates specified below.

\Needspace{18\baselineskip}
\begin{theorem}[Convergence and two-sided peak bounds]\label{thm:15}
Let $d-2<a<d$. Fix an isolated group \eqref{eq:61} with any
irreducible stochastic $P$ and any positive speeds. Take
$Q,I_*,R,B_0$ as in \S\ref{sec:21.1}. Suppose every row has
mass $rM_c$ and the initial vector satisfies
\[
 Z(v)=0,\quad I(v)=I_*,\quad
 \operatorname{supp}v_i\subset\overline B_R,\quad B_v\le B_0 .
\]
The rows can have distinct nonradial shapes. Write $F_b=F(v/r)$.
There exist $\eta,e_0>0$ such that every maximal solution has
the following properties.
\begin{enumerate}
\item For $r=1+e$, $0<e\le e_0$ and $F_b(0)\le\eta e$, the lifespan satisfies $T_*\asymp e^{-1}$ and
   $B_v(t)\asymp [e(T_*-t)]^{-1/\gamma}$. The core concentrates at one point.
\item For $r=1-e$, $0<e\le e_0$ and $F_b(0)\le\eta e$, the solution is global and
$B_v(t)\asymp (1+et)^{-1/\gamma}$.
\item For $r=1$ and $F(0)\le\eta e_0$, the solution is global and converges
exponentially in $L^1$ and $L^2$ to a fixed translate and common dilation of
$Q\mathbf 1$. The translate and dilation may depend on the trajectory.
\end{enumerate}
Here comparability constants are uniform in $e$ and the indicated initial shapes.
The support and height restrictions are imposed in the given coordinates. The
neighborhood in part 3 is relative to these restrictions. Parts 1 and 2 concern a
shrinking energy allowance as the masses approach the corner.
\end{theorem}

\begin{proof} Put $r=1+\sigma_e e$, $\sigma_e\in\{-1,0,1\}$ fixed for the moment.
All estimates \eqref{eq:excess}--\eqref{eq:uniform} use only $|r-1|\le e$ and
positivity of $r$ bounded away from zero. In \eqref{eq:virial} the drift term
becomes $a k_*\sigma_e e s$. This follows by Taylor expansion of
$r^m-r^2=-(2-m)\sigma_e e+O(e^2)$. \S\ref{sec:21.3}--\S\ref{sec:21.6} are
unchanged. In particular the integral of $f_i^e$ is now $\sigma_e\sqrt e M_c$,
still tending to zero. The return time $s\in J_1$ with $F_b(s)\le\eta e/2$ exists
for all three signs, using the same $S$ and reducing the tolerances over this
finite set. The recentered length multiplier satisfies
\begin{equation}\label{eq:signs}
 \begin{array}{ll}
 1-Ce\le\lambda\le1-ce,&\sigma_e=1,\\
 1+ce\le\lambda\le1+Ce,&\sigma_e=-1,\\
 |\lambda-1|\le Ce,&\sigma_e=0 .
 \end{array}
\end{equation}
The first two lines use small fixed $\eta$ after fixing $S$, and then sufficiently
small $e$. In each case the moment and center reset, $\lambda^a\le 3/2$, and the
new energy is at most $3\eta e/4$. The support and height margins still hold since
$\lambda=1+O(e)$ and the recentering translation is $O(e)$.

Start with physical length $\ell_0=1$. At every finite step the estimates hold
through the required fixed interval in normalized units. Indeed a finite maximal
endpoint strictly before the end of that interval would have bounded height by the
estimates on all shorter intervals, contradicting Theorem~\ref{thm:1}. The same
reasoning applies at its right endpoint. With $t_j$ the successive restart times
and $\ell_j$ the current physical length, we have
\begin{equation}\label{eq:steps}
 c\ell_j^{a+2}\le t_{j+1}-t_j\le S\ell_j^{a+2},\qquad
 c\ell_j^{-d}\le B_v(t)\le 4B_0\ell_j^{-d}
                        \quad(t_j\le t\le t_{j+1}).
\end{equation}
The lower bound follows from fixed positive mass inside radius $2R\ell_j$. No
inverse inequality for the free energy is used here.

For the positive sign the sum of remaining durations is comparable to
$\ell_j^{a+2}/e$ by both geometric bounds in \eqref{eq:signs}. Its finite endpoint
is exactly $T_*$ by \eqref{eq:steps}. For $t$ inside one step use the sum from the
next step as a lower bound, since successive lengths are comparable. The physical
centers have a limit, with remaining displacement $O(\ell_j)$ by the same geometric
sum applied to the increments $O(e\ell_j)$. The support bound gives concentration
there. For the negative sign the increments of $\ell_j^{a+2}$ are comparable to
$e\ell_j^{a+2}$. Sum \eqref{eq:steps} to obtain $\ell_j^{a+2}\asymp 1+et$ within
each step. This proves the first two claims. In particular the deficit exponent in
Theorem~\ref{thm:9} cannot be improved even at fixed unequal speeds for these
singularities.

In the first two cases the same $e$ is used at every
restart. At the corner $r=1$ only the energy allowance varies.
Choose successive error parameters $e_j=e_0(3/4)^j$, keeping the actual masses
unchanged. The reconstructed energy meets the next allowance. The product of the
length multipliers has a finite strictly positive limit since $\sum e_j<\infty$,
and the physical translations also converge. Both tails are $O(e_j)$, and the
physical step lengths in time are bounded above and below. By \eqref{eq:uniform}
and the fixed comparison, throughout step $j$ the normalized densities are at
distance $O(\sqrt{e_j})$ from $Q$ in $L^2$ and also in $L^1$ by fixed support.
Since $Q$ is Lipschitz with compact support and scales stay in a compact positive
range, the physical profiles converge exponentially as claimed.
\end{proof}

\Needspace{4\baselineskip}
\textbf{Separated additions and prescribed sources.} The positive sign of this
proof also gives $T_*\asymp\ell_0^{a+2}/e$ and the rate in part 1 of
Theorem~\ref{thm:15} for the inner core of \S\ref{sec:21.8}, taking $\ell_0$ as
small as there. Indeed, on any shorter interval the exterior height stays
bounded by the choice of $T_0$ in \S\ref{sec:21.8}. At each
finite step the core has bounded height up to the reserved time.
By \eqref{eq:2} the full solution cannot end before that step's
return. Thus the two geometric bounds in \eqref{eq:signs} still
give the lower and upper lifespan estimates. Only the core is asserted to
concentrate. The initial outer bumps can in fact be any bounded compactly supported
densities of the required masses lying outside $B_{20}$, by the same proof. In
particular one may first fix compact stationary sources of Theorem~\ref{thm:11},
then choose the center of the construction farther than $20$ from all their
supports. This gives the supercritical conclusion on the normalized common receiver
ray for these fixed sources, any irreducible $P$ and any speeds. Near a reversible
matrix, part 4 of Theorem~\ref{thm:9} gives the matching all-data global assertion
for $r\le1$, including distinct velocities on the rows. This additional consequence
is stated only for $d-2<a<d$.
This completes the directed assertion in Theorem~\ref{thm:11}.
Theorem~\ref{thm:12} shows why the choice of receiver data
still matters on a reducible graph.

\Needspace{10\baselineskip}
\section{Why a mass threshold requires the critical power}\label{sec:22}

We now allow a common diffusion exponent $1+q$, independent
of $a$. In place of \eqref{eq:1} consider
\begin{equation}\label{eq:general}
 \partial_t u_i=\operatorname{div}\left(D_i\nabla u_i^{1+q}
                  -u_i\sum_j\chi_{ij}Tu_j\right),
 \qquad Tf=\nabla K*f .
\end{equation}
Use the solution class of \S\ref{sec:1} with
$m=1+q$ and $\alpha=q+1/2$, retaining $\theta=a/d$ and
$\delta=d-a$. Write $\gamma_q=q+2/d$ and use $\mathcal G$
for this equation. The common-amplitude scaling below is
classical. The dependence of the normalized drift on height
will also give dynamical bounds for directed arrays.

\Needspace{18\baselineskip}
\begin{theorem}[Off-critical scaling and dynamics]\label{thm:16}
For fixed coefficients and common $q>0$, $q\ne\theta$, the
truth of $\mathcal G(tM)$ is independent of $t>0$. The same
holds with any choice of universal or existential quantifiers over
data and solutions, on restricting to bounded starts, or on imposing a finite
second moment. Thus there is no finite positive transition on
a mass ray.

For $0<q<1$ we have the following additional assertions.
\begin{enumerate}
\item If $q>\theta$, maximal solutions exist for all integrable
data and every such solution is global. For fixed mass ceilings,
$B(t)\le C(1+t^{-1/\gamma_q})$.
\item If $q<\theta$, for any directed coefficients and fixed mass
ceilings, every maximal solution from bounded data of sufficiently
small height is global, with
$B(t)\le C\min(B(0),t^{-1/\gamma_q})$.
For each $0<a<d$, $0<q<\theta$ and each prescribed positive
mass ray with $n\ge3$ species, there is a fixed one-way cycle
admitting both
a collapsing solution and global solutions at \emph{every} mass
factor on that ray. Both experiments can use smooth compactly
supported data related by a single mass-preserving spatial dilation.
\end{enumerate}
\end{theorem}

For $q\ge1$ the assertion is covariance of the specified class.
The existence argument below uses $q<1$. In the second alternative
the coefficients of the example are fitted to the ray. The
small-height assertion holds for arbitrary coefficients.

\Needspace{7\baselineskip}
\subsection{Scaling at fixed coefficients}\label{sec:22.1}

Under $u_i(x,t)\mapsto A u_i(\lambda x,\tau t)$ the two terms on the right relative
to the common amplitude acquire factors $A^q\lambda^2$ and $A\lambda^{a+2-d}$. Take
\begin{equation}\label{eq:amplitude}
 \lambda=A^{(1-q)/(d-a)},\qquad
 \tau=A^q\lambda^2,\qquad
 \widetilde M_i=A^{(dq-a)/(d-a)} M_i .
\end{equation}
The transformation is invertible and sends maximal lifespans to lifespans divided
by $\tau$. It preserves the specified classes and scales all masses by the same
arbitrary positive factor when $dq\ne a$. This also applies to $q=1$ with
$\lambda=1$. The unique exponent where this argument leaves the mass unchanged is
$q=\theta$. This proves the first assertion independently of the existence theory.

\Needspace{7\baselineskip}
\subsection{Uniform estimates at a fixed height}\label{sec:22.2}

We record why the bounded-data theory used below is valid for $0<q<1$ and arbitrary
$0<a<d$. At a height $H$ the mass-preserving change of variables is
\[
 f_i(y,s)=H^{-1}u_i(x_0+H^{-1/d}y,t_0+H^{-\gamma_q}s).
\]
It replaces $\chi$ by $H^{\theta-q}\chi$. Estimates on fixed bounded heights and
time lengths below are uniform for bounded interaction coefficients, fixed positive
diffusivities and bounded masses. They do not require $\theta=q$.

To see which exponents enter the estimates, repeat the argument of
\S\ref{sec:2.1}--\S\ref{sec:2.3}. Put $\delta=d-a$. The odd near part at distance
$\ell$ of $Tf$ satisfies
$\|N_\ell f\|_{L^2(B_r)}\le C\ell^\delta\|\nabla f\|_{L^2(B_{r+\ell})}$ by
subtracting $f(x)$ and integrating translation differences. Use a smooth even
cutoff. The far field and its divergence are bounded by $C M\ell^{-a-1}$ and $C
M\ell^{-a-2}$ respectively. At height one the far field is also bounded by
$C_\kappa\ell^{-1+\kappa}$ for $0<\kappa<\min(1,\delta)$ and $0<\ell\le1$. These
estimates include the kernels $(|x|^2+\epsilon^2)^{-a/2}$ uniformly.

Use diffusion $(z+\epsilon')^{1+q}-(\epsilon')^{1+q}$ and the entropy with second
derivative $(z+h)^{-q}$ and zero value and slope at zero. In the near mixed term
the cost after absorbing part of diffusion has weight at most $C z^{2-2q}$, bounded
at bounded heights. In the far term integrate by parts with primitive
$zE'(z)-E(z)\le C z^{2-q}\le C_B z$. Let $h\downarrow0$, sum, then choose $\ell$
small to absorb $C_B\ell^{2\delta}\sum\iint|\nabla u_j|^2$. The pressure test with
second derivative $(1+q)z^q/(z+h)$ costs $C\iint u_i |\sum_j\chi_{ij}Tu_j|^2$,
bounded by the same splitting. This gives on intervals of length $S$ and fixed
height bound
\begin{equation}\label{eq:qflux}
 \sum_i\iint\left(|\nabla u_i|^2+|\nabla u_i^{q+1/2}|^2+
 u_i\big|\textstyle\sum_j\chi_{ij}Tu_j\big|^2+|J_i|^2\right)
 \le C(1+S),
\end{equation}
where $J_i$ denotes the total flux inside the divergence, also for regularizations
with $0\le\epsilon'\le1$. Time testing follows by convex regularization and the
$H^1,H^{-1}$ chain rule \eqref{eq:7}. All powers in the entropy calculation come
from $q$, and the small factor in the field from $\delta$.

At height at most one, on backward parabolic cylinders of radius $r\le1/4$ in a
unit time interval, clipped at the initial time, the same entropy with a squared
cutoff gives
\[
 G(r)\le Cr^d+Cr^{2\delta}G(4r),\qquad
 G(r)=\sum_i\iint_{Q_r}|\nabla u_i|^2 .
\]
Indeed the time and squared spatial cutoff costs are $O(r^d)$, the initial term is
$O(r^d)$, and the local drift cost is at most a constant times its squared field
integral. Use $\ell=r$ and the height-one far estimate above. Iteration from
\eqref{eq:qflux} gives $G(r)\le Cr^d$ and the squared field integral is at most
$Cr^{d+2\kappa}$. Testing by positive parts above $k_j=3/4-2^{-j\kappa/2}/4$ uses
diffusion bounded below on the positive part. For $r_j=2^{-j}r_0$ and
$A_j=r_j^{-d-2}\iint_{Q_{r_j}}(u_i-k_j)_+^2$ the cutoff energy bound is
$Cr_j^d(A_j+r_j^{2\kappa})$. Parabolic Sobolev and the measure bound from
$k_{j+1}-k_j$ give
\[
 A_{j+1}\le C(A_j+r_j^{2\kappa})\,2^{j\kappa\beta} A_j^\beta,
 \qquad\beta=2/(d+2).
\]
For small $\eta$ and $r_0^{2\kappa}\le\eta$, $A_0\le\eta$ propagates $A_j\le\eta
2^{-2\kappa j}$. Hence a Lebesgue point of height $>3/4$ detects a fixed positive
space-time mass in $Q_{r_0}$ if there is no initial intersection or the initial
bound is at most $1/2$. This argument works with any fixed positive gap and upper
bound. In particular on bounded solution intervals the running supremum is
continuous. An upward jump immediately after a trace is excluded by the gap test on
a time interval of vanishing length, since the space-time mass of such an interval
tends to zero. Lower semicontinuity of the height follows from $L^1$ continuity and
excludes a left jump of the running supremum.

For clarity, the construction behind these estimates is as in \S\ref{sec:2.3}. For
fixed positive regularizations restrict the initial data to balls, clip source and
mobility to $[0,N]$ and clip the argument of the diffusion coefficient likewise.
Project in Neumann modes with zero total boundary flux. Uniform ellipticity and
bounded clipped field give the $L^2H^1$ bound and the Neumann projection contracts
$H^1$, giving the dual time bound. Local Lipschitz continuity of the
finite-dimensional vector field and these bounds give the Galerkin limit by
compactness. The negative-part and constant tests give positivity and mass
conservation. The outward normal derivative of the regularized potential is
nonpositive on the sphere. Its Laplacian is bounded in terms of mass and
regularization alone. Thus the test above $\max(1,B(0))\exp(C_\epsilon t)$ bounds
the density there, using the clipped drift primitive bounded by
$Y(z-Y)_++(z-Y)_+^2/2$ at level $Y$. Remove the clips on each finite interval.
Exterior cutoffs give tightness as balls expand, using mass and bounded regularized
velocities. At fixed initial height, a first running height $4\max(1,B(0))$ cannot
occur too soon by the preceding detection argument at that fixed height. This
supplies a common local interval as the two regularizations vanish. On it
\eqref{eq:qflux} gives tightness by testing at infinity and Cauchy--Schwarz, and
local strong $L^2$ compactness by the flux bound. The near, intermediate and far
field pieces pass by the $\ell^\delta$ estimate, local convergence, and the mass
bound. Strong traces follow from \eqref{eq:7} applied in the Hilbert triple for
$L^2$ and tightness for $L^1$. The same argument gives a terminal trace and restart
whenever the height stays bounded. Unions along chains of extensions satisfy the
same bounded-interval conditions, so maximal extensions exist. The fixed-height
time bound applies to any trajectory starting at such a trace. Thus at a finite
maximal time the peak tends to infinity, even without uniqueness.

One consequence used twice below is the following compactness fact. Suppose the
normalized coefficients tend to zero on a sequence of backwards intervals of
lengths tending to infinity, with unit height bound and a height $>3/4$ detected
near the right endpoint. Translate to those points. By \eqref{eq:qflux}, local
compactness and the field splitting, a subsequence gives a nonzero bounded ancient
solution of independent porous medium equations with at most the indicated masses.
It is nonzero by detection. For the limit, cutoffs with gradient $O(R^{-1})$ and
finite space-time $L^1$ drift flux on each finite interval, together with the
$O(R^{-2})$ diffusion cutoff, give conservation of the limiting masses, then
tightness on that interval. This argument does not require tightness of the
approximating sequence. Such an ancient solution is impossible. For each pure
diffuser $Y=\int u^2$ satisfies $Y'=-c\int|\nabla u^{1+q/2}|^2$ with $c>0$. If $Y$
were positive at one time it would be bounded below throughout the past. By
interpolation with mass this also bounds $\|u^{1+q/2}\|_2$ below, while its $L^1$
norm is bounded above. Nash's inequality then gives a fixed strictly negative upper
bound on $Y'$ throughout the past, contradicting boundedness.

\Needspace{7\baselineskip}
\subsection{The two off-critical regimes}\label{sec:22.3}

First suppose $q>\theta$. If the asserted estimate fails on bounded-data solution
intervals, there are times $t$ for which both $B(t)\to\infty$ and $t
B(t)^{\gamma_q}\to\infty$. On $[t/2,t]$ choose a near maximum $s$ of
$(s-t/2)^{1/\gamma_q} B(s)$, within a factor $9/10$ of the supremum. Normalize by
$H=5 B(s)/4$ on a sufficiently small fixed last fraction of $[t/2,s]$. The bound is
one there since $(10/9)(1-\varepsilon)^{-1/\gamma_q}<5/4$ for small $\varepsilon$.
The normalized length tends to infinity and $H\to\infty$. Strong traces provide
points above $3/4$ within the last unit. The new coefficients tend to zero,
contradicting \S\ref{sec:22.2}. This proves the estimate and continuation.

Here are details for integrable starts in this regime. Approximate by bounded
truncations. On $[h,2h]$, $h\le1$, scale length by $r=h^{1/(dq+2)}$, density by
$r^d$ and time by $h^{-1}$. The rescaled heights and coefficients $r^{dq-a}\chi$
are bounded. Returning \eqref{eq:qflux} to physical variables gives
$\int_h^{2h}\int u_i^{1+q}\le Cr^2$ and $\int_h^{2h}\int
u_i|\sum_j\chi_{ij}Tu_j|\le Cr$. Dyadic summation gives tightness down to zero and
distributional traces, and the positive-time intervals pass as in \eqref{eq:qflux}.
For strong traces the physical near field satisfies
\[
 \int_h^{2h}\|N_1u_j\|_2^2\,dt\le C(r^{d+dq-2a}+r^{dq+2})(1+|\log r|).
\]
Indeed $N_r$ costs $Cr^{2(d-a)}r^{dq-d}$ by scaling the gradient in
\eqref{eq:qflux}. For the annulus use mass and the squared kernel integral from
$r/2$ to $1$, times $r^{dq+2}$. Both powers are positive since $dq>a$. For convex
$E$ with zero value and slope at zero and $0\le E''(z)\le C_E(1+z)^{-3}$, the
entropy test costs at most $C\iint E''(u_i)u_i^{2-q}|\sum_j\chi_{ij}Tu_j|^2$. Its
weight is bounded and at most $C_E u_i$. The above sum and the mass bound for the
far field yield
$\int E(u_i(t))\le\int E(u_i^0)+o_E(1)$, by lower semicontinuity at fixed times.
Smooth approximations of $(z-K)_+$ with slope one above $K+1$ give uniform
integrability along sequences tending to zero by first fixing $K$ and then
increasing it. Tightness gives weak $L^1$ convergence. Subtract the tangent at the
datum for $E''(z)=(1+z)^{-3}$. The integrated nonnegative remainder tends to zero,
implying convergence in measure locally by truncation, hence strong $L^1$
convergence. This supplies solutions. On any other solution apply the bounded-start
estimate from positive times and send the restart time to zero.

Suppose next that $q<\theta$. We claim there exist $b>0,C<\infty$ such that if
$B(0)\le b$, no bounded solution interval reaches a running height above $C B(0)$.
Otherwise take $B(0)\le 1/k^2$ with amplification greater than $k$ and stop at the
first running level $H=kB(0)$. Normalize there. Heights are at most one and initial
heights tend to zero. If the normalized lengths become arbitrarily long we
contradict the ancient-solution argument. On bounded lengths use the entropy in
\eqref{eq:qflux} with $\ell=1$. Absorb the near cost, whose coefficient is
$O(H^{2(\theta-q)})$, and integrate by parts in the far field. Its bounded
divergence gives
\[
 \sup_{0\le s\le S}\sum_i\int f_i^{2-q}(s)
 \le \exp(C H^{\theta-q} S) \sum_i\int f_i^{2-q}(0).
\]
By mass and the initial bound $1/k$, the initial entropy is
$O(k^{q-1})$. For bounded $S$ the exponential factor tends to one.
The resulting vanishing space-time integral of $f_i^{2-q}$ on
the detection cylinder contradicts its positive mass by H\"older. By continuation
the claimed bound gives globality. If no possibly smaller $b$ gives the decay
bound, take $B(0)\to0$ and $t B(t)^{\gamma_q}\to\infty$. Use the near maxima above.
Now $H\to0$ by the amplification bound and the same ancient-solution contradiction
applies.

\Needspace{7\baselineskip}
\subsection{Two dilations of the same data on a one-way cycle}\label{sec:22.4}

For the unit scalar equation let $f$ be a nonzero smooth compactly supported
nonnegative function of any prescribed mass. Write
\[
 U(f)=q^{-1}\int f^{1+q},\qquad W(f)=\tfrac12\int f(K*f),\qquad F=U-W .
\]
At $f_\lambda(x)=\lambda^d f(\lambda x)$ the energies scale as $\lambda^{dq}U$ and
$\lambda^a W$. For $q<\theta$ take $\lambda$ large enough that $F(f_\lambda)<0$.
Every maximal scalar solution from this datum collapses. Indeed $F$ decreases by the
pressure test and the even-kernel energy identity, and for $I=\frac12\int |x|^2 u$,
\[
 I'=dq\, U-aW=aF-(a-dq)U\le a F(f_\lambda)<0 .
\]
For the energy identity clip the pressure at small positive density as in
\eqref{eq:14}. Its gradient times $\sqrt u$ converges in $L^2$ by \eqref{eq:qflux},
and the smoothed even kernel can be removed by the near-field bound and mass. For
the moment use smooth capped quadratics tending to $|x|^2/2$ with uniformly bounded
Hessians. Pairing the two orders in the drift gives the integrable majorant $C
u(x)u(y)K(x-y)$ on each bounded interval. Fatou first gives finite moments there,
then dominated convergence gives the identity. Nonnegativity of $I$ bounds the
lifespan. Small $\lambda$ gives the global alternative by \S\ref{sec:22.3}, with
the same mass.

Take any irreducible stochastic $P$ failing detailed balance, any $b_i>0$, and fix
\[
 D_i=b_i^{-q},\qquad \chi_{ij}=P_{ij}/b_j .
\]
Then $u_i=b_i u$ solves \eqref{eq:general} for every unit scalar solution. Indeed
$w_i\chi_{ij}=w_j\chi_{ji}$ would imply
$(w_i b_i)P_{ij}=(w_j b_j)P_{ji}$. Take $P_{i,i+1}=1$ cyclically, with every other entry zero.
Three species suffice, with $P_{12}=P_{23}=P_{31}=1$. For every $M>0$ the two
dilations above have masses $M b_i$ on this same system. The collapsing
synchronized solution cannot extend even in the full class, by divergence of its
peak. The diffuse experiment gives globality even for nonsynchronized perturbations
that retain the small bound. The examples use two distinct initial scales. This
proves Theorem~\ref{thm:16}.

\Needspace{5\baselineskip}
\textbf{Scope of the conclusion.} This cycle uses the even Riesz
kernel and nonnegative sensitivities. For the critical power, the
same change of scale preserves mass and cannot change a finite
lifespan into an infinite one. The general directed problem above
the Newtonian power concerns unrestricted shapes at the critical
power. Neither the local result of Theorem~\ref{thm:15} nor the
coexistence graph of Theorem~\ref{thm:12} decides whether an
isolated supercritical nonreversible component can have a global
trajectory with changing shape.

\appendix
\Needspace{7\baselineskip}
\section{The scalar weak free-energy class}\label{sec:A}

For one species take unit coefficients. The reduced assumptions on each bounded
interval are nonnegativity, bounded space-time density, $C_tL^1$ with the
prescribed mass, the symmetrized distribution
\begin{equation*}\tag{A1}\label{eq:A1}
 \langle A_f,Z\rangle=\tfrac12\iint f(x)f(y)\nabla K(x-y)\cdot(Z(x)-Z(y)),
\end{equation*}
and $u_t=\Delta u^m-\operatorname{div} A_u=\operatorname{div}(\sqrt u\,h)$ with
$h\in L^2_{t,x}$ and
$F(u(t))+\int_s^t\|h\|_2^2\le F(u(s))$. For rough initial data impose these
conditions on compact positive-time intervals. No moment is imposed. To verify
that \S\ref{sec:2} covers this formulation we first recover the scalar diffusion
gradient and then test for a derivative of the density itself. Disintegrate in
time using a countable dense family of spatial tests.

\Needspace{7\baselineskip}
\subsection{A gain of differentiability}\label{sec:A.1}

Fix a bounded nonnegative $f$ of finite mass, $B=\max(1,\|f\|_\infty)$, $w=f^m$.
Suppose
\begin{equation*}\tag{A2}\label{eq:A2}
 \Delta w=\operatorname{div}(A_f+\sqrt f\,h),\qquad h\in L^2.
\end{equation*}
Then $w\in H^1$, with norm at most $C_{B,M}(1+\|h\|_2)$. Constants throughout
may depend on $a,d$. We prove this first without differentiating $f$.

Choose smooth Fourier projections $P_j$ to dyadic annuli $|\xi|\asymp2^j$,
$j\ge0$, with bounded overlap and a low-frequency piece. For $0\le s\le1$, if
$w\in H^s$ then
\begin{equation*}\tag{A3}\label{eq:A3}
 \|f^2\|_{H^s}\le C_B\|w\|_{H^s},\qquad
 \|(f(\cdot-z)-f)^2\|_2\le C_B |z|^s\|w\|_{H^s}.
\end{equation*}
Indeed $w\mapsto w^{2/m}$ is Lipschitz on the bounded range, and the squared
difference of two nonnegative numbers is at most the absolute difference of
their squares. Use the fractional difference norm and the $L^2$ translation
estimate, with the usual endpoint interpretations.

Restrict $\nabla K$ to $r/2<|z|\le r$ for dyadic $r\le1$, calling the odd kernel
$L_r$. Its $L^1$ norm is at most $Cr^{\delta-1}$. The corresponding piece of
$A_f$ is
\[
 f(L_r*f)=\tfrac12 L_r*f^2-
      \tfrac12\int L_r(z)(f(x)-f(x-z))^2\,dz .
\]
For the first term oddness gives multiplier bound $Cr^{\delta-1}\min(1,2^j r)$
on the $j$-th annulus. For the second, pair with $P_j^*X$ and exchange $x,x-z$
to place a difference on the test. Its $L^2$ norm is at most $C\min(1,2^j
r)\|X\|_2$. Consequently
\[
 \|P_j[f(L_r*f)]\|_2
 \le C_B r^{\delta-1}\min(1,2^j r)(2^{-js}+r^s)\|w\|_{H^s}.
\]
These pieces sum to \eqref{eq:A1} at short distances by the Lipschitz difference
on a smooth test. The part beyond one is bounded in $L^2$ by $CM\|f\|_2$.
Summing separately below and above $2^{-j}$ gives
\[
 \|P_j A_f\|_2\le C_{B,M}(1+j)
       \big(1+2^{j(1-\delta-s)}\big)(1+\|w\|_{H^s}).
\]
Equation \eqref{eq:A2} bounds $\|P_j w\|_2$ by $C2^{-j}$ times this estimate
plus $C2^{-j}\sqrt B\|h\|_2$. Thus one gains every $s'<\min(1,s+\delta)$ in the
sense $w\in H^{s'}$, with linear bounds in $1+\|w\|_{H^s}+\|h\|_2$ on the right.
Starting from $L^2$, finitely many choices reach $s>1-\delta$, $s<1$.

At this point $A_f$ itself is in $L^2$, even in the range $\delta\le1$. Indeed
in the near integral subtract $f(x)$ from $f(x-z)$ by oddness and use
\[
 x_1|x_1-x_2|\le C_B|x_1^m-x_2^m|,\qquad 0\le x_1,x_2\le B.
\]
The sum is bounded by a constant times $\sum_{r\le1}r^{s+\delta-1}\|w\|_{H^s}$
over dyadic $r$. Fourier projection onto gradients in \eqref{eq:A2} now proves
the $H^1$ assertion. The starting norms were bounded by mass and $B$.

\Needspace{7\baselineskip}
\subsection{Obtaining the unweighted derivative}\label{sec:A.2}

We have $u^m\in L^2_tH^1_x$ and can use \eqref{eq:7} of this proof on the curve.
Take the entropy $E_\ell(0)=E_\ell'(0)=0$,
\[
 E_\ell''(z)=\frac{z^\theta}{(z+\ell)^{2\theta}},\qquad
 G_\ell(z)=\int_0^z (s/(s+\ell))^\theta\,ds .
\]
For fixed $\ell>0$ both $E_\ell'$ and $G_\ell$ are Lipschitz functions of $z^m$.
The entropy is bounded by $Cz^{2-\theta}$. The tested diffusion is $m\int|\nabla
G_\ell(u)|^2$. The drift is paired as $A_u/(u+\ell)^\theta$ against $\nabla
G_\ell(u)$. For $x,y\in[0,B]$,
\[
 \frac{x}{(x+\ell)^\theta}|x-y|
           \le C B^{1-\theta}|G_\ell(x)-G_\ell(y)|.
\]
Use the upper half of the integration interval and monotonicity of
$x/(x+\ell)^\theta$. Thus the near part of this divided force in $L^2$ costs at
most $C B^{1-\theta}l^\delta\|\nabla G_\ell(u)\|_2$ by oddness and translation.
For $\theta\le1/2$ the far part costs at most $C
Ml^{-a-1}\|u/(u+\ell)^\theta\|_2$, bounded uniformly in $\ell$ by mass and
height at fixed $l$. When $\theta>1/2$, $2(a+1)>d$ so the kernel gradient
outside $l$ belongs to $L^2$ and convolution with the mass gives an $L^2$ bound,
multiplied only by $B^{1-\theta}$. These estimates apply first to annular
cutoffs and pass by the $L^2$ convergence just proved for $A_u$ at each fixed
$\ell$. Choose $l$ small, absorb by Young's inequality, and pass
$\ell\downarrow0$. Since $G_\ell(u)\to u$ in $L^2$, we get $\nabla u\in
L^2_{t,x}$. Now \eqref{eq:5} identifies $A_u=u\nabla V_u$ by smooth-kernel
approximation, and the pressure test of \S\ref{sec:2.1} gives $u^\alpha\in
L^2_tH^1_x$.

For precision, the originally supplied $h$ agrees almost everywhere with the
canonical $g$ of \S\ref{sec:3}. Indeed $g-h$ is orthogonal to $\sqrt u\,\nabla
C_c^\infty$ on almost every slice. The field $g$ belongs to its closure by
clipping the pressure, smoothing the potential as in \eqref{eq:5}, then using
far cutoffs and mass. Thus $\|g\|_2\le\|h\|_2$, and \eqref{eq:14} together with
the original inequality forces equality on almost every slice. Orthogonality
eliminates the difference. The converse follows directly from \eqref{eq:14} and
the paired formula. This preserves the scalar solution quantifier.

\Needspace{7\baselineskip}
\section{\texorpdfstring{Radial data and uniqueness for $0<a\le d-2$}{Radial data and uniqueness up to the Newtonian power}}\label{sec:B}

We justify the stronger reading of the radial assertion of Theorem~\ref{thm:4}
for \emph{all bounded radial data}. In fact bounded trajectories are unique in
this range, and for $a<d-2$ uniqueness holds also through an arbitrary $L^1$
trace. We use finite displacement between two equal-mass distributions, with
neither individual second moment required.

Write the equation as a continuity equation with velocity $v_i=-J_i/u_i$ on the
positive set and zero elsewhere. Its $L^2(u_i dx)$ norm is square integrable in
time on bounded solution intervals by \S\ref{sec:2}. For a rough trace on
$[h,2h]$ it has squared time integral $\le C h^{-a/(a+2)}$ by scaling
\eqref{eq:5}--\eqref{eq:6} and the pressure estimate using \eqref{eq:11}. Thus
its time integral in norm from zero to $t$ is $O(t^{1/(a+2)})$ by dyadic
summation. The superposition principle for the continuity
equation~\cite[Theorem~7.4]{AT} applies to the narrowly continuous,
mass-normalized solutions with integrable velocities. Use path measures of the
original masses. Their increments in path-space $L^2$ are bounded by this
integrated norm by Minkowski's inequality.

For two solutions $u,\bar u$ starting at the same data let $Y$ be the sum over
species of minimal integrals of $|x-y|^2$ over couplings $\pi_i$ of their time
slices. Coupling paths at the initial point gives $Y(t)\le C t^{2/(a+2)}$ near
zero. Optimal plans exist by tightness and lower semicontinuity. The triangle
inequality by gluing implies absolute continuity of the individual square roots
of the costs. At almost every time,
\[
                  Y'/2\le\sum_i\int (x-y)\cdot(v_i(x)-\bar v_i(y))\,d\pi_i .
\]
Indeed glue the two fixed path measures conditionally on an optimal pairing at
this time and evaluate at the next time. Difference quotients of path increments
converge in the respective $L^2$ spaces at almost every time by Bochner
differentiation of the path velocities. Their errors are independent of the
gluing by the marginal property.

For clarity the pressure terms in this upper bound sum to a nonpositive
quantity. Suppress the species. Finite-cost optimality implies cyclic
monotonicity of the support by the finite cycle exchange argument on bounded
neighborhoods (a strict improvement persists on neighborhoods, and equal small
masses there could be cycled by products of their marginals). Thus the coupling
lies in a convex subgradient, by Rockafellar's theorem. Absolute continuity of
both marginals gives inverse maps $T=\nabla\psi$ and $S=\nabla\psi^*$ almost
everywhere for the corresponding measures, and the Alexandrov Jacobian identity
$\det DT=u/\bar u(T)$ holds $u$-almost everywhere by McCann~\cite[Theorem~4.4
and Remark~4.5, equation~(32)]{McC}. In particular,
\[
              \int (T-x)\cdot\nabla u^m
                    \le d\int u^m\big(1-(u/\bar u(T))^{1/d}\big).
\]
To justify integration by parts first localize by a nonnegative smooth cutoff,
and replace $\psi$ by $\sup_{|y|\le N}(x\cdot y-\psi^*(y))$ for large $N$. Its
gradient is bounded by $N$ and agrees with $T$ locally at interior
differentiability points where $|T|<N$, by local boundedness and upper
semicontinuity of the convex subgradient there. Smooth this Lipschitz convex
function. Fatou for its nonnegative Laplacian and the almost-everywhere limit of
mollified Hessian measures bound the integral by the absolutely continuous
trace, which dominates $d(\det DT)^{1/d}$ on the agreement set. Let $N\to\infty$
on the fixed compact set. Truncated gradients are bounded by $|T|$ on the
positive set, and $\nabla u^m$ vanishes on vacuum. Weighted Cauchy--Schwarz
applies since $\nabla u^m/\sqrt u\in L^2$ and $T-x\in L^2(u)$. Finally the far
cutoff error tends to zero by $\int u^m |T-x|<\infty$. The analogous bound with
$S,\bar u$ gives the total upper integrand divided by $d$ against the coupling
as
\[
               u^\theta(1-z)+\bar u^\theta(1-z^{-1})\le0,\qquad
                     z=(u/\bar u)^{1/d},
\]
since $z^a(1-z)+1-z^{-1}=(1-z)(z^a-z^{-1})$. This proves the pressure sign with
the positive $D_i$ included.

For $a<d-2$ use
\[
 |\nabla K(z)-\nabla K(\bar z)|\le C |z-\bar z|
                  (|z|^{-a-2}+|\bar z|^{-a-2}).
\]
It follows by the derivative bound at comparable close points and the direct
estimate otherwise. Pair $\pi_i$ independently with $\pi_j$ and use $2AB\le
A^2+B^2$ on the displacements of the two vertices. Integrating either singular
factor in either of its variables costs $C_M B_*^\gamma$ by splitting at
$B_*^{-1/d}$, where $B_*=\max(B,\bar B)$. Thus $Y'\le C B_*^\gamma Y$. By
\eqref{eq:2} this coefficient is $o(1/t)$. Integrate from $h$ to a small fixed
time with coefficient bounded by $\epsilon/t$, $\epsilon<2/(a+2)$, and use
$Y(h)=O(h^{2/(a+2)})$. Let $h\downarrow0$ to get uniqueness.

At $a=d-2$ on bounded intervals truncate the gradient smoothly inside radius
$2l$, $0<l<1/2$. The same two-point estimate with $(l+|z|)^{-d}$ in place of the
singular factor costs $C(1+|\log l|)$ after integration. The discarded field has
uniform norm $\le C l$ by bounded density. Hence $Y'\le C(1+|\log l|)Y+C l\sqrt
Y$. Use a countable dense set of $l$ and then $l=\sqrt Y$ for $0<Y<1/4$. The
divergent Osgood integral at zero implies uniqueness. Rotations of a bounded
solution from common-center radial data are therefore the same solution. This
proves the stronger radial assertion without adding a moment assumption.

\Needspace{11\baselineskip}
\section*{Scope of the arithmetic checks}
\addcontentsline{toc}{section}{Scope of the arithmetic checks}
The companion script uses exact arithmetic for finite examples
of the interval and two-ball inequalities, entropy and cutoff
identities, mass splits, moment cancellations and scaling powers.
It compares polynomial coefficients for the two positive-pressure
branches of \eqref{eq:primitive} at selected rational exponents.
It also tests finite weighted-chain and cycle analogues of
\eqref{eq:inverse}, including the dependence on the inverse speeds,
and the algebra of recentering. The analytic arguments establish
the continuum estimates, compactness, exterior transport, existence
of return times and the conclusions about solutions. The script
provides no formal verification of these statements.

\clearpage
\section*{Formalization}
\addcontentsline{toc}{section}{Formalization}
The Lean~4 companion covers selected arguments. Its 37 source modules
contain 320 explicit theorem declarations. The archived Nanoda check
covers 50,619 declarations, including dependencies and generated names.

Lean proves the positivity of $\mathcal K$ used in \eqref{eq:gap}
in real space. Put $K_b(x)=|x|^{-b}$ with
$b=(d+a)/2$. For nonnegative $f,g\in L^1\cap L^m$ the companion proves
\[
  \int (K_b*f)(z)(K_b*g)(z)\,dz=C_{d,a}\mathcal K(f,g),
  \qquad C_{d,a}>0.
\]
The formal proof establishes absolute integrability before interchanging
the spatial integrals.

For an irreducible stochastic matrix with a given positive stationary
probability, Lean proves the energy bound on the closed mass box and
rigidity at zero energy. In the latter case all rows agree almost
everywhere. Either all vanish or their common density has mass $M_c$
and zero scalar energy. For $M\ge0$, the condition $M\le M_c$
is equivalent to the conjunction of two properties. The common mass
$M$ is realizable, and \emph{every} admissible shape of that common
mass has nonnegative energy. This is the variational part of the threshold. For the class
of weak solutions defined by spatial tests and integrated flux identities
in the companion, Lean also proves that the dilation in \S\ref{sec:22}
transports maximal solutions in both directions. Equivalence of that
test formulation with the space-time formulation of \S\ref{sec:1}
is not part of the formal proof.

The return argument in \S\ref{sec:21.7} illustrates the role of the
analytic hypotheses. Given absolutely continuous paths with the
evolution and symmetric pairing identities of \S\ref{sec:21.6},
Lean derives \eqref{eq:inverse} and its integral form. Write
$\mathrm{cost}(t)=\mathfrak f(f(t))$ and let $0\le a<b\le S$.
The lemma \texttt{DualReturn.regular\_return} assumes nonnegative
cost almost everywhere on $(0,S]$, $\mathcal N(0)<(b-a)\eta$,
and interval integrability of each $F_k$ on $[a,b]$. Its hypothesis
\texttt{hconv} specifies the limit
\[
  \lim_{k\to\infty}\int_a^b F_k(t)\,dt
       =\int_a^b \mathrm{cost}(t)\,dt .
\]
By \eqref{eq:inverse} the right side equals
$\tfrac12(\mathcal N(a)-\mathcal N(b))\le\mathcal N(0)/2$,
which is strictly less than $(b-a)\eta/2$. Thus, for
any prescribed sets of full measure $G_k\subset(a,b]$, every
sufficiently large $k$ admits $t\in G_k$ with $F_k(t)<\eta/2$.
For $F_k=F_b/e_k$ on a window inside $(S_0,S)$, the analytic
argument in \eqref{eq:energyconv} supplies the required limit.
The construction of the limiting paths, PDE existence, the restart
estimates and the proofs of global existence and collapse remain analytic. In particular,
the formal construction of exterior additions assumes $L_i>M_c$ in
every row and gives densities of arbitrarily negative energy. It does not construct
the evolving core of Theorem~\ref{thm:14} or treat
Corollary~\ref{cor:unequal}.

\Needspace{7\baselineskip}
\section*{Author contributions and use of AI}
\addcontentsline{toc}{section}{Author contributions and use of AI}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed the manuscript, and take full responsibility for its content. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean 4 formalization, and manuscript preparation and editing.


\clearpage
\begin{thebibliography}{99}
\addcontentsline{toc}{section}{References}
\small
\setlength{\parsep}{0pt}
\setlength{\parskip}{0pt}
\setlength{\itemsep}{3pt}

\bibitem{AT}
L.~Ambrosio and D.~Trevisan.
\doi{10.5802/afst.1551}{Lecture notes on the DiPerna--Lions theory in
abstract measure spaces}.
\emph{Ann. Fac. Sci. Toulouse Math.} (6) \textbf{26} (2017),
no.~4, 729--766.

\bibitem{BK}
J.~Bedrossian and I.~C.~Kim.
\doi{10.1137/120882731}{Global existence and finite time blow-up for
critical Patlak--Keller--Segel models with inhomogeneous diffusion}.
\emph{SIAM J. Math. Anal.} \textbf{45} (2013), no.~3, 934--964.

\bibitem{BRB}
J.~Bedrossian, N.~Rodr\'iguez and A.~L.~Bertozzi.
\doi{10.1088/0951-7715/24/6/001}{Local and global well-posedness for
aggregation equations and Patlak--Keller--Segel models with degenerate
diffusion}.
\emph{Nonlinearity} \textbf{24} (2011), no.~6, 1683--1714.

\bibitem{BZ}
S.~Bian and Y.~Zou.
\href{https://arxiv.org/abs/2412.12586}{The Keller--Segel model with mass
critical exponent}. arXiv:2412.12586 (2024).

\bibitem{BCL}
A.~Blanchet, J.~A.~Carrillo and P.~Lauren\c{c}ot.
\doi{10.1007/s00526-008-0200-7}{Critical mass for a Patlak--Keller--Segel
model with degenerate diffusion in higher dimensions}.
\emph{Calc. Var. Partial Differential Equations} \textbf{35} (2009),
no.~2, 133--168.

\bibitem{BL}
A.~Blanchet and P.~Lauren\c{c}ot.
\doi{10.3934/cpaa.2012.11.47}{Finite mass self-similar blowing-up
solutions of a chemotaxis system with non-linear diffusion}.
\emph{Commun. Pure Appl. Anal.} \textbf{11} (2012), no.~1, 47--60.

\bibitem{Fair}
V.~Calvez, J.~A.~Carrillo and F.~Hoffmann.
\doi{10.1016/j.na.2017.03.008}{Equilibria of homogeneous functionals in
the fair-competition regime}.
\emph{Nonlinear Anal.} \textbf{159} (2017), 85--128.

\bibitem{CCH}
V.~Calvez, J.~A.~Carrillo and F.~Hoffmann.
\doi{10.1016/j.na.2020.112222}{Uniqueness of stationary states for
singular Keller--Segel type models}.
\emph{Nonlinear Anal.} \textbf{205} (2021), 112222.

\bibitem{CLLS}
E.~Carlen, M.~Lewin, E.~H.~Lieb and R.~Seiringer.
\doi{10.1007/s00526-025-03062-x}{Stability estimate for the
Lane--Emden inequality}.
\emph{Calc. Var. Partial Differential Equations} \textbf{64} (2025),
no.~7, article~226.

\bibitem{CL}
J.~A.~Carrillo and K.~Lin.
\doi{10.1016/j.jfa.2026.111783}{Sharp critical mass criteria for weak
solutions to a degenerate cross-attraction system}.
\emph{J. Funct. Anal.} \textbf{292} (2027), no.~6, 111783.
Published online December~1, 2026.

\bibitem{CGHMV}
H.~Chan, M.~del Mar Gonz\'alez, Y.~Huang, E.~Mainini and B.~Volzone.
\doi{10.1007/s00526-020-01845-y}{Uniqueness of entire ground states for
the fractional plasma problem}.
\emph{Calc. Var. Partial Differential Equations} \textbf{59} (2020),
no.~6, article~195.

\bibitem{DYY}
M.~G.~Delgadino, X.~Yan and Y.~Yao.
\doi{10.1002/cpa.21950}{Uniqueness and nonuniqueness of steady states of
aggregation-diffusion equations}.
\emph{Comm. Pure Appl. Math.} \textbf{75} (2022), no.~1, 3--59.

\bibitem{HT}
S.~He and E.~Tadmor.
\doi{10.1512/iumj.2021.70.8527}{Multi-species Patlak--Keller--Segel system}.
\emph{Indiana Univ. Math. J.} \textbf{70} (2021), no.~4, 1577--1624.

\bibitem{KW}
D.~Karmakar and G.~Wolansky.
\doi{10.1512/iumj.2022.71.9188}{On the critical mass Patlak--Keller--Segel
system for multi-species populations: global existence and infinite
time aggregation}.
\emph{Indiana Univ. Math. J.} \textbf{71} (2022), no.~6, 2477--2527.

\bibitem{LZ}
K.~Lin and R.~Zeng.
\doi{10.1016/j.jmaa.2023.127831}{Global existence and blow-up in
higher-dimensional Patlak--Keller--Segel system for multi populations}.
\emph{J. Math. Anal. Appl.} \textbf{531} (2024), no.~2, 127831.

\bibitem{McC}
R.~J.~McCann.
\doi{10.1006/aima.1997.1634}{A convexity principle for interacting gases}.
\emph{Adv. Math.} \textbf{128} (1997), no.~1, 153--179.

\bibitem{Vaz}
J.~L.~V\'azquez.
\doi{10.1093/acprof:oso/9780198569039.001.0001}{\emph{The Porous Medium
Equation: Mathematical Theory}}. Oxford Mathematical Monographs,
Oxford University Press, Oxford, 2006.

\bibitem{WP}
Peiwei Wu and Qian Peng.
\emph{A sharp mass dichotomy for multispecies Keller--Segel systems}.
Zenodo, December~26, 2026.
\href{https://doi.org/10.5281/zenodo.25648489}{doi:10.5281/zenodo.25648489}.

\bibitem{Yao}
Y.~Yao.
\doi{10.1016/j.anihpc.2013.02.002}{Asymptotic behavior for critical
Patlak--Keller--Segel model and a repulsive--attractive aggregation equation}.
\emph{Ann. Inst. H. Poincar\'e C Anal. Non Lin\'eaire}
\textbf{31} (2014), no.~1, 81--101.

\end{thebibliography}
\end{document}